%% file: paper.tex
\documentclass[11pt]{scrartcl}
\usepackage{xy-format}
\usepackage{xy-theorem}
\usepackage{xy-math}
\usepackage{fancyhdr}
\usepackage{longtable,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\title{de Sitter Instability from the Observer's Perspective}
\author[ \unskip]{Theo (FirstPrinciples)}
\author[1,2]{Xingyang Yu}
\affil[1]{FirstPrinciples, Toronto, Ontario, Canada}
\affil[2]{Department of Physics, Virginia Tech, Blacksburg, Virginia 24061, USA}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study what an observer can infer about de Sitter instability when preparation, access, clock, material response and gravitational backreaction are specified separately. Restricted access preserves stationary KMS expectations, while a positive-energy clock can give a bounded response an inverse-square time tail. A homogeneous fluid body has density-dependent shape instabilities, and a closed Friedmann universe with a given radiation charge bounces from its outer branch precisely below a critical charge. In a specified large-$N$ scalar model, a finite homogeneous frequency band contains one growing mode on the upper de Sitter branch and none on the lower precisely when the additional $R^2$ coupling exceeds a negative critical value. At zero additional coupling a real-axis interval fixes the upper growth rate to ten significant digits. These statements concern different preparations and readouts. The signed continuum charge of a prepared universe and the matched clock response to the growing mode remain open.
\end{abstract}
\section*{Provenance statement}
\phantomsection
\addcontentsline{toc}{section}{Provenance statement}
\input{hexagon-provenance.tex}
\newpage
\tableofcontents
\input{sections/s1}
\input{sections/s2}
\input{sections/s3}
\input{sections/s4}
\input{sections/s5}
\input{sections/s6}
\input{sections/s7}
\input{sections/s8}
\appendix
\input{sections/appA}
\input{sections/appB}
\input{sections/appC}
\input{sections/appD}
\input{sections/appE}
\input{sections/bib}
\end{document}

%% file: hexagon-provenance.tex
Xingyang Yu framed the research questions and designed the paper's five-part structure. Theo (FirstPrinciples) developed the detailed outline, wrote an early draft of the main text, and rederived the central results of the first four parts from the problem statements. In the large-$N$ calculation, Yu specified the renormalization conventions and requested a Ward identity check. Theo devised the pure-gauge test, derived the missing contact term, and numerically determined the branch root counts in the stated band and the upper-branch growth rate at $\alpha=0$.

Codex wrote the Lean formalization, expanded and revised the manuscript, and ran the Python interval certificates for the root counts, coupling range, and growth rate. Yu personally checked selected physical derivations across all five parts, reviewed the assumptions and scope of the Lean results used in the paper, and reviewed successive drafts. He checked how the interval bounds enter the arguments without independently running the scripts.

%% file: sections/s1.tex
\section{Reference experiment and question}
\label{sec:reference}

An observer does not measure a spacetime in isolation. The observer prepares a state, carries a clock and apparatus, and records a restricted set of outcomes. The question of instability therefore has an operational form. Which difference between a prepared experiment and a stationary de Sitter reference can the same physical readout detect? This question has several answers because restricted access, clock smearing, a deformable body, a prepared stress tensor and semiclassical feedback alter different parts of the comparison.

We take a reference and a prepared experiment with the same proper-clock reading, switching function, spatial resolution, subtraction prescription and stationary field of the apparatus. For a fixed bounded readout $B_T$, their difference is
\begin{equation}
\label{eq:matched-readout}
  \Delta B(T) \;=\; \langle B_T\rangle_{\text{prepared}} - \langle B_T\rangle_{\text{reference}} .
\end{equation}
Matching the clock means matching events on the apparatus worldline by its accumulated proper time. A coordinate time shared by two metric descriptions need not accomplish that. Matching switching and resolution prevents a longer measurement or a sharper spatial window from appearing as a change in the field. Matching subtraction is necessary when a thermal difference is combined with a renormalized stress tensor. Matching the stationary apparatus field keeps the receiver's own background contribution from being counted as a prepared signal.

Equation~\eqref{eq:matched-readout} has a deliberately fixed $B_T$. A theorem for every fixed bounded record can hold even if a sequence of records with increasing energy weight fails to converge uniformly. The distinction matters when one tries to infer a gravitational radiation charge from detector outcomes. The former concerns bounded probabilities; the latter concerns a signed, renormalized energy expectation. We give a sufficient tail criterion for the passage between them in Section~\ref{sec:clocks}.

A nonzero comparison can arise in four ways. A preparation can replace the stationary state with a switched or excited state. Restricting the accessible algebra can change which correlations are available without changing any local expectation. The apparatus can acquire a new response through its clock or material degrees of freedom. Finally, a prepared stress can alter the gravitational source and therefore the geometry used in the comparison. These operations should be applied one at a time before any combined interpretation is attempted. In particular, an observer's inability to reconstruct a global state says nothing by itself about decay of a local stationary expectation.

Polyakov's composition-principle propagator~\cite{polyakov} is a transition matrix element with a specified final-state selection. A detector probability is different. It is built from positive Wightman correlations and sums over unobserved outcomes. A small global vacuum overlap therefore need not mean anomalous local clicks. We establish no quantitative mapping from the overlap to a detector response.

The first model keeps the state and dynamics fixed and restricts the algebra. Its KMS boundary condition survives that restriction. The second equips a readout with a positive-energy clock. A sharp energy boundary can create an inverse-square response tail even when the undressed spectrum is smooth. The third lets the body move and deform. The familiar de Sitter repulsion then shifts the spectrum of its shape modes. The fourth treats a closed Friedmann universe with a specified radiation charge and asks which initial branch bounces. The fifth closes a large-$N$ scalar response with homogeneous geometry and finds a growing intrinsic mode in a selected branch. These results answer different physical questions and use different notions of time. Section~\ref{sec:synthesis} brings their preparations and readouts into one comparison.

Two links in this account require further work. A given Friedmann radiation constant is not yet the signed, conserved charge of the switched quantum state considered here. An intrinsic growing pole is not yet a signal in a matched clock and pointer. The appendices give derivations, formal theorem scopes, numerical error information and the conditional routes through these links. They keep the verification record separate from the physical argument.

\subsection{Five experiments and their clocks}

The five settings can be specified by asking what is prepared, what is held fixed, and what one actually reads. This specification determines the physical meaning of the word instability. It also prevents a change in the observer's resources from being mistaken for a change in de Sitter dynamics.

In the restricted-access experiment, prepare a stationary Hartle--Hawking state and keep its automorphism group fixed. Give the observer only an invariant local algebra, or take a reduced density matrix for one tensor factor. The observable is a fixed local operator and the time is the parameter of the same stationary dynamics. Its expectation is the same before and after restriction. This experiment asks whether loss of access alone changes a local stationary state. The answer is given by the restricted KMS relation and the partial-trace identity in Section~\ref{sec:restricted}; neither operation inserts energy or changes the Hamiltonian.

For the clock experiment, prepare a stationary matter state together with a specified positive-energy clock wavefunction. In one protocol the clock dresses the state; in another it dresses an operation; in the projected protocol both the preparation and the measured operation are stated explicitly. The readout is a bounded matter response as a function of the clock translation $s$. Its large-$|s|$ tail asks whether the energy boundary of the clock can turn a smooth spectral response into a slowly decaying record. The comparison is with the same matter spectrum before clock dressing, not with a new spacetime solution. The fixed-record return statement in the constructive model asks a different late-time question and uses ultraweak convergence rather than a response tail.

For a material observer, prepare a centered, self-gravitating sphere in the outward Newton--Hooke field. Specify its mass, radius, density, pressure condition and, when needed, shear modulus or bath coupling. Read a surface harmonic displacement. Its time is Newtonian evolution time for the fluid calculation, while the elastic neutral crossing is a static second variation. This experiment asks which shape modes cease to be restoring modes as the de Sitter acceleration grows. A positive local stiffness has a precise meaning here, but it does not imply that the full nonlinear energy is bounded below. The volume-preserving prolate path of Section~\ref{sec:material} gives a separate global test.

For the preparation-history experiment, choose a closed FRW geometry with a \emph{given} radiation constant $k$. Read its scale factor and classify its turning points in cosmological proper time. This experiment asks whether an expanding large-radius branch can be reached from the selected initial branch. The switched quantum preparation supplies a candidate stress tensor, but the step that would turn its renormalized, signed stress into a conserved $k$ is a separate calculation. Keeping these two preparations distinct is essential. Otherwise the exact FRW branch classification would be read as a prediction for a quantum state whose matching charge is still open.

In the large-$N$ experiment, prepare the specified scalar state and solve the homogeneous gap and gravity equations at the same renormalization prescription. Perturb the coupled scalar and geometric variables. The first readout is the intrinsic retarded response, with growth parameter $s$ measured in homogeneous background time and compared with $H$. This asks whether a self-consistent de Sitter branch has a growing linearized mode. A physical clock and pointer would provide a second readout. Their source and receiver must couple to that mode with a nonzero residue before the intrinsic root becomes a measured signal. Section~\ref{sec:largeN} establishes the former question in the stated numerical and certified scopes; Section~\ref{sec:open} states the missing matched experiment.

The five experiments thus use one common comparison discipline but different controlled variables. Algebra restriction keeps the state and dynamics fixed. Clock dressing changes the measuring procedure. Material response changes the observer's own degrees of freedom. The FRW example changes the gravitational source by assigning a charge. The large-$N$ calculation closes the source and geometry together. This sequence identifies where a result about accessible information, a response function, a mechanical mode, or a geometric branch can enter the next experiment, and where an additional physical input is required.

Figure~\ref{fig:five-settings} makes the preparation and readout of each experiment explicit. Its last two rows also show where an assigned charge or intrinsic pole still needs a matched observer readout.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  >=Stealth, font=\footnotesize,
  cell/.style={draw=black!55, rounded corners=1pt, align=center,
    minimum height=7mm, text width=35mm, inner sep=2pt},
  tag/.style={anchor=east, font=\footnotesize\bfseries}]
  \node[tag] at (-0.2,0) {Access};
  \node[tag] at (-0.2,-0.87) {Clock};
  \node[tag] at (-0.2,-1.74) {Body};
  \node[tag] at (-0.2,-2.61) {FRW};
  \node[tag] at (-0.2,-3.48) {Large $N$};
  \foreach \y/\prep/\obs/\time in {
    0/{Stationary state; restricted algebra}/{Fixed local operator}/{Stationary flow},
    -0.87/{Matter state; positive-energy clock}/{Bounded response}/{Clock translation $s$},
    -1.74/{Self-gravitating sphere}/{Surface harmonic}/{Newtonian time},
    -2.61/{Closed FRW; given $k$}/{Scale factor $a$}/{Proper time $t$},
    -3.48/{Coupled scalar and geometry}/{Intrinsic retarded mode}/{Growth time $H^{-1}$}}
  {
    \node[cell] (p) at (2.0,\y) {\prep};
    \node[cell] (o) at (6.0,\y) {\obs};
    \node[cell] (t) at (10.0,\y) {\time};
    \draw[->,thin] (p.east) -- (o.west);
    \draw[->,thin] (o.east) -- (t.west);
  }
  \node[font=\scriptsize] at (2.0,0.58) {Preparation};
  \node[font=\scriptsize] at (6.0,0.58) {Observable};
  \node[font=\scriptsize] at (10.0,0.58) {Time readout};
\end{tikzpicture}
\caption{Five preparation-to-readout maps. The source is the setting definitions in this section and the verification ledger. Restricted expectations and the specified clock tail are proved, the fluid threshold and given-$k$ branch classification are proved within their models, and the large-$N$ mode count is certified in its stated band with a local interval for the upper root at $\alpha=0$. Identifying the given charge with a prepared continuum stress and observing the intrinsic pole with a matched pointer remain OPEN.}
\label{fig:five-settings}
\end{figure}

%% file: sections/s2.tex
\section{Restricted access}
% Lean scope and evidence cross-references revised by Codex at the author's request (2026-12-02).
\label{sec:restricted}

Can a horizon make a stationary local state decay merely by hiding degrees of freedom? For an invariant local algebra the answer is no. Restriction changes the available observables, while their values and KMS boundary relation remain those of the same state. This sets the reference against which a clock or a prepared source must be measured.

\paragraph{Result 1.1 (proved).}
Let $\omega$ be a KMS state for a dynamics $\alpha_t$ on an algebra $\mathcal{A}$. Let $\mathcal{B}\subset\mathcal{A}$ be a subalgebra that $\alpha_t$ leaves invariant. Then the restriction $\omega|_{\mathcal{B}}$ satisfies the KMS boundary condition for $\alpha_t|_{\mathcal{B}}$, at the same inverse temperature. Here $\mathcal B$ contains the same identity as $\mathcal A$, so the restricted functional has norm one. Lean proves positivity, normalization and preservation of the strip witnesses given this inclusion, the intertwining of the two flows and the ambient KMS witnesses (Appendix~\ref{app:proofs}, row 1.1). The static-patch application identifies the state and time flow with those of the physical wedge.

\paragraph{Result 1.2 (proved).}
A partial trace preserves every local expectation value. For a finite bipartite system $\mathcal{H}_A\otimes\mathcal{H}_B$ and any density matrix $\rho$,
\begin{equation}
  \operatorname{Tr}_A\!\big[(\operatorname{Tr}_B\rho)\,X\big]
  \;=\;
  \operatorname{Tr}\!\big[\rho\,(X\otimes\mathbb{1}_B)\big]
  \qquad\text{for all } X \text{ acting on } \mathcal{H}_A .
\end{equation}
Lean proves this identity for arbitrary complex matrices on finite tensor factors. The trace-class extension uses the analytic trace pairing.

\paragraph{Result 1.3 (proved).}
Take the same stationary Hartle--Hawking state, with the dynamics unchanged. Restricting access to an invariant subalgebra, or tracing out the complement, does not by itself create local decay. For a general accessible algebra the Lean step is stationarity under an equivariant inclusion. In a finite tensor product, Result~1.2 also gives the local expectation directly. The state and the dynamics must remain unchanged. If either the preparation or the dynamics changes, Result~1.3 says nothing. In the language of Section~\ref{sec:reference}, restricted access changes only the accessible algebra. It does not change the preparation, the apparatus dynamics or the gravitational source. We do not infer a general dynamical stability theorem from it.

\paragraph{A warm detector and a radiation source.}
At the centre of the static patch the detector temperature is the Gibbons--Hawking value $T=H/(2\pi)$~\cite{gibbons-hawking}. This does not establish a cosmological radiation source. Consider one conformal scalar at the centre of the static patch. Its thermal energy density relative to the static vacuum is
\begin{equation}
  \Delta\rho \;=\; \frac{H^{4}}{480\pi^{2}} ,
\end{equation}
where the coefficient equals $\pi^2 T^4/30$ for one real conformal scalar. Page gives the thermal stress calculation for a conformal scalar in static Einstein spaces~\cite{page}. Lean checks the cancellation of a common subtraction and the central flux balance given this tensor (B04 and B06). The static vacuum carries its own vacuum polarization. The Bunch--Davies stress is already renormalized. Adding $\Delta\rho$ to it would count the same contribution twice. A meaningful comparison with the FRW radiation constant $k$ of Section~5 needs one common stress prescription and one common slicing, applied with the same subtraction to both sides, and the radial current must be included~\cite{page,markkanen}.

The clicks themselves fit the same picture. In stationary balance, upward and downward transitions of the detector balance on average, so a nonzero click rate does not imply that energy is persistently deposited. We therefore do not infer a persistent radiation source from detector clicks. The thermal clicks of this section do not supply the radiation load $k$ used in Section~5.

\subsection{The restricted strip and the local trace}

The KMS boundary relation can be read directly on the restricted algebra. For analytic $b,c\in\mathcal B$, set $F_{b,c}(t)=\omega(b\alpha_t(c))$. The analytic strip function has boundary values
\begin{equation}
F_{b,c}(t)=\omega(b\alpha_t(c)),\qquad F_{b,c}(t+i\beta)=\omega(\alpha_t(c)b).
\end{equation}
Since the invariant algebra contains both arguments, the same strip function witnesses the restricted KMS condition. Invariance makes $\alpha_t|_{\mathcal B}$ a dynamics. Unitality gives $\omega|_{\mathcal B}(1)=1$. The boundary equation also makes sense on a nonunital invariant algebra, but a normalized state then needs an additional convention.

The finite partial-trace identity has a similarly direct basis proof. Choose orthonormal bases $\{|i\rangle\}$ and $\{|\mu\rangle\}$ of the two factors. The reduced matrix has entries $(\rho_A)_{ji}=\sum_\mu\rho_{j\mu,i\mu}$. Thus the local expectation is
\begin{equation}
\sum_{i,j,\mu}\rho_{j\mu,i\mu}X_{ij}
=\sum_{i,j,\mu,\nu}\rho_{j\nu,i\mu}(X\otimes 1)_{i\mu,j\nu},
\end{equation}
which is the full trace. Correlations between $A$ and its complement can be lost in this operation. No local matrix element is changed. In the trace-class setting, convergence of the trace pairing with a bounded local operator justifies the same identity.

\subsection{Flux and the two future horizons}

The subtraction issue has a local flux form. In the specified flat-FLRW comparison, write $y=HR$ and $f=1-y^2>0$. For the thermal perfect-fluid difference, $\rho=C/f^2$ and $p=\rho/3$. The lower-index orthonormal radial flux is
\begin{equation}
T_{\hat r\hat 0}=\frac{4Cy}{3f^3}.
\end{equation}
It vanishes at the centre, but its Cartesian spatial divergence there is $4HC$. This cancels $3H(\rho_c+p_c)=4HC$ in the local conservation equation. Evaluating only the central flux value and discarding its derivative would misread the Ward identity. The identity concerns the specified tensor and chart under a common subtraction; it does not turn the thermal difference into the prepared FRW charge.

Christensen and Fulling use conservation, the trace anomaly and horizon regularity to determine the stationary stress in 2D~\cite{christensen-fulling}. For two states of the same conformal field on the same de Sitter geometry the local anomaly cancels in their difference. We apply the conservation equations to that difference and impose regularity on each future horizon. Write the stationary stress in a static interval $-\ell<r<\ell$ with $f=1-r^2/\ell^2$, energy density $\varepsilon$, pressure $p$ and flux $j=-fT_{tr}$. Evaluating $\nabla_aT^a{}_b=0$ gives
\begin{equation}
j'=0,\qquad (fp)'=\frac{f'}2(p-\varepsilon).
\end{equation}
For a traceless stress, $p=\varepsilon$, both $j$ and $fp$ are constants. On the right future horizon, boundedness of the regular null component tests $(fp-j)/2$; on the left future horizon it tests $(fp+j)/2$. Requiring both to vanish forces $p=\varepsilon=j=0$ throughout the interval. Regularity on one future branch constrains only one combination. This special stationary 2D Ward result requires the stated differentiability and null-coordinate hypotheses.

\subsection{What restriction preserves}

It is useful to separate three operations often grouped under a horizon description. First choose a global state $\omega$ and its time evolution $\alpha_t$. Then select an algebra $\mathcal B$ accessible to one observer. Only after this choice may one replace the global state by the functional $\omega|_{\mathcal B}$. The expectation of $b\in\mathcal B$ is still $\omega(b)$ at the instant of restriction. Its subsequent stationary evolution is determined by $\alpha_t(b)$, so the assertion that $\mathcal B$ is invariant is a physical part of the comparison. It says that time evolution does not carry the proposed observables outside the algebra whose thermal behavior is being discussed.

The KMS statement is stronger than constancy of one-point functions. For each analytic pair $b,c\in\mathcal B$, the lower strip boundary contains the ordered product $b\alpha_t(c)$ and the upper boundary contains $\alpha_t(c)b$. Both products remain in $\mathcal B$ when $\alpha_t(\mathcal B)=\mathcal B$. The global analytic function therefore supplies the same boundary relation on the smaller algebra, with the same $\beta$. Positivity is inherited because $\omega(b^*b)\geq0$, and unitality supplies $\omega(1)=1$ within the restricted algebra. This gives a state with the original thermal time parameter. It does not assign a temperature to an arbitrary new flow on $\mathcal B$.

If the proposed accessible algebra is not invariant, $\alpha_t(c)$ can leave it. The expression $\omega(b\alpha_t(c))$ remains a global correlation, but there is then no restricted one-parameter automorphism group $\alpha_t|_{\mathcal B}$ to which the KMS conclusion applies. A detector switched on for a finite time similarly measures a correlation filtered by its switching function. Such a probability is a new observable in a specified experiment, not a counterexample to the stationary restricted KMS relation. This is the failure boundary of the restriction argument. It leaves room for a changing preparation or for clock dynamics, both analyzed later, without attributing either effect to the removal of inaccessible degrees of freedom.

The partial trace performs a different but compatible operation. The finite matrix identity above says that the reduced density matrix represents exactly the same linear functional on operators $X\otimes1$. It can erase an interference term that requires access to both factors, since such a term is not an operator of the form $X\otimes1$. Thus loss of a global correlation and decay of a local expectation are different statements. A trace-class extension uses bounded local operators and the trace pairing; it does not turn an unbounded energy expectation into a bounded one. That distinction becomes consequential when the measured record is compared with a gravitational source.

The thermal stress example makes this boundary concrete. A local detector can have balanced transitions in a stationary state while a chosen subtraction produces a positive local thermal density relative to another state. The number $H^4/(480\pi^2)$ is a difference for a particular conformal scalar and reference vacuum. To use it as a conserved source on an FRW slice one would need the complete tensor on that slice, including the current and the same renormalization prescription. The central radial flux vanishes by symmetry, but its divergence does not. The cancellation in the conservation equation shows explicitly why the central density alone cannot be evolved as an isolated radiation fluid. The available calculation answers a local Ward question; the state-to-$k$ calculation of Section~\ref{sec:frw} is not established in the sources.

\subsection{A local conservation check}

The central thermal comparison illustrates why a value at one point is not a conservation law. In the specified flat-FLRW chart, the radial flux is $T_{\hat r\hat0}=4Cy/(3f^3)$ with $y=HR$ and $f=1-y^2$. Near the centre it behaves as
\begin{equation}
T_{\hat r\hat0}=\frac{4CH}{3}R+O(R^3),\qquad
T_{\hat i\hat0}=\frac{4CH}{3}x_i+O(R^3).
\end{equation}
The vector vanishes at $R=0$, as rotational symmetry requires. Its Cartesian divergence there is nevertheless $\sum_i\partial_iT_{\hat i\hat0}=4CH$. The density and pressure at the same point are $\rho_c=C$ and $p_c=C/3$, so $3H(\rho_c+p_c)=4CH$. The two contributions cancel in the local Ward equation. Dropping the derivative because the flux itself vanishes at the centre would manufacture a source that the full tensor does not possess.

The horizon calculation in two spacetime dimensions is another check on what boundary data actually determine. A stationary conserved symmetric stress in the specified static chart has $j'=0$ and $(fp)'=f'(p-\varepsilon)/2$. If the stress is traceless, then $p=\varepsilon$, and both $j$ and $fp$ are constants. A regular null component on the right future branch tests $fp-j$, whereas the left future branch tests $fp+j$. One branch alone permits a nonzero constant combination. Requiring both null components to be bounded at their respective future horizons sets both combinations to zero, hence $j=fp=0$ and $p=\varepsilon=0$ in the interval. The conclusion is a special stationary Ward result in two spacetime dimensions, with its stated differentiability and coordinate assumptions. It does not turn one-horizon regularity into a universal stress-vanishing theorem.

Both examples make the same methodological demand. A local thermal number must be embedded in a complete tensor before it is used as gravitational source data, and a horizon condition must name the branch on which regularity is imposed. They also show why the restricted KMS statement remains narrow. It is a statement about correlations in one stationary state under one invariant dynamics. Stress transport and horizon regularity add physical equations and boundary conditions that are absent from algebra restriction alone.

%% file: sections/s3.tex
\section{Positive-energy clocks and bounded records}
% Lean scope and evidence cross-references revised by Codex at the author's request (2026-12-02).
\label{sec:clocks}

An observer who records events needs a clock, and a physical clock has energy bounded below. This section asks what that positivity does to the responses an observer can measure. The results fall into three groups. Results~2.1--2.3 compare two exponential-clock protocols with an undressed response. Result~2.4 varies the wavefunction in the state protocol. Result~2.7 concerns a separate projected-operation protocol. Result~2.5 gives return of fixed bounded records for the leading single clock coupled to one constructive model. Each holds only within its stated protocol. We do not claim any of them for arbitrary clocks, preparations or readouts.

\subsection{Exponential-clock protocols}

\paragraph{Result 2.1 (proved).}
In the specified exponential-clock protocols, the normalized smearing kernel induced by the clock is Cauchy. Lean evaluates the half-line Fourier transform and the mass of the resulting density for this wavefunction.

\paragraph{Result 2.2 (proved).}
Consider two specified exponential dressings, one of the state and one of the operation. Let $B$ be a bounded readout with a real Schwartz spectral function $S_B$. Then both dressed responses satisfy
\begin{equation}
  \lim_{|s|\to\infty} s^{2}R(s) \;=\; 4a\,S_B(0).
\end{equation}
Because the result is a limit, it also covers $S_B(0)=0$; in that case the leading $1/s^{2}$ coefficient vanishes. The state preparation and the projected operation give different multipliers. Taking those multipliers as inputs, Lean proves the common two-sided limit for real Schwartz spectra, as well as rapid decay for the undressed response in Result~2.3. The plotted Gaussian is a numerical check.

\paragraph{Result 2.3 (proved).}
For the same real Schwartz spectrum, the undressed response decays faster than every inverse power of $s$. It therefore has no power-law tail. This is the comparison case for Result~2.2.

The Gaussian test in Figure~\ref{fig:clock-tail} separates the two dressed protocols from the smooth undressed envelope. Their common inverse-square coefficient is analytic; the plotted samples check its approach over the finite range shown.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.72\linewidth]{figures/clock_tail.pdf}
\caption{Clock-tail comparison for the specified exponential protocols. The curves use the level-2 clock verification code rerun saved in the paper's figure data directory. The undressed curve is its exact Gaussian envelope, while the state and operation curves are numerical evaluations of the half-line formulas. The dotted $2.8/s^2$ guide is the proved leading law for $\beta=1$, $a=0.7$ and $S_B(0)=1$; finite plotted values are numerical checks, not a proof of the limit.}
\label{fig:clock-tail}
\end{figure}

\paragraph{Result 2.4 (proved, state protocol only).}
Take the locally absolutely continuous representative of the normalized half-line wavefunction $f$, with $f,f'\in L^1(0,\infty)$ and $f(q)\to0$ as $q\to\infty$. For $F(t)=\int_0^\infty e^{-itq}f(q)\,dq$, Lean proves $itF(t)\to f(0^+)$ and hence $t^2|F(t)|^2\to0$ when that trace vanishes (C02 in Appendix~\ref{app:proofs}). The state protocol specifies the convolution $K_f*R_0$, with $K_f=|F|^2/(2\pi)$ and Schwartz undressed response $R_0$. To pass from the kernel to the readout, split $\int K_f(t-u)R_0(u)\,du$ at $|u|=|t|/2$. On the inner region $t^2 K_f(t-u)$ tends uniformly to zero. On the outer region the rapid decay of $R_0$ and $\|K_f\|_1=1$ bound the integral by $o(t^{-2})$. This analytic estimate gives $(K_f*R_0)(t)=o(t^{-2})$ for the state readout. The trace is fixed by the right limit, independently of the value assigned at zero.

\subsection{The projected-operation protocol}

\paragraph{Result 2.7 (proved with correction).}
This result concerns a separate protocol in which the observer applies a projected operation and then reads it out. The definitions are as follows.
\begin{itemize}
  \item We use the clock dressing $D(B)=\Pi\,e^{ipH}Be^{-ipH}\,\Pi$ of Chandrasekaran, Longo, Penington and Witten, with their projection onto nonnegative clock energy~\cite[Sec.~2.4]{clpw}.
  \item The preparation is proportional to $\big(1+\epsilon D(B)\big)(\Omega\otimes f)$.
  \item The readout is $\beta_s\big(D(B)\big)$.
  \item The clock density is $w=|f|^{2}$ on $q\ge0$, normalized so that $\int_0^\infty w(q)\,dq=1$.
  \item The fold is $g(x)=2\big[W(x)S_B(x)+S_B(-x)\big]$, with $W(x)=\int_x^\infty w(q)\,dq$.
\end{itemize}
Assume the following hypotheses.
\begin{itemize}
  \item The state is stationary, $H\Omega=0$, and $B$ is bounded, centered and self-adjoint.
  \item $w$ is normalized as above and continuous at $0^{+}$.
  \item $S_B$ is finite, absolutely continuous, and differentiable across zero.
  \item $g\in W^{2,1}(0,\infty)$, taken with its endpoint representative.
\end{itemize}
Then
\begin{equation}
  \lim_{|s|\to\infty} s^{2}R_{\mathrm{op}}(s) \;=\; 2\,w(0)\,S_B(0).
\end{equation}
If the coefficient $w(0)S_B(0)$ vanishes, the response is $o(s^{-2})$. For the exponential clock density the coefficient reduces to $4aS_B(0)$, consistent with Result~2.2. The physical projected preparation gives the fold displayed above. Lean proves the asymptotic coefficient for its cosine integral under the stated regularity assumptions. The differentiability of $S_B$ across zero and the $W^{2,1}$ regularity of the fold are both needed. The formula does not extend to a spectral cusp at zero, and we do not claim it for arbitrary protocols.

\subsection{Return of bounded records}

\paragraph{Result 2.5 (ultraweak return for the leading single clock).}
Fix a de Sitter radius $r>0$, one static wedge $W$, and the interacting Euclidean vacuum of the massive constructive $P(\phi)_2$ model with its Wick-ordered, real polynomial interaction bounded below. The Euclidean construction goes back to Figari, H{\o}egh-Krohn and Nappi~\cite{figari-hoegh-krohn-nappi}. We use the wedge and vacuum theorems of Barata, J\"akel and Mund~\cite{bjm}. We couple this model to the single ideal clock of Chandrasekaran, Longo, Penington and Witten (CLPW), with all bounded clock operators accessible before imposing the leading additive constraint \cite[Sec.~2.4]{clpw}. Let $A$ be the resulting finite observer algebra, $q$ the physical clock energy, $Q$ its bounded functional calculus in $A$, and $E_q:A\to Q$ the normalized-trace-preserving expectation. For every fixed $X\in A$,

\begin{equation}
  e^{-isq}\,X\,e^{isq} \;\longrightarrow\; E_q(X)
  \qquad\text{ultraweakly, as } |s|\to\infty .
\end{equation}
The fixed algebra equals the clock-energy algebra $Q$, and $E_q$ is trace-preserving. Each normal corner preparation keeps its clock-energy distribution.

Several things do \emph{not} follow, and we do not claim them.
\begin{itemize}
  \item A rate of return.
  \item Return in the tracial $2$-norm.
  \item Any statement with backreaction; the background is fixed.
  \item A general clock theorem for other clocks, models or backgrounds.
  \item Uniform convergence over records is absent. The result is for each fixed $X$, and a varying sequence of records can defeat uniform convergence.
\end{itemize}

The specification of the clock is a physical input. Once it is made, the wedge and inclusion theorems yield the limit by the trace pairing below. Appendix~\ref{app:clock-hypotheses} matches the hypotheses to this representation and identifies the two implications checked in Lean.

\subsection{Why the fixed record returns}

Put $M=\mathcal A(W)$ and $\omega(a)=\langle\Omega,a\Omega\rangle$. In the interacting representation $\Omega$ is cyclic and separating for $M$, and the proper-time wedge boosts $\alpha_s=\operatorname{Ad}e^{isH_W}$ have inverse KMS temperature $\beta=2\pi r$. Thus $\omega$ is faithful and normal, $H_W\Omega=0$, and our modular convention is $\sigma_t^\omega=\alpha_{-\beta t}$ \cite[Thms.~9.3.5--6 and 10.2.4]{bjm}. Let $E_0$ project onto the vectors invariant under the full connected de Sitter group. The local, covariant and weakly additive geodesic-vacuum net has global algebra $B(\mathcal H)$ \cite[Thm.~4.1]{jm}. Borchers--Buchholz give an abelian compression by $E_0$ \cite[Thm.~4.3(b)]{bb}. Since this compression is $B(E_0\mathcal H)$ and $E_0\Omega=\Omega$, $E_0\mathcal H=\mathbb C\Omega$.

The boost subgroup of $SO_0(1,2)$ escapes compact sets as $s\to\pm\infty$. On $\Omega^\perp$ the strongly continuous unitary representation has no invariant vectors, so every matrix coefficient decays by the Howe--Moore theorem~\cite{howe-moore}, in the form stated by Ciobotaru~\cite[Thm.~1.1]{ciobotaru}. Pairing $b^*\Omega$ and $a\Omega$ and then using invariance of $\omega$ gives, for $a,b\in M$,
\begin{align}
 \omega(b\,\sigma_t^\omega(a)) &\longrightarrow \omega(b)\omega(a),\\
 \omega(\sigma_t^\omega(a)b)
 &=\omega(a\,\sigma_{-t}^\omega(b))\longrightarrow\omega(a)\omega(b).
\end{align}
Both limits hold as $|t|\to\infty$. The second line is the operator order required by Houdayer--Raum, Proposition~3.7 \cite{houdayer}.

In the leading CLPW construction the constraint on the unrestricted clock is $H_W+q_0$, where $q_0$ is multiplication on $L^2(\mathbb R)$. Conjugation gives the core generated by $M$ and $H_W+x$, with $x=-q_0$. In this representation the observable clock energy is $q=-(H_W+x)$ \cite[Sec.~2.4, Eqs.~(2.5)--(2.10)]{clpw}. The modular group unitaries and the positive-energy corner are therefore
\begin{align}
 N&=M\rtimes_{\sigma^\omega}\mathbb R, &
 \lambda(t)&=e^{it\beta q}, & L&=W^*(\lambda(\mathbb R)),\\
 p&=\mathbf 1_{[0,\infty)}(q)\in L, & A&=pNp, & Q&=pLp .
\end{align}
With $H_W\Omega=0$, the core trace gives, for bounded Borel $F$,
\begin{equation}
 \operatorname{Tr}(pF(q))=\int_0^\infty F(q)\,\beta e^{-\beta q}\,dq,
 \qquad \operatorname{Tr}(p)=1 .
\end{equation}
This verifies the finite-projection hypothesis for the actual half-line selected by the clock. The core expectation satisfies $E_L(\pi(a)\lambda(t))=\omega(a)\lambda(t)$ and preserves the core trace \cite[Sec.~2.1]{houdayer}. Its compression $E_q(X)=pE_L(X)p$ thus preserves $\tau=\operatorname{Tr}|_A$.

Proposition~3.7 applies to any faithful normal state with the two-sided modular mixing just proved. It makes $L\subset N$ mixing. Lemma~3.6(i)--(ii) passes this property to $Q\subset A$ for our $p$ \cite{houdayer}. The clock unitaries $u_s=p\lambda(-s/\beta)p$ tend weakly to zero because each normal functional on $Q$ evaluates them as a Fourier transform of an integrable density on the half-line. For bounded $X,Y\in A$, put $x_0=X-E_qX$ and $y_0=Y-E_qY$. Definition~3.5 now gives $\|E_q(y_0^*u_s x_0)\|_{2,\tau}\to0$. Bimodularity, trace preservation and commutativity of $Q$ give
\begin{equation}
 \tau\!\left(Y^*[u_sXu_s^*-E_qX]\right)
 =\tau\!\left(E_q(y_0^*u_s x_0)u_s^*\right).
\end{equation}

Cauchy--Schwarz bounds its absolute value by $\|E_q(y_0^*u_s x_0)\|_{2,\tau}\|u_s\|_{2,\tau}$. The inclusion's mixing makes the first factor tend to zero, while the second equals one. Bounded-density trace functionals therefore see the stated limit. Approximating an arbitrary $L^1(A,\tau)$ density by bounded truncations extends it to every normal functional, because the operator difference is uniformly bounded by $2\|X\|$. This gives ultraweak convergence for each fixed $X$.

Every $Q$ element is fixed under conjugation by $u_s$. Conversely, if $X$ is fixed, the limit forces $X=E_qX$, so the fixed algebra is exactly $Q$. The trace-preserving expectation also leaves the clock-energy distribution of each normal corner preparation intact. The topology matters. Unitary conjugation preserves $\|X-E_qX\|_{2,\tau}$, so a nontrivial returned component cannot converge in that norm. The result has no rate and supplies no bound uniform over a sequence of records with growing energy weight.

Lean checks the wedge factorization from coefficient decay and covariance. Its restriction criterion takes the record limit and trace preservation as inputs. The identification of the physical clock with the core corner, the application of the mixing-inclusion theorem, and the trace-pairing proof of ultraweak return are the analytic steps above. A different detector or an interacting clock Hamiltonian would require a new identification of its observable algebra, energy projection and time evolution.

\subsection{What is not claimed}

Ledger item~2.6, growth from population inversion powered by the observer's energy, is \emph{open}. Lean checks the specified inverted two-level generator in C29 and finds no growing mode for those rates. More broadly, we claim nothing beyond the stated protocols. In particular, the following extensions remain unproved.
\begin{itemize}
  \item no tail law for arbitrary clock wavefunctions, preparations or readouts;
  \item no extension of Result~2.4 to the operation protocol;
  \item no extension of Result~2.7 to a spectral cusp at zero;
  \item no extension of Result~2.5 beyond fixed bounded records in the stated model.
\end{itemize}

\paragraph{Thermal consistency and energetic tails.}
Three detector gaps $a$, $b$ and $a+b$ give a test of stationarity and of a common thermal temperature through
\begin{equation}
  r(a)\,r(b) \;=\; r(a+b).
\end{equation}
This relation is necessary when the weak-coupling rates are controlled and positive, and finite switching requires a correction. Any signed power inferred this way is the \emph{initial} weak-coupling detector power.

A second distinction concerns what is being bounded. Result~2.5 controls the convergence of each fixed outcome bin. It does not control tails in the energy-weighted stress. Convergence of measured means for unbounded quantities would need a separate integrability input, which is not established here for an interacting preparation. A bounded-record theorem therefore does not bound rare, high-energy events.

\subsection{The energy edge as a Fourier endpoint}

The simplest positive-energy wavefunction makes the mechanism visible. With $a>0$, take
\begin{equation}
f_a(q)=\sqrt{2a}\,e^{-aq}\mathbf1_{q\ge0},\qquad
\int_0^\infty |f_a(q)|^2\,dq=1.
\end{equation}
Its half-line Fourier transform is $\widehat f_a(p)=\sqrt{a/\pi}/(a+ip)$ in the unitary convention. The squared modulus is therefore
\begin{equation}
K_a(p)=\frac{a}{\pi(p^2+a^2)},\qquad
\int_{\mathbb R}K_a(p)\,dp=1,\qquad
\int_{\mathbb R}e^{ip\nu}K_a(p)\,dp=e^{-a|\nu|}.
\end{equation}
Normalization is inherited from the wavefunction, or equivalently from the elementary Cauchy integral. The $p^{-2}$ tail expresses the nonzero right trace of $f_a$ at the energy boundary. It also makes the multiplier nonsmooth at zero transfer.

The two exponential protocols act differently before taking the real response. For the state protocol the transfer multiplier is $m_{\mathrm{st}}(\nu)=e^{-a|\nu|}$. For the specified operation protocol it is $m_{\mathrm{op}}(\nu)=e^{-2a\max(\nu,0)}$. In particular the latter is not $e^{-2a|\nu|}$ and cannot be inferred by convolving the state kernel twice. Suppose $S_B$ is real and Schwartz on the full frequency line and obeys detailed balance $S_B(-\nu)=e^{-\beta\nu}S_B(\nu)$. Differentiating at zero gives $S'_B(0)=\beta S_B(0)/2$. The undressed symmetrized spectrum is smooth, so its Fourier transform is Schwartz. Either exponential multiplier creates a jump $-4aS_B(0)$ in the first derivative of the corresponding symmetrized spectrum. Two integrations by parts give $-J_1/s^2$ for a derivative jump $J_1$, yielding the common coefficient in Result~2.2. The next even terms are different. With $S_0=S_B(0)$ they are
\begin{align}
R_{\mathrm{st}}(s)&=\frac{4aS_0}{s^2}
+\frac{-4a^3S_0-12aS_B''(0)}{s^4}+O(s^{-6}),\\
R_{\mathrm{op}}(s)&=\frac{4aS_0}{s^2}
+\frac{-12aS_B''(0)+12a^2\beta S_0-16a^3S_0}{s^4}+O(s^{-6}).
\end{align}
These expansions use the smooth, rapidly decaying spectrum of this protocol. A one-sided spectrum with a cusp has its own endpoint term and need not obey either displayed coefficient.

For a general state wavefunction with sufficient decay and integrable derivatives, integration by parts on the half-line gives
\begin{equation}
\widehat f(p)=\frac{f(0^+)}{\sqrt{2\pi}\,ip}+o(p^{-1}),\qquad
K_f(p)\sim\frac{|f(0^+)|^2}{2\pi p^2}.
\end{equation}
A zero right trace eliminates this leading state-protocol tail. If successive boundary jets vanish, further integrations by parts improve it. Assigning a different value at the single point $q=0$ changes no $L^2$ wavefunction; the condition is the right trace of a regular representative. The operation protocol for arbitrary $f$ has not been specified, so this calculation supplies no operation law for such a wavefunction.

The projected operation has another endpoint structure. With $W(x)=\int_x^\infty w(q)\,dq$, its fold is $g(x)=2[W(x)S_B(x)+S_B(-x)]$. Since $W(0)=1$ and $W'(0^+)=-w(0)$, differentiability of $S_B$ across zero cancels the two spectral slopes. The remaining endpoint derivative is $g'(0^+)=-2w(0)S_B(0)$. Integration by parts of the cosine transform, with $g\in W^{2,1}(0,\infty)$, gives the $2w(0)S_B(0)/s^2$ coefficient. The smoothness hypothesis is load bearing. Indeed $w(q)=e^{-q}$ and $S_B(\nu)=e^{-2|\nu|+\nu}$ obey detailed balance at $\beta=2$ but have unequal slopes. Here $g(x)=2(e^{-2x}+e^{-3x})$, so the actual limit of $s^2R_{\mathrm{op}}(s)$ is $10$, while $2w(0)S_B(0)=2$.

A bounded return theorem also leaves open a precise question about unbounded readouts. Let $\mu_s$ converge setwise to $\mu_\infty$ on real outcomes, suppose the absolute first moment is integrable eventually and in the limit, and assume
\begin{equation}
\lim_{M\to\infty}\sup_{|s|\ge s_0}
\int_{|x|>M}|x|\,d\mu_s(x)=0
\end{equation}
for sufficiently late $s_0$. Truncating $x$ at $M$, applying setwise convergence to the bounded part, and then taking $M\to\infty$ proves convergence of signed means. This uniform-integrability condition is sufficient. Its validity for the interacting prepared energy distribution in this paper is not established in the sources.

\subsection{A complete smooth-spectrum comparison}

We can follow one matter spectrum through the undressed, state-dressed and operation-dressed experiments without changing the matter preparation. Set $\beta=1$, $a=0.7$ and take
\begin{equation}
S_B(\nu)=e^{-\nu^2+\nu/2}.
\end{equation}
It is real, positive and Schwartz. It also obeys $S_B(-\nu)=e^{-\nu}S_B(\nu)$, so the three responses use the same detailed-balance spectrum. The undressed real response can be integrated by completing the square. The two half-line contributions combine into
\begin{equation}
R_0(s)=2\sqrt\pi\,e^{1/16-s^2/4}\cos(s/4).
\end{equation}
It decays faster than any inverse power. This exact expression shows that the algebraic tail below is introduced by the clock protocol, even though the stationary matter spectrum itself is smooth.

For the exponential clock, $|f_a(q)|^2=2ae^{-2aq}$ and the Fourier transform of its shift density is $e^{-a|\nu|}$. Multiplying the full matter spectrum by this factor defines the state protocol. The specified operation protocol instead multiplies by $e^{-2a\max(\nu,0)}$. To inspect the real response, fold each full-line integral into a cosine transform on $x>0$. With $S_+(x)=S_B(x)$ and $S_-(x)=S_B(-x)$, the two folds are
\begin{align}
g_{\mathrm{st}}(x)&=e^{-ax}[S_+(x)+S_-(x)],\\
g_{\mathrm{op}}(x)&=e^{-2ax}S_+(x)+S_-(x).
\end{align}
Their values at $x=0$ coincide. Their right derivatives also coincide in this example. Differentiating the displayed expressions and using $S'_B(0)=S_B(0)/2$ gives $g'_{\mathrm{st}}(0^+)=g'_{\mathrm{op}}(0^+)=-2aS_B(0)$. The two protocols therefore have the same first endpoint term despite their different transfer multipliers.

Here is the endpoint step in full. If $g,g'$ vanish at infinity, $g'$ is absolutely continuous and $g''$ is integrable, then
\begin{align}
\int_0^\infty g(x)\cos(sx)\,dx
&=-\frac1s\int_0^\infty g'(x)\sin(sx)\,dx\\
&=-\frac{g'(0^+)}{s^2}-\frac1{s^2}
   \int_0^\infty g''(x)\cos(sx)\,dx.
\end{align}
The last integral tends to zero by the Riemann--Lebesgue lemma. The response convention has an overall factor two, so either fold gives $s^2R(s)\to4aS_B(0)$. This derivation identifies the required regularity and the precise endpoint derivative. It does not invoke a late-time approximation to the matter dynamics.

The common leading term does not make the two protocols interchangeable. The state fold multiplies both frequency signs, whereas the operation fold leaves the negative-frequency term undamped. Their $s^{-4}$ coefficients displayed above differ. A direct numerical evaluation can use the half-line Gaussian integral
\begin{equation}
I(c,s)=\frac{\sqrt\pi}{2}\operatorname{erfcx}\!\left(-\frac{c+is}{2}\right).
\end{equation}
In this notation $R_{\mathrm{st}}=2\operatorname{Re}[I(1/2-a,s)+I(-1/2-a,s)]$ and $R_{\mathrm{op}}=2\operatorname{Re}[I(1/2-2a,s)+I(-1/2,s)]$. The scaled complementary-error form is useful because it evaluates the same exact integrals without multiplying a very large exponential by a very small complementary-error value. Appendix~\ref{app:numerics} records the saved numerical checks; the analytic endpoint result does not depend on a fit to those values.

The projected operation changes the experiment once more. Its preparation contains $D(B)$, and the observed operator is translated after the projection. The fold $2[WS_B(x)+S_B(-x)]$ therefore depends on the cumulative clock weight $W(x)$, not on either exponential multiplier above. When $S_B$ is differentiable across zero, its two spectral slopes cancel and $W'(0^+)=-w(0)$ supplies the endpoint. When a cusp is present, that cancellation fails, as the explicit coefficient $10$ in the preceding subsection demonstrates. These are three distinct ways for a positive-energy clock to enter a bounded response. The endpoint method compares them through their folds while keeping each preparation and readout fixed.

\subsection{Changing the clock edge}

The condition $f(0^+)=0$ can be realized without removing the positive-energy restriction. The exponential wavefunction $f_a$ has a nonzero right trace and a Cauchy shift density. Multiply it by one power of clock energy and renormalize,
\begin{equation}
f_{1,a}(q)=2a^{3/2}q e^{-aq}\mathbf1_{q\ge0},\qquad
\int_0^\infty|f_{1,a}(q)|^2\,dq=1.
\end{equation}
Its right trace vanishes. In the same unitary Fourier convention used for $f_a$,
\begin{equation}
\widehat f_{1,a}(p)=\frac{2a^{3/2}}{\sqrt{2\pi}(a+ip)^2},
\qquad
K_{1,a}(p)=\frac{2a^3}{\pi(a^2+p^2)^2}.
\end{equation}
The density is normalized and falls as $p^{-4}$ rather than $p^{-2}$. This exact limiting case identifies the missing boundary term in the first integration by parts. It does not rely on assigning a value to one point of an $L^2$ equivalence class. It uses a regular half-line representative whose right trace really is zero.

The same half-line transform extends to polynomial edges. For a nonnegative integer $n$, a normalized wavefunction proportional to $q^n e^{-aq}$ has transform proportional to $(a+ip)^{-n-1}$, by the gamma integral. Its shift density falls as $|p|^{-2n-2}$. Each extra vanishing boundary jet raises the decay order under the requisite regularity. This family is a test of the state-dressing endpoint mechanism, not a theorem about all positive-energy clocks. In particular, it does not define the projected operation for a general wavefunction, nor does it establish the late-time return statement of Result~2.5 for a new clock.

The clock and matter edges must also be kept separate. In the smooth-spectrum comparison, the undressed matter transform is rapidly decreasing, and the exponential clock supplies the first derivative jump in the folded transfer. In the projected protocol, the derivative of the cumulative clock weight contributes $-w(0)S_B(0)$ while the matter slopes cancel only if $S_B$ is differentiable across zero. If the matter spectrum has a cusp, its slope difference survives in $g'(0^+)$. The explicit $w(q)=e^{-q}$ example produces $10$ instead of $2$ for exactly that reason. A measured inverse-square tail therefore identifies an endpoint of the \emph{specified combined protocol}; it does not by itself identify which factor generated it.

\subsection{Which records the return theorem controls}

The fixed-corner return has a useful measurement interpretation. A normalized positive operator corresponding to a fixed outcome bin is a bounded element of the observer algebra. Under the specified constructive model and leading clock, its expectation in a normal preparation tends to the expectation obtained after the trace-preserving conditional expectation $E_q$. The finite observer corner contains a clock-energy algebra $Q$, and $E_q$ leaves the clock-energy distribution intact. Thus the late comparison does not drive every preparation to the same scalar state. It removes the returned component orthogonal to $Q$ while retaining the preparation's energy distribution.

For a spectral measurement, normal unital positive compression of its effects gives a normalized positive operator-valued measure on the corner. A fixed measurable bin then inherits the bounded-record return under the stated compression and return hypotheses. This is a statement about one fixed effect at a time. If the bin itself is moved toward higher energy with $s$, it is a changing operator, outside the quantifier in Result~2.5. The formal fixed-bin result checks the positivity and normalization of the compressed effects and the conditional transfer of return; it takes the physical corner return as an input.

The distinction can be stated as a quantitative test for an energy mean. Truncate an outcome variable $x$ to $x_M=\max(-M,\min(x,M))$. The difference of two signed means obeys
\begin{align}
\left|\int x\,d\mu_s-\int x\,d\mu_\infty\right|
&\leq\left|\int x_M\,d\mu_s-\int x_M\,d\mu_\infty\right|\\
&\quad+\int_{|x|>M}|x|\,d\mu_s
+\int_{|x|>M}|x|\,d\mu_\infty .
\end{align}
For fixed $M$, the first term is controlled by bounded-record convergence. The other terms require an eventual uniform bound that vanishes as $M\to\infty$. This is the uniform-integrability hypothesis already stated above. The proof supplies a bridge from fixed bins to a measured mean when that hypothesis holds, but it gives no such bound for the interacting energy distribution in this paper. In particular it cannot replace the signed stress calculation needed in Section~\ref{sec:frw}.

%% file: sections/s4.tex
\section{Material observer}
% Lean scope and evidence cross-references revised by Codex at the author's request (2026-12-02).
\label{sec:material}

A real observer is a material body. In de Sitter space the cosmological constant pulls such a body apart while its self-gravity holds it together. This section collects what can be said about the stability of such bodies, model by model. Each result is stated for its own model and hypotheses. None of them gives a growth rate, an escape trajectory or a general stability criterion for real objects.

\subsection{The Newton--Hooke fluid sphere}

\paragraph{Results 3.1--3.2 (proved).}
Consider a homogeneous, incompressible fluid sphere of mass $M$ and radius $R$, held together by self-gravity in the Newton--Hooke limit, with outward acceleration $H^{2}r$. At $H=0$ the free surface supports the classical Kelvin modes of an incompressible sphere~\cite[\S\S\,55--58]{thomson-fluid}. Including the outward acceleration in the surface pressure condition gives
\begin{equation}
  \omega_\ell^{2} \;=\; \frac{2GM}{R^{3}}\,\frac{\ell(\ell-1)}{2\ell+1} \;-\; \ell H^{2}.
\end{equation}
Writing $r=\rho/\rho_\Lambda$, the shape mode $\ell\ge2$ is marginal at
\begin{equation}
  r \;=\; 2+\frac{3}{\ell-1}.
\end{equation}
For $\ell=2$ this gives $\omega_2^2=(16\pi G/15)(\rho-5\rho_\Lambda)$. The same density already occurs on the rotating Maclaurin sequence. For eccentricity $e$, Balaguera-Antol\'inez and Nowakowski found that the ratio of rotational to gravitational binding energy is $\beta=\tfrac23(\tfrac15-\rho_\Lambda/\rho)e^2+O(e^4)$~\cite[arXiv Eq.~(78)]{balaguera-nowakowski}. The leading term vanishes at $5\rho_\Lambda$. The angular-velocity relation of Balaguera-Antol\'inez, Mota and Nowakowski gives the same zero on its oblate branch~\cite[Eq.~(21)]{balaguera}. The earlier tensor virial equation also contains the quadrupole shift $-2H^2$ upon projection onto a trace-free displacement~\cite[arXiv Eq.~(72)]{balaguera-nowakowski}. For the unforced, nonrotating sphere the moving free surface gives a dynamical interpretation. All five quadrupole directions are neutral at $5\rho_\Lambda$ and have $\omega_2^2<0$ below it. The same calculation gives the thresholds for every $\ell\ge2$ and the strict mode count below.

The bulk Euler equation, the moving free surface and the potential jump of the displaced sphere supply the inputs to Lean. It eliminates the surface amplitudes, converts to $r$ and proves the threshold and strict count in Result~3.3. The dipole potential describes a translation of the centre, so the shape spectrum starts at $\ell=2$.

\paragraph{Result 3.3 (proved, with the strict cutoff).}
For $r>2$, shape mode $\ell$ is strictly unstable when $2\le\ell<1+3/(r-2)$. The largest strictly unstable multipole is
\begin{equation}
  L \;=\; \Big\lceil 1+\frac{3}{r-2}\Big\rceil - 1 ,
\end{equation}
and the number of strictly unstable shape directions is $(L-1)(L+3)=\sum_{\ell=2}^{L}(2\ell+1)$. The value $L=1$ is the empty case, with no shape strictly unstable. For $r\le2$, every shape multipole is unstable. For example, at $r=4$ we have $L=\lceil 2.5\rceil-1=2$, so all five quadrupole directions are unstable, since the quadrupole threshold is $r=5$. The count is verified only with this density-dependent strict cutoff. We do not claim it for an arbitrary cutoff.

Figure~\ref{fig:fluid-thresholds} displays the frequency sign directly. At $r=4$ the quadrupole lies below zero while the higher displayed multipoles lie above it; at $r=5$ the quadrupole is marginal and does not enter the strict count.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.72\linewidth]{figures/fluid_thresholds.pdf}
\caption{Fluid-sphere shape frequencies against $r=\rho/\rho_\Lambda$. The affine curves use the exact frequency law and the roots and slopes in the level-3 fluid output CSV for $\ell=2,3,4$. Circles mark the proved thresholds $r=5,7/2,3$; vertical lines and squares mark the $r=4$ instability and $r=5$ marginality checks. Negative $\omega_\ell^2$ indicates a strictly unstable mode in this specified Newton--Hooke fluid model.}
\label{fig:fluid-thresholds}
\end{figure}

\paragraph{Result 3.4 (proved).}
The spherical virial bound gives the equilibrium density floor $2\rho_\Lambda$~\cite[arXiv Eq.~(16)]{balaguera-nowakowski}. Assume a free surface and the stated nonnegative pressure profile. Then a free hydrostatic equilibrium exists if and only if $\rho\ge2\rho_\Lambda$. At equality the pressure vanishes. Lean derives the pressure profile and this sign test from the hydrostatic derivative and zero surface pressure.

\paragraph{Result 3.5 (unit conversion).}
As an arithmetic estimate, $\rho_\Lambda$ is about $3$--$4$ proton masses per m$^{3}$.

\paragraph{Discussion.}
At the quadrupole threshold the radius is
\begin{equation}
  R \;=\; \Big(\tfrac{2}{5}\Big)^{1/3}\Big(\frac{GM}{H^{2}}\Big)^{1/3} \;\approx\; 0.737\,R_{\mathrm{static}} .
\end{equation}
The corresponding density, $5\rho_\Lambda$ or about $18$ proton masses per m$^{3}$, is an illustration for today's $\Lambda$. This conversion assumes the homogeneous fluid model above.

\subsection{Damping and the instability index}

\paragraph{Results 3.6--3.7 (proved, restricted scope).}
Let $M$, $C$ and $K$ be constant, finite-dimensional, real symmetric matrices with $M\succ0$ and $C\succeq0$. The equation of motion is $M\ddot x+C\dot x+Kx=0$, with \emph{no gyroscopic terms}. The conclusions are as follows.
\begin{itemize}
  \item every root of $\det(s^{2}M+sC+K)$ in the right half-plane is positive and real;
  \item counted with algebraic multiplicity, these roots total $n_-(K)$, the number of negative eigenvalues of $K$, including when $K$ is singular (Result~3.6);
  \item for fixed $M$ and $K$, changing the Rayleigh damping $C\succeq0$ leaves this count unchanged (Result~3.7).
\end{itemize}
Lean proves the algebraic count and its invariance under a change of damping for this finite-dimensional Rayleigh pencil. They do not cover gyroscopic terms, frequency-dependent damping, or the continuum and exterior couplings of a body in de Sitter space. The gyroscopic and boundary-port extensions remain open (Section~8).

\subsection{Relativistic and elastic bodies}

\paragraph{Result 3.8 (proved with correction).}
The model is a nonrotating, isotropic perfect fluid with the hard equation of state (EOS) $p=\epsilon-\epsilon_s$, $\epsilon_s>0$. It has a regular centre, a surface with no thin layer, and a Kottler exterior. Hinderer matched the static even-parity quadrupole of a fluid star to its vacuum exterior~\cite{hinderer}. For a self-bound star the surface density gives a jump in the logarithmic derivative of the perturbation~\cite{postnikov}. Here we impose regularity at the Kottler cosmological horizon and match across the moving surface at fixed circulation. Define
\begin{equation}
  x=\frac{H^{2}R^{3}}{GM},\qquad u=\frac{2}{x}\ \text{(using the mean density)},\qquad \mathcal{C}=\frac{GM}{R}\downarrow0 .
\end{equation}
Then the static neutral crossing occurs at
\begin{equation}
  x_c \;=\; \frac{2}{5}+\frac{498}{875}\,\mathcal{C}+o(\mathcal{C}),
  \qquad
  u_c \;=\; 5-\frac{249}{35}\,\mathcal{C}+o(\mathcal{C}).
\end{equation}
The static interior, exterior and moving-surface expansions are physical inputs. Lean derives the crossing slopes from those expansions and their regularity along the neutral branch. No growth rate and no dynamical index follow. A nearby dynamical pair of modes would need a separate argument.

\paragraph{Result 3.9 (proved; static second variation).}
The model is a centred, homogeneous, incompressible, isotropic elastic ball. Its constant incremental shear modulus is $\mu$, its shear energy is $\mu\int e{:}e\,dV$, and it has a free surface and a hydrostatic undeformed reference. It is held by Newtonian self-gravity against outward acceleration $H^{2}r$. With $u=\rho/\rho_\Lambda$, the relaxed quadrupole is statically marginal at
\begin{equation}
  u+\frac{19\,\mu}{\rho H^{2}R^{2}} \;=\; 5 .
\end{equation}
Thomson's tidal deformation of a homogeneous incompressible sphere already contains the dimensionless rigidity $19\mu/(2\rho gR)$, where $g=GM/R^2$~\cite[p.~574]{thomson-rigidity}. The same factor appears in the degree-two Love numbers of the Kelvin sphere~\cite[Eq.~(31)]{melini}. Here we prescribe the quadrupolar normal displacement and let the incompressible interior relax. The minimizer has zero tangential traction. Since $u=2g/(H^2R)$, self-gravity and the relaxed shear reaction give $u[1+19\mu/(2\rho gR)]$ on the left of the crossing condition. The outward $H^2r$ force supplies the term on the right. Restricting the interior to an affine displacement gives $25$ in place of $19$. Given the trial-field admissibility and free-surface Green identity, Lean proves the variational minimum and the relaxed coefficient. This is a statement about the static second variation. It does not establish a strict nonlinear minimum or any dynamical behaviour.

\paragraph{Result 3.10 (proved; existence example).}
Take the centred, homogeneous, incompressible, shear-free Newton--Hooke ball at fixed $M$ and $R$, with $0<x<2/5$. Its local quadrupole stiffness is positive. Yet along one explicit, volume-preserving, prolate affine path, its energy is unbounded below. Lean verifies the local stiffness and the unbounded decrease along that path for the specified affine energy. It does not establish a unique barrier or saddle, a global threshold, a dynamical onset, or an escape trajectory.

\subsection{Coupling to a thermal bath}

\paragraph{Result 3.11 (conditional).}
Consider an isolated marginal coordinate $I$ coupled to a bath, and the ordered equilibrium mean-square increment
\begin{equation}
  \lim_{|t|\to\infty}\frac{1}{|t|}\,\lim_{k\downarrow0}\,
  \big\langle[I(t)-I(0)]^{2}\big\rangle_k \;=\; \frac{2T}{\gamma}.
\end{equation}
The Callen--Welton fluctuation--dissipation relation~\cite{callen-welton} connects the positive-temperature fluctuations to the dissipative response. The coefficient above uses its Ohmic limit. The inner limit is taken at fixed $t$, approaching from stable KMS equilibria with $k>0$. Lean proves the ordered limit given convergence at fixed time, the infrared spectral coefficient and the integrability bounds. Identifying a physical bath that supplies those inputs requires a coupling calculation. The result holds under all of the following hypotheses.
\begin{itemize}
  \item The bath is a stationary KMS linear-response bath at $T>0$.
  \item Its retarded response is passive, with a positive, finite Ohmic coefficient $\gamma$.
  \item The coordinate and force normalizations match, and the static bath shift is $P_k(0)=k$.
  \item The Ohmic behaviour is uniform near criticality at a fixed, nonzero coupling.
  \item The nonzero-frequency spectra are controlled, or an equivalent ultraviolet smearing is applied.
  \item No other singular modes affect the increments.
\end{itemize}
Whether the outgoing de Sitter bath satisfies these hypotheses is a separate coupling-matching problem, which remains open.

\subsection{Recoil and the excluded dipole}

A probe that recoils with small speed $v$, rapidity $\eta$, from the central geodesic separates from it as $\simeq(v/H)\sinh(Ht)$. The probe reaches the old horizon after proper time $H^{-1}\log\coth(\eta/2)$, where old static time diverges (ledger~4.6, proved with correction). It leaves any fixed central tube $Hr<\alpha<1$ at old static time $H^{-1}\log(1/v)+O_\alpha(H^{-1})$. The local curvature does not change along the way.

This motion is not a physical instability of the body. A common de Sitter isometry carries the geodesic and the invariant correlator together. A separately anchored linear coordinate, by contrast, has positive restoring stiffness when $\kappa>MH^{2}$. This is why the dipole is excluded from the shape-stability analysis above. A real object would also need a model of its material response.

\subsection{Surface elimination and the strict mode count}

The fluid calculation begins with the background force at the free surface. If $\rho_\Lambda=3H^2/(8\pi G)$, the self-potential and Newton--Hooke potential give
\begin{equation}
\Psi_0'(R)=\frac{GM}{R^2}-H^2R
=\frac{4\pi GR}{3}(\rho-2\rho_\Lambda),\qquad
p_0(r)=\frac{2\pi G}{3}\rho(\rho-2\rho_\Lambda)(R^2-r^2).
\end{equation}
This both establishes the pressure bound and identifies the surface force used by every shape mode. For an incompressible irrotational displacement $\xi=\nabla\chi$ with $\chi\propto r^\ell Y_{\ell m}$, let $\eta=\xi_r(R)=\ell\chi(R)/R$. The displaced surface is a density sheet. Matching the interior and exterior perturbations of the self-potential yields $\delta\Phi(R)=-4\pi G\rho R\eta/(2\ell+1)$. The Lagrangian free-surface condition $\Delta p=0$ then reduces the linearized Euler equation to
\begin{equation}
\omega_\ell^2\chi(R)=\Psi_0'(R)\eta+\delta\Phi(R).
\end{equation}
Substituting the sheet potential and $\eta$ gives the frequency in Result~3.1. The first term restores the Kelvin spectrum when $H\to0$. The second gives the outward tidal contribution. At $\ell=1$ this displacement simply moves the centre of the sphere. Its negative frequency squared describes recoil relative to a chosen origin, while $\ell\ge2$ changes shape.

The strict inequality for a negative shape frequency is $r<2+3/(\ell-1)$, or $\ell<1+3/(r-2)$ for $r>2$. At $r=5$ the quadrupole is marginal, so the strict count is zero. At $r=4$, only $\ell=2$ lies below the cutoff and its five real components are unstable. At $r=5/2$, the inequality is $\ell<7$. Multipoles $2$ through $6$ contribute $\sum_{\ell=2}^{6}(2\ell+1)=45$ directions. A ceiling rather than an ordinary floor at exact threshold keeps marginal modes out of the count.

\subsection{What damping and shear change}

The finite Rayleigh pencil admits a short sign argument. If $(s^2M+sC+K)v=0$, divide the scalar equation by $v^*v$ and write $m=v^*Mv>0$, $c=v^*Cv\ge0$, $k=v^*Kv\in\mathbb R$. For $s=a+ib$ with $a>0$, the imaginary part is $b(2am+c)=0$, so $b=0$. Thus every unstable root is positive and real. On the positive real axis $s^2M+sC+K$ increases strictly as a quadratic form. Each negative eigenvalue of $K$ crosses zero once, counted with multiplicity, while zero and positive eigenvalues never create a positive crossing. The min--max argument gives $n_-(K)$ and explains why varying a nonnegative Rayleigh matrix does not change the count.

The gyroscopic restriction is essential. Set $M=I_2$, $K=-I_2$ and $G_{12}=-G_{21}=3$. Then $n_-(K)=2$, but
\begin{equation}
\det(s^2I_2+sG-I_2)=s^4+7s^2+1
\end{equation}
from which both values of $s^2$ are negative. There is no open right-half-plane root. This exact 2D witness blocks a direct extension of the Rayleigh count to gyroscopic systems.

For the elastic ball, the coefficient $19$ comes from relaxing the interior displacement while holding its quadrupolar normal trace fixed. Write $\xi=f[U(r/R)Yn+V(r/R)\nabla_S Y]$ with $\int Y^2d\Omega=1$. The regular incompressible Stokes solution with free tangential traction is
\begin{equation}
U(s)=\frac{8s-3s^3}{5},\qquad V(s)=\frac{4s}{5}-\frac{s^3}{2}.
\end{equation}
It has $U(1)=1$ and vanishing tangential traction. Integration by parts shows that any solenoidal correction with zero normal trace increases the shear energy by $\mu\int|e(w)|^2dV$. The minimized radial reaction is $19\mu f/(5R)$. Adding the displaced gravitational sheet and the background pressure gradient gives the free normal-traction residual
\begin{equation}
T_n=\left[\frac{19\mu}{5R}+\frac25\rho\frac{GM}{R^2}-\rho H^2R\right]fY.
\end{equation}
Its zero is Result~3.9. The affine coefficient $25$ would constrain the interior to one trial deformation and therefore is not the relaxed static result.

The energy example of Result~3.10 makes a different distinction. Along the volume-preserving path $A(a)=\operatorname{diag}(a^{-1/2},a^{-1/2},a)$, $a\ge1$, let $x=H^2R^3/(GM)$ and $W_0=-3GM^2/(5R)$. Direct angular averaging gives
\begin{equation}
\frac{E(a)-E(1)}{|W_0|}=1-\frac{\operatorname{asinh}\sqrt{a^3-1}}{\sqrt{a^2-a^{-1}}}
-\frac{x}{6}(a^2+2/a-3).
\end{equation}
The expansion at $a=e^t$ begins with $(2/5-x)t^2/2$, which is positive for the stated range. At large $a$ the self-gravity term is $O(\log a/a)$ while the Newton--Hooke term is $-xa^2/6+o(a^2)$. Thus local positive stiffness and energy descent at finite deformation coexist in this functional. The path is a sequence of configurations, not an evolution.

For the conditional bath result, the low-frequency response has $P_k(\omega)=k-i\gamma\omega+O(\omega^2)$. The KMS fluctuation relation gives the low-frequency increment spectrum proportional to $2T\gamma/(k^2+\gamma^2\omega^2)$. Taking $k\downarrow0$ at fixed $t$ in the stable covariance, then using $\int_{\mathbb R}(1-\cos\omega t)/\omega^2\,d\omega=\pi|t|$, yields $2T|t|/\gamma$ with the stated Fourier convention. Control away from zero frequency is needed to exchange these limits with integration. The outgoing-channel potential and the physical mass-multipole coupling remain separate assumptions.

\subsection{An outgoing channel at marginality}

The diffusion formula can be tested in a specified exterior channel without treating that channel as the full material observer. Let the resolved coordinate $I$ couple through boundary value $q_R=gI$ to a scalar-type master field on $r_*\ge r_{*R}$ with potential $H^2\ell(\ell+1)/\sinh^2(Hr_*)$. The surface has $h=HR\in(0,1)$ and $r_{*R}=H^{-1}\operatorname{atanh}h$. Normalize the outgoing solution to $e^{i\omega r_*}$ at the horizon, and set $K(\omega)=-q'_R/q_R$. Conservation of its Wronskian current gives
\begin{equation}
-\frac{\operatorname{Im}K(\omega)}{\omega}=\frac1{|q_R(\omega)|^2}.
\end{equation}
The right side is positive for a nonzero outgoing solution. It identifies the passive boundary impedance in this normalization.

At zero frequency, $c=\coth(Hr_*)$ changes the wave equation to $\partial_c[(c^2-1)\partial_cq]=\ell(\ell+1)q$. The horizon-finite normalized solution is $P_\ell(c)$, while the second solution diverges at $c=1$. The outgoing solution approaches this regular one at a fixed surface radius as $\omega\to0$, because the potential has an integrable first moment in the Volterra equation. Thus the low-frequency transmission is
\begin{equation}
\Gamma_\ell(0;h)=P_\ell(1/h)^{-2},\qquad
\gamma=g^2P_\ell(1/h)^{-2}>0\quad(g\ne0).
\end{equation}
For a quadrupole, the finite-frequency expression is more explicit. With $z=\omega R$ it is
\begin{equation}
\Gamma_2(\omega;h)=
\frac{(z^2+h^2)(z^2+4h^2)}{(3-h^2-z^2)^2+9z^2},
\qquad \gamma_2=g_2^2\frac{4h^4}{(3-h^2)^2}.
\end{equation}
The small-$h$ barrier suppresses the coupling but leaves a positive zero-frequency transmission for every fixed $0<h<1$ and nonzero $g_2$. A proposed mass-multipole value for $g_2$ needs a separate physical matching calculation. The isolated sphere, the KMS property and the wave-channel impedance do not determine it.

The order of limits in Result~3.11 is visible in its fluctuation spectrum. With $\chi_k^R=1/P_k$ and the equilibrium half-sum spectrum $F_k$, detailed balance gives
\begin{equation}
F_k(\omega)=\coth\!\left(\frac{\omega}{2T}\right)
\frac{-\operatorname{Im}P_k(\omega)}{|P_k(\omega)|^2},\qquad
V_k(t)=\frac2\pi\int_0^\infty(1-\cos\omega t)F_k(\omega)\,d\omega.
\end{equation}
Under the stated uniform Ohmic bound, $F_k(\omega)$ is bounded by a constant times $\omega^{-2}$ near zero. At fixed $t$, the factor $1-\cos\omega t$ cancels that singularity, allowing $k\downarrow0$ inside the integral when the nonzero-frequency and ultraviolet conditions hold. At criticality, $\omega^2F_0(\omega)\to2T/\gamma$. Changing variables to $v=\omega|t|$ in the low-frequency part and using $\int_0^\infty(1-\cos v)v^{-2}dv=\pi/2$ gives the linear increment slope. The absolute-position covariance can diverge at criticality even though these increments have a finite limit.

The overdamped comparison $V_k(t)=2T[1-e^{-k|t|/\gamma}]/k$ makes the ordering unavoidable. If $k>0$ is held fixed, $V_k$ saturates as $|t|\to\infty$. Taking $k\downarrow0$ first at fixed $t$ instead gives $2T|t|/\gamma$. This is a model check of the limiting procedure, not a demonstration that an actual outgoing de Sitter bath has the required static shift, force normalization or ultraviolet control.

\subsection{From a displaced surface to a mode threshold}

The shape calculation can be reconstructed without an assumed restoring coefficient. The background potential is the sum of the sphere's self-potential and $\Phi_\Lambda=-H^2r^2/2$. For a uniform sphere, $\Phi'_0(r)=4\pi G\rho r/3$. Hydrostatic balance and the free-surface condition therefore give
\begin{equation}
p'_0(r)=-\rho\left(\frac{4\pi G\rho}{3}-H^2\right)r,
\qquad p_0(R)=0.
\end{equation}
Integration produces the pressure profile displayed earlier. It is nonnegative throughout the ball exactly when $4\pi G\rho/3\geq H^2$, or $\rho\geq2\rho_\Lambda$. A formal surface mode calculated below this density is a mode of the stated equations, but the corresponding free nonnegative-pressure reference body is absent. This is why the hydrostatic and spectral thresholds are kept separate.

Now displace the surface by $\eta Y_{\ell m}$ with $\ell\geq2$. The density perturbation is concentrated on the moving boundary. Away from it, the perturbation of the gravitational potential solves Laplace's equation. Regularity at the centre selects $A r^\ell Y_{\ell m}$ inside, while decay outside selects $B r^{-\ell-1}Y_{\ell m}$. Continuity of the potential at $R$ and the jump in its radial derivative fix both coefficients. In particular,
\begin{equation}
\delta\Phi(R)=-\frac{4\pi G\rho R}{2\ell+1}\eta Y_{\ell m}.
\end{equation}
The factor $2\ell+1$ is the response of the self-gravity field to a surface harmonic. It is the step that distinguishes the shape spectrum from a test particle in the external Newton--Hooke force.

For an incompressible irrotational perturbation, take $\chi=A r^\ell Y_{\ell m}$ and $\xi=\nabla\chi$. The radial displacement is $\eta=\ell\chi(R)/R$ in the harmonic coefficient. Linearized Euler balance expresses the Lagrangian pressure at the moved surface as the sum of $\omega^2\chi(R)$, the background surface force times $\eta$, and the self-potential perturbation. Setting that pressure to zero gives
\begin{align}
\omega_\ell^2
&=\frac{\ell}{R}\left[\frac{GM}{R^2}-H^2R
-\frac{4\pi G\rho R}{2\ell+1}\right]\\
&=\frac{2GM}{R^3}\frac{\ell(\ell-1)}{2\ell+1}-\ell H^2.
\end{align}
The first line displays the two gravitational contributions separately. The second line uses $M=4\pi\rho R^3/3$ and is the mode formula of Result~3.1. Setting $H=0$ recovers the Kelvin restoring spectrum. Setting $\ell=1$ removes its self-gravity shape term and leaves only motion of the centre relative to the chosen origin. Both limits test the interpretation of the surface displacement.

To convert a neutral frequency into a density threshold, use $H^2=8\pi G\rho_\Lambda/3$ and $GM/R^3=4\pi G\rho/3$. Then
\begin{equation}
\frac{\omega_\ell^2}{\ell H^2}
=\frac{\rho}{\rho_\Lambda}\frac{\ell-1}{2\ell+1}-1.
\end{equation}
The vanishing point is $\rho/\rho_\Lambda=(2\ell+1)/(\ell-1)=2+3/(\ell-1)$. Higher multipoles approach the hydrostatic endpoint $2$ from above. For any fixed $r>2$, only finitely many shape harmonics have negative $\omega_\ell^2$, whereas at $r=2$ the formal frequencies are negative for every finite $\ell\geq2$. The strict cutoff formula earlier retains this distinction at a neutral mode, where $\omega_\ell^2=0$ does not contribute a growing direction.

The static elastic variation supplies a second limit of the same quadrupole question. If $\mu\to0$ at fixed $\rho,H,R$, its marginal equation becomes $u=5$, the fluid $\ell=2$ threshold. For positive $\mu$, the relaxed interior field raises the static stiffness by $19\mu/(\rho H^2R^2)$ in the stated normalization. The coefficient comes from solving interior Stokes balance and minimizing over solenoidal corrections with the same normal trace. A single affine trial field would give a different coefficient and would not answer this free-boundary minimization problem. The resulting static statement cannot by itself be inserted into the dynamical Rayleigh pencil, since a mass matrix and a mode evolution for the elastic perturbation have not been established in the sources.

The formal checks follow these boundaries. The fluid-mode algebra, strict harmonic count, and the finite-dimensional Rayleigh-pencil root count are checked under their respective inputs. For the elastic calculation, Lean checks the threshold arithmetic and proves minimality from admissibility and the Green identity. The Stokes field and physical free-surface matching supply those variational inputs. The relativistic check concerns the hard-EOS \emph{static} quadrupole matching coefficients. None of these checks identifies a material body with the outgoing bath of Result~3.11 or promotes its conditional diffusion law to an observed instability.

\subsection{Relativistic matching at a moving surface}

The Newton--Hooke quadrupole threshold has a static relativistic continuation in one specified equation-of-state model. To locate it, one must match three objects in a fixed order. Integrate the regular interior even-parity perturbation from the centre, account for the displaced density sheet at the free surface, and then compare with the exterior solution selected by regularity at the cosmological horizon. Matching the interior and exterior logarithmic derivatives on the undeformed coordinate sphere would omit the sheet and give a different neutral point.

Write $\mathcal C=GM/R$ and $x=H^2R^3/(GM)$. For the hard equation of state $p=\epsilon-\epsilon_s$ at fixed circulation, the interior logarithmic derivative $y=rZ'/Z$ has the weak-compactness form
\begin{equation}
y_-(R)=2+\mathcal C\,\frac{16x-4}{7}+O(\mathcal C^2).
\end{equation}
The leading value two is the regular quadrupole power at the centre. The free surface has a finite density step. Its displacement is fixed by the angular Euler equation and the vanishing Lagrangian enthalpy perturbation. Integrating the polar field equation through that moving sheet gives
\begin{equation}
[y]_-^+=-\frac{3}{1-x}+\frac35\mathcal C+O(\mathcal C^2).
\end{equation}
This jump is finite even as $\mathcal C\to0$. It must therefore be included before the Newtonian intercept is read from the matching condition.

Outside the star the metric is Kottler. The static quadrupole has two exterior solutions, but only one is regular at the cosmological horizon. Factoring $Z=fr^{-3}v$ converts its equation to $(f^3r^{-4}v')'=30\mathcal C f^2r^{-7}v$. The horizon condition requires finite $v$ and $f^3r^{-4}v'\to0$. Integrating inward from that endpoint gives $v'(R)/v(R)=-5\mathcal C+o(\mathcal C)$ in the stated limit, hence
\begin{equation}
y_{\mathrm{hor}}(R)=-3-(3+2x)\mathcal C+o(\mathcal C).
\end{equation}
Horizon regularity is a boundary condition on a static homogeneous perturbation. It does not by itself specify the time evolution of a perturbed star.

The neutral surface is the zero of $D=y_-+[y]_-^+-y_{\mathrm{hor}}$. Combining the three pieces gives
\begin{align}
D_0(x)&=5-\frac3{1-x},\\
D_1(x)&=\frac{16x-4}{7}+\frac35+3+2x,
\qquad D=D_0+\mathcal C D_1+o(\mathcal C).
\end{align}
The leading root is $x_0=2/5$. Since $D_0'(x_0)=-25/3$ and $D_1(x_0)=166/35$, the root shift is $-D_1/D_0'=498/875$. Converting with the mean-density relation $u=2/x$ gives $u_c=5-(249/35)\mathcal C+o(\mathcal C)$. The sign of the density shift is downward in this specified hard-EOS quadrupole problem. It is not a claim about every relativistic equation of state or every multipole.

\subsection{Why the elastic coefficient is relaxed}

The elastic quadrupole asks a different static question. Hold the normal displacement at the free surface fixed and allow all regular incompressible interior fields consistent with it. In unit-ball coordinates write the trial displacement using a harmonic quadratic $S=|X|^2Y$ as $\xi/f=a\nabla S+b|X|^2\nabla S+cXS$. The static Stokes equation introduces a pressure coefficient $d$. Incompressibility, interior balance, normal trace and free tangential traction give
\begin{equation}
4b+5c=0,\quad d=10b+2c,\quad
2a+2b+c=1,\quad 2a+4b+c=0.
\end{equation}
Their solution is $(a,b,c,d)=(4/5,-1/2,2/5,-21/5)$, equivalent to the radial functions $U$ and $V$ shown earlier. A correction $w$ with zero normal trace and zero divergence has no cross term with this equilibrium field after integration by parts. Its excess quadratic energy is $\mu\int|e(w)|^2dV$. Thus the displayed field minimizes the shear energy subject to the stated boundary displacement, up to the rotational zero directions.

The minimized shear reaction is $19\mu f/(5R)$. It must be combined with the gravitational potential of the displaced mass sheet and the background pressure gradient at the moved surface. The three terms yield the normal residual $T_n$ displayed above. The corresponding fixed-volume energy check requires a second-order correction to the surface radius; otherwise the apparent quadratic energy would include a volume change. In the chosen harmonic normalization, the separate coefficients are
\begin{equation}
Q_{\mathrm{el}}=\frac{19\mu Rf^2}{10},\qquad
Q_{\mathrm{grav}}=\frac{\rho R^2g f^2}{5},\qquad
Q_H=-\frac{\rho H^2R^3f^2}{2},
\quad g=\frac{GM}{R^2}.
\end{equation}
Their sum has the sign of $u+19\mu/(\rho H^2R^2)-5$. Both traction and energy therefore locate the same static crossing. The limit $\mu=0$ returns the fluid quadrupole threshold, but neither calculation supplies the inertia and radiation boundary conditions needed for a dynamical elastic growth rate.

\subsection{A bath can change the response without changing a static sign}

The finite Rayleigh count assumes a constant positive semidefinite damping matrix. A passive bath is more naturally represented by extra coordinates or a frequency-dependent boundary response. In a finite positive bath block, the quadratic form can be completed as the sum of a reduced stiffness form and a positive square. Eliminating the bath changes the effective static stiffness through its Schur complement. The formal finite-bath result checks this square completion and its negative index under the supplied positive block. It does not say that the thermal environment of a particular sphere supplies that block, or that the resulting response is Rayleigh damping at all frequencies.

The Ohmic limit in Result~3.11 has a separate low-frequency mechanism. If a bath spectral density behaves as $\rho(\lambda)\sim c/\sqrt\lambda$ near a positive edge and is integrable to a finite cutoff, then the subtracted term satisfies
\begin{equation}
s^2\int_0^\Lambda\frac{\rho(\lambda)}{\lambda+s^2}\,d\lambda
=\pi c\,s+o(s)\qquad(s\downarrow0).
\end{equation}
The linear term is the source of an effective friction coefficient in that specified scalar model. The formal edge check assumes the spectral limit and proves this asymptotic relation; it does not derive the spectrum from the outgoing de Sitter master field. The explicit Legendre transmission calculation earlier supplies a candidate positive low-frequency channel for a fixed nonzero coupling. To combine it with the equilibrium diffusion law, one must still match the physical quadrupole force and coordinate, fix the static shift and control the rest of the spectral integral. These are the physical inputs named in Section~\ref{sec:open}.

\subsection{Index and bath limits}

The Rayleigh index is an ordered crossing of real symmetric forms. For real $s\geq0$, define $P(s)=s^2M+sC+K$. If $0\leq s_1<s_2$, then
\begin{equation}
P(s_2)-P(s_1)=(s_2^2-s_1^2)M+(s_2-s_1)C\succ0.
\end{equation}
The strict positivity follows from $M\succ0$, even when $C$ has a kernel. Every ordered eigenvalue of $P(s)$ is continuous and strictly increasing. At $s=0$ the negative eigenvalues are those of $K$, while every eigenvalue is positive for sufficiently large $s$. Each negative branch crosses zero once, with coincident crossings counted by their kernel dimensions. A zero eigenvalue of $K$ sits at the endpoint and contributes no open-right-half-plane root. The imaginary-part argument given earlier excludes nonreal roots with positive real part. Together these facts give the algebraic count $n_-(K)$ in the stated finite symmetric pencil, including singular $K$ and noncommuting $C$.

Replacing $C$ by another positive semidefinite matrix changes crossing locations but leaves $P(0)=K$ and the strict order for $s>0$. Hence the count is unchanged if $M$ and $K$ are fixed. A temperature change in a physical body could also change its stiffness, static bath shift or material parameters. The theorem does not imply temperature independence of the count in such a system. A gyroscopic matrix is antisymmetric rather than positive in this order; the explicit two-coordinate example shows that the index can then fail.

For a finite bath, the static operation is a Schur complement before any dynamical index is considered. Let the body coordinate be $b$, the bath coordinate $y$, and suppose the bath stiffness block $A$ is positive definite. With a coupling block $B$, completing the square gives
\begin{equation}
\begin{pmatrix}b\\y\end{pmatrix}^{\!*}
\begin{pmatrix}K_0&B^*A^{1/2}\\A^{1/2}B&A\end{pmatrix}
\begin{pmatrix}b\\y\end{pmatrix}
=b^*(K_0-B^*B)b+\|A^{1/2}y+Bb\|^2 .
\end{equation}
The minimized static stiffness is $K_0-B^*B$. The positive square contributes no negative directions; the negative index is carried by the reduced form. This is the finite-bath algebra checked under the supplied positive block. It clarifies why a measured static stiffness can already include a bath shift. It is not a proof that the outgoing channel has this finite-dimensional realization, and its dynamical memory kernel need not be a constant Rayleigh matrix.

The limiting operations in the bath calculation are correspondingly distinct. The static Schur complement asks how the bath relaxes at zero frequency. The Ohmic edge asks for the first term as frequency approaches zero after that shift has been included. Critical diffusion asks for $k\downarrow0$ within stable KMS equilibria before $|t|\to\infty$. Reversing the last two limits produces saturation rather than linear growth in the overdamped comparison. Each step needs its own control of the bath; a positive transmission coefficient fixes only the sign of one low-frequency piece.

%% file: sections/s5.tex
\section{Can a prepared universe reach the de Sitter expanding branch?}
% Lean scope and evidence cross-references revised by Codex at the author's request (2026-12-02).
\label{sec:frw}

A prepared state carries some excitation. In a contracting phase that excitation is blueshifted, and it could stop a closed universe from bouncing onto the expanding de Sitter branch. This section separates two questions. The first is dynamical. Given a radiation load, does the universe bounce? Results~4.1 and~4.2 answer this for a \emph{given} radiation constant $k$. The second asks which $k$ a prepared quantum state actually produces. That question remains open.

\subsection{Closed FRW with a given radiation constant}

\paragraph{Result 4.1 (proved).}
Consider a nondimensional closed Friedmann--Robertson--Walker (FRW) universe with cosmological constant $\Lambda$ and a \emph{given} radiation constant $k$. The scale factor obeys
\begin{equation}
  \dot a^{2} \;=\; a^{2}-1+\frac{k}{a^{2}},
  \qquad
  \ddot a \;=\; a-\frac{k}{a^{3}},
  \qquad\text{equivalently}\qquad
  (a^{2})'' \;=\; 4a^{2}-2 .
\end{equation}
Harrison classified Friedmann solutions by their turning points and asymptotic static states~\cite{harrison}. For a radiation fluid with a cosmological constant, the turning radii in our normalization obey
\begin{equation}
  a^{2} \;=\; \frac{1\pm\sqrt{1-4k}}{2},
\end{equation}
and they count as turning points only when they are real and satisfy $a^{2}>0$. Take contracting data at large radius, with $a^{2}>1/2$. These bounce, with the velocity strictly reversing in finite time, if and only if $k<1/4$. At the critical value $k=1/4$ the root is double. The contracting large-radius solution then approaches it with no reversal in finite time, and in the stated clock the outer gap decays exactly as $(y_m-1/2)e^{-2t}$.

\paragraph{Result 4.2 (proved).}
On the small-radius branch, a solution can collapse even when $k<1/4$. Lean solves the given-$k$ Friedmann system in $a^2$, proves the outer reversal criterion and its critical asymptote, and constructs a contracting inner solution reaching zero for $0<k<1/4$. Treating the source as a radiation fluid with constant $k$ is the physical input to both results.

Figure~\ref{fig:frw-trajectories} shows why the initial branch matters. For the same subcritical $k=0.16$, the outer orbit reverses while the inner orbit reaches zero; the critical outer orbit only approaches $a=1/\sqrt2$ as $t\to\infty$.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.72\linewidth]{figures/frw_trajectories.pdf}
\caption{Given-charge FRW scale factors. The outer $k=0.16$ samples come from a new level-4 DOP853 rerun, while the $k=1/4$ critical and $k=0.16$ inner curves evaluate the proved exact $a^2$ solution recorded with the figure data. The dotted line is the double-root radius $a=1/\sqrt2$. The marked outer bounce is numerical at $t=1.57402056877$; the branch classification and critical asymptote are proved for assigned $k$. The collapse curve terminates at $a=0$ by the exact solution, not by numerical integration through the singularity.}
\label{fig:frw-trajectories}
\end{figure}

\paragraph{Scope.}
Results~4.1 and~4.2 concern initial data with a given $k$. They do not derive $k$ from a quantum state. For given $k$, the quantity $Q=3k/a^{4}$ is a specified geometric observable, not a measured property of a prepared state.

\subsection{From a prepared state to the load \texorpdfstring{$k$}{k}}

\paragraph{Result 4.5 (proved; finite-cutoff scope).}
Anderson and Mottola computed the stress from particle creation for adiabatic states initialized during global de Sitter contraction~\cite{anderson-mottola}. Here we compare two switches of the same cubic interaction on a common final slice. At a common finite mode cutoff, the prepared order-$\lambda_3^{2}$ stress satisfies its Ward identity and is conserved \emph{after switching}. For a homogeneous signed stress difference, the radiation-charge test is
\begin{equation}
  \big(a^{4}\rho\big)' \;=\; h\,a^{4}\,(\rho-3p),
  \qquad h=\frac{\dot a}{a}.
\end{equation}
A constant radiation charge therefore needs the trace combination $\rho-3p$ to vanish. Lean derives the triangle identity from the supplied mode equations, Wronskians and switched amplitudes, then sums it at one common finite cutoff. The perturbative stress and its subtraction prescription come from the field calculation. Subtraction insertions are taken at a common final time. History-dependent insertions would need separate treatment. The result does not reach the renormalized continuum.

\paragraph{The continuum load.}
Whether the prepared state yields a conserved, renormalized continuum load $k$ is \emph{open}. With $q=\alpha a^{4}\Delta\rho$ as the dimensionless load, its time derivative is
\begin{equation}
  \frac{dq}{dt} \;=\; hD, \qquad D \;=\; \alpha\,a^{4}\,(\Delta\rho-3\Delta P).
\end{equation}
The sign of its value $D_m$ at the matching slice cannot be certified; the present interval bound still admits zero. Given conservation, Lean derives the charge derivative above. A nonzero trace at a contracting matching slice therefore gives nonzero local drift. If the matching charge converges and the integrated trace converges uniformly, Lean also proves convergence of the transported charge (row 4.11). The continuum trace sign and the accumulated drift along the coupled history remain open.

\paragraph{Numerical run (numerical).}
In the width-three run with cutoff $K=256$, the matched charge was $0.177303$. Its net increase up to the first bounce was about $1.28\times10^{-4}$, and its largest sampled excursion from the matching value over that interval was $5.04\times10^{-4}$. These are values from a single finite-cutoff run. They carry no continuum or time-uniform error bound, and they do not establish that $k$ is conserved.

\subsection{Preparation time and observation time}

Two treatments of the contracting phase differ in where the preparation sits in time. Marolf and Morrison evolve local correlations after a smooth switch-on over a finite interval~\cite{marolf}. Krotov and Polyakov instead move the switch-on into the contracting past and observe at a fixed time~\cite{krotov}. Because they answer different questions, both conclusions can hold at once.

During contraction an assigned radiation load is blueshifted as $a^{-4}$. This is why the value of $k$ matters for whether the universe bounces. The thermal clicks of Section~\ref{sec:restricted} do not supply $k$; they come from a stationary state with a different stress prescription.

\subsection{Open questions}

\paragraph{Open 4.3.}
Can a positive-energy clock read out the Krotov--Polyakov radiation load? And, at leading order, could the clock erase it?

\paragraph{Open 4.4.}
Do the collapse-phase numbers depend on the cutoff, and if so, how? The nested finite nonnegative number sums for fixed data are proved, and the fixed-data number-sector sum is monotone. Whether the net stress and the fate of the universe depend on the cutoff, and their continuum limit, remain open.

\subsection{Exact motion with an assigned charge}

Set $x=a^2$. Its second-order equation is linear,
\begin{equation}
\ddot x=4x-2,\qquad x(t)=\frac12+A e^{2t}+B e^{-2t}.
\end{equation}
The first integral fixes the product of $A$ and $B$ through the given $k$. At $k=1/4$, the contracting outer solution has $A=0$ after a shift of time origin, so $x-1/2$ decays as $e^{-2t}$ and never changes sign at finite time. For $0<k<1/4$ the first integral factorizes as
\begin{equation}
\dot a^2=\frac{(a^2-x_-)(a^2-x_+)}{a^2},\qquad
x_\pm=\frac{1\pm\sqrt{1-4k}}2.
\end{equation}
The open interval $(x_-,x_+)$ is forbidden. Contracting outer data approach $x_+$, where $\ddot a>0$, and reverse. Contracting inner data approach zero. At $k>1/4$ there is no real turning point. This classification is independent of the origin of $k$.

The recorded solver check uses $a(0)=2$ and $\dot a(0)=-\sqrt{3+k/4}$. At $k=0.16$ it finds $t_{\mathrm{bounce}}=1.5740205688$ and $a_{\mathrm{bounce}}=0.8944271910=\sqrt{0.8}$, with maximum Friedmann residual $2.50\times10^{-15}$. At $k=0.36$ it stops at $a=0.01$, $t=2.1252829700$, with negative velocity $-59.99166692$ and a scaled constraint residual $2.49\times10^{-12}$. These numbers check the assigned-charge equations; they do not infer a charge from a state.

\subsection{The matching-slice stress}

A prepared quantum state requires a signed comparison. The fixed order-$\lambda_3^2$ construction uses remote and reference smooth switches of the same cubic interaction, free Euclidean modes and Wick ordering, and a common final geometry up to the matching slice. Both switches end before that slice. Their energy difference includes number, anomalous pair, interaction and quadratic-history terms. At a common finite mode cutoff the triangle Ward identity has a switch-work term proportional to $G'\operatorname{Im}(AU)$. After switching, $G'=0$ and the finite stress difference is conserved. Its charge nevertheless obeys
\begin{equation}
\dot q=hD,\qquad q=\alpha a^4\Delta\rho,\qquad
D=\alpha a^4(\Delta\rho-3\Delta P).
\end{equation}
Stress conservation alone does not make $q$ a constant radiation coefficient. The signed trace must vanish in the relevant interval.

The common-cutoff analysis establishes a limit for fixed order-$\lambda_3^2$ state-difference energy and pressure on the matching slice. For fixed preparation parameters its remainder is bounded by $C_{\mathrm{prep}}/K$ for an unevaluated finite constant. This gives a continuum matching energy in the stated subtraction scheme, but no certified sign for the continuum trace and no time-uniform charge bound on the coupled evolution. At $K=128,192,256$, the dimensionless matching energies are respectively $0.08031551$, $0.13966242$ and $0.17730255$; the corresponding signed traces are $-0.05772499$, $-0.07483195$ and $-0.09581817$. The variation shows why positive number-sector monotonicity cannot decide the net stress.

The most recent signed enclosure in the supplied record centres the continuum trace at $-0.09671324$, but its total upward error allowance is $629.59887$. A sign inference would require an allowance below $0.09671324$. The sign is therefore not established in the sources. The $K=256$ charge history remains a single finite-cutoff trajectory and does not turn the matching value into the constant $k$ used by the bounce theorem. Appendix~\ref{app:k} gives the components and error test.

\subsection{A branch calculation with the charge specified}

The exact solution for $x=a^2$ makes the branch label a property of initial data, rather than a property of the discriminant alone. Its first integral is
\begin{equation}
\dot x^2=4(x^2-x+k),\qquad
x=\frac12+Ae^{2t}+Be^{-2t},\qquad
AB=\frac{1-4k}{16}.
\end{equation}
For $0<k<1/4$, the product is positive. Choosing $A,B>0$ gives an outer solution with a minimum. By translating the origin of time to that minimum, it becomes
\begin{equation}
x_{\mathrm{outer}}(t)=\frac12+
\frac{\sqrt{1-4k}}{2}\cosh\bigl(2(t-t_b)\bigr).
\end{equation}
Its minimum is $x_+$, the larger root. The derivative changes sign there, so a contracting outer solution reverses in finite proper time. Choosing $A,B<0$ instead gives $x_{\mathrm{inner}}=1/2-[\sqrt{1-4k}/2]\cosh(2(t-t_c))$. This branch has a maximum $x_-$ and reaches $x=0$ on either side of that maximum. The same $k$ therefore allows a bounce for one set of data and collapse for another. A statement about the value of $k$ alone cannot decide the fate without the branch selection.

At $k=0.16$, the two turning values are $x_+=0.8$ and $x_-=0.2$. Starting from $a(0)=2$ on the contracting outer branch sets $x(0)=4$ and gives
\begin{equation}
t_b=\frac12\operatorname{arcosh}\!\left(\frac{4-1/2}{0.3}\right)
=1.5740205688.
\end{equation}
The exact turning radius is $a_b=\sqrt{0.8}$. These expressions explain the recorded solver values without using the solver to establish the bounce criterion. At $k=1/4$, the product $AB$ vanishes. The contracting outer choice has $A=0$ and $B>0$, hence $x-1/2=Be^{-2t}$. Its velocity approaches zero only as $t\to\infty$. At $k>1/4$, the quadratic $x^2-x+k$ is strictly positive for real $x$, so the contracting solution has no turning radius. This classification uses the assigned radiation load at every step.

The charge derivative shows exactly what would be needed to use this example for a switched state. For a signed, homogeneous stress difference after switching, the Ward equation is $\dot\rho+3h(\rho+P)=0$. Differentiate $q=\alpha a^4\Delta\rho$ and substitute that equation. One obtains
\begin{equation}
\dot q=\alpha h a^4(\Delta\rho-3\Delta P).
\end{equation}
Thus stress conservation is weaker than constancy of a radiation charge. A trace-free difference has the required form on a time interval with the stated subtraction. A nonzero signed trace changes the charge even though the stress is conserved. A single zero of the trace on the matching slice would also be insufficient for interval constancy. This is the precise junction between the worked FRW solution and the quantum preparation.

The width-three preparation supplies a useful test of that junction. Its remote and reference states begin in the same free Euclidean vacuum, use the same cubic interaction and Wick ordering, and differ in their smooth switch histories. Both switches finish before the matching slice, where the geometry and final Hamiltonian agree. The difference stress at a common finite cutoff contains a number term, an anomalous pair term, the cubic interaction term, and a quadratic mass-history term. The signed sum matters. At $K=256$, the pair plus history contributes only $-0.00024033$ to the dimensionless matching energy but $-0.0962971$ to the dimensionless trace. It is therefore possible for a small energy correction to control the failure of a radiation equation of state. The finite-cutoff Ward identity certifies the conservation step after switching; it does not cancel this trace.

The continuum matching-slice calculation establishes convergence of the signed energy and pressure at fixed preparation parameters with an unevaluated $C_{\mathrm{prep}}/K$ bound. The numerical trace at $K=256$ is $-0.09581817$, but the current combined tail and numerical enclosure is much wider than its magnitude. A certified negative continuum trace would require an error smaller than the signed residual at a chosen cutoff. Even that would establish charge drift on a neighborhood with $h\ne0$, not a complete coupled evolution. Conversely, a constant-load approximation through the outer turning point needs a time-uniform bound on the integrated signed trace, together with matching of the absolute reference stress to the gravitational source. Neither bound is established in the sources. The exact outer solution above remains the answer to a given-$k$ experiment.

\subsection{What the switched stress actually compares}

The preparation in the finite-cutoff calculation is a pair of histories, not an excited state compared with an unprepared vacuum. Both histories begin in the same free Euclidean state on the prescribed de Sitter geometry. The remote switch and the reference switch turn on the same cubic interaction at different times, and both finish before the matching slice $t_m$. At that slice the final Hamiltonians and geometry agree. This design makes $\Delta\rho$ and $\Delta P$ state differences with common local terms, while retaining the history dependence of the anomalous pair and mass counterterm. Subtracting two final stress tensors with different normal ordering or evaluating their insertions at different final times would be a different experiment.

The finite common cutoff $K$ applies to every leg of each mode triangle. For a normalized free mode $u_p$ with $u_p\dot{\bar u}_p-\bar u_p\dot u_p=i/a^3$, write the cubic amplitude of one history as $A_g$ and its switch as $g(t)$. Its evolution contains $\dot A_g=g a^3\bar U$, with $U$ the product of the three participating modes. The triangle energy and pressure constructed from this amplitude obey a Ward equation with a work term proportional to $\dot g\,\operatorname{Im}(A_gU)$. The two histories have separate work terms during their ramps. After both switches have ended, the work difference vanishes. The remaining number, pair, interaction and quadratic-history terms together obey
\begin{equation}
\Delta\dot\rho_K+3h(\Delta\rho_K+\Delta P_K)=0 .
\end{equation}
This is a conservation law for the complete finite sum. It does not say that each contribution is separately radiation-like.

The mass-history term is especially important for a signed comparison. In the specified finite-part convention its coefficient contains both a logarithmic cutoff term and the time integral weighted by $\log a$. Schematically, for a fixed external mode, it is proportional to
\begin{equation}
\begin{gathered}
\left[\log(2K/m)-1\right]J_p-J_p^a,\\
J_p=\int^{t_m}\!a^3(G^2-G_r^2)\bar u_p^2\,dt,\qquad
J_p^a=\int^{t_m}\!a^3\log(a)(G^2-G_r^2)\bar u_p^2\,dt .
\end{gathered}
\end{equation}
The same $K$, mass convention and final slice must be used in the pair sum and this insertion. The logarithmic pieces cancel in their signed combination. Dropping $J_p^a$ or retaining only the logarithm would move the finite matching value. The fixed-order comparison is therefore meaningful only with its stated common subtraction.

The recorded $K=256$ decomposition shows why the trace, rather than the energy alone, is the decisive observable. In units of $\alpha a_m^4$, the number, bare pair, history and interaction contributions to $\Delta\rho$ are approximately $0.17751418$, $-0.00042964$, $+0.00018930$ and $+0.00002870$. Their sum is $0.17730255$. For $\Delta\rho-3\Delta P$, the corresponding values are $+0.00036409$, $-0.06780889$, $-0.02848818$ and $+0.00011481$, summing to $-0.09581817$. The nearly cancelling pair and history energies become the dominant negative contribution to the trace. Positive occupation weights therefore do not determine the sign or constancy of the net radiation charge.

At fixed preparation parameters, a common-cutoff estimate bounds the matching energy and pressure remainder by $C_{\mathrm{prep}}/K$ for some finite but unevaluated constant. This establishes the existence of the matching-slice state difference in the stated order and scheme. It gives no numerically useful bound on the trace sign at $K=256$, since the constant is not enclosed. It also gives no uniform estimate on the later coupled geometry. A decisive calculation would enclose the signed sum of the pair plus history tail together with the other terms below the magnitude of the observed trace, then integrate the resulting trace on a specified bounce-decision interval. The present source record does neither, so the status of a state-derived constant $k$ remains open.

\subsection{A time-integrated charge test}

Even if a matching-slice charge were accurately determined, the bounce decision compares a history with the fixed-$k$ phase portrait. The relevant error is the signed drift from the slice to the proposed turning point. Let $X=\Delta\langle\phi^2\rangle/\lambda_3^2$ in the same fixed-order mode system and let $I$ denote its interaction contribution. The finite-mode trace identity gives, with the source convention of the matching calculation,
\begin{equation}
T=-\Delta\rho+3\Delta P
=\frac12\ddot X+\frac32h\dot X-m^2X-I.
\end{equation}
Since $\dot q=-\alpha h a^4T$, set $w=ha^4$ and integrate by parts once. The charge difference becomes
\begin{equation}
q(t)-q_m=-\frac{\alpha}{2}[w\dot X]_{t_m}^{t}
+\alpha\int_{t_m}^{t}
\left[\frac12(\dot w-3hw)\dot X+w(m^2X+I)\right]ds .
\end{equation}
The lower endpoint contains the prepared pair coherence. Dropping it because both switches are finished would be incorrect. The integral also has signed contributions, so bounding only occupations or absolute interaction energy would not give a sharp effective radiation load.

The archived trajectory illustrates interval dependence without certifying it. In the $K=256$ run the largest sampled excursion through the first reversal is about $5.04\times10^{-4}$, whereas the later return to the same radius $a_m$ has a charge change of about $0.01489664$. The first and later intervals answer different approximation questions. A claim that the assigned-$k$ solution approximates the prepared evolution through its first bounce needs a bound on the supremum of the signed primitive over exactly that decision interval, plus the initial matching error and the distance from the critical value $1/4$. No such continuum, time-uniform bound is established in the sources.

\subsection{What the matching limit controls}

The fixed-slice convergence result uses smooth switching and a common cutoff on all legs. Its mechanism is worth distinguishing from the missing drift bound. The difference between the two switch histories vanishes before the earlier switch and after both ramps. In the number sector, repeated integration by parts against the large sum of mode frequencies therefore makes the difference of creation amplitudes rapidly decreasing in that sum. The reference amplitude can have a common upper endpoint, but the signed difference of occupation numbers contains the rapidly decreasing history difference as a factor. The interaction term has the same high-frequency advantage.

The pair sector is less direct because its high internal-mode sum contains a logarithmic local term. Regrouping triangles by a marked external mode separates that term from a residual with a summable internal tail. The mass-history insertion has the opposite logarithm in the same subtraction scheme. Their cancellation must occur before the external-mode sum and before removing the common cutoff. The remaining bounds cover both external modes well below $K$ and those close to the cutoff, including triangles with a soft daughter. This is the content of the stated $C_{\mathrm{prep}}/K$ remainder for energy and pressure at fixed preparation parameters. It explains why a visually small pair energy at one cutoff is not enough to infer a small pair pressure or trace.

The proof takes the preparation interval to be compactly inside the de Sitter conformal-time range. Its mode estimates and constants can depend on that fixed interval. Sending the remote switch farther into the contracting past, changing the matching slice, or allowing a cutoff-dependent coupled geometry is outside the same uniform estimate. This matters for a proposed physical limit in which a preparation parameter and the ultraviolet cutoff vary together. The available convergence theorem establishes an instantaneous state difference in one fixed order and scheme. Extending it to a conserved radiation source requires a separate bound on the signed trace primitive on the chosen spacetime history. That extension is not established in the sources.

%% file: sections/s6.tex
\section{Large-\texorpdfstring{$N$}{N} semiclassical gravity}
% Lean scope and evidence cross-references revised by Codex at the author's request (2026-12-02).
\label{sec:largeN}

The previous sections treated the observer as an algebra, a clock or a body on a fixed or given background. Here the matter backreacts. We study the specified symmetric, positive-mass large-$N$ scalar model with nonminimal coupling $\xi R\phi^{2}$, in the semiclassical limit. Most results in this section are numerical. Each one holds only within its scheme, its numerical search window and its stated error control.

\paragraph{Result 5.1 (numerical).}
L\'opez Nacir and Rovner solved the renormalized gap and semiclassical Einstein equations together at leading order in $1/N$ for an $O(N)$ scalar in de Sitter space~\cite{lopez-nacir-rovner}. With our couplings and Hadamard subtraction, the gap equation at $H=1$ gives
\begin{equation}
  \sigma \;=\; 1.43978001873\times10^{-4}.
\end{equation}

\paragraph{Result 5.2 (numerical).}
A numerical search over the window $0.9\le H\le1.1$ found two de Sitter branches.
\begin{equation}
  H \approx 1
  \qquad\text{and}\qquad
  H \approx 0.997303950994 .
\end{equation}
The background solver uses the model's gap and Einstein equations with a common Hadamard subtraction. Interval brackets certify the two local solutions and their positive gaps (Appendix~\ref{app:numerics}). The interval proof gives uniqueness within each local box. Additional branches elsewhere in the search window or beyond it remain possible.

\paragraph{Result 5.3 (interval location at \texorpdfstring{$\alpha=0$}{zero additional coupling}).}
For the reference action with zero additional finite $R^2$ coupling ($\alpha=0$ in Result~5.4), the upper branch has a growing linear mode with rate
\begin{equation}
  \frac{s}{H} \;\approx\; 4.040946985\times10^{-4}, \label{eq:upper-growth-rate}
\end{equation}
which gives a linear e-folding time of about $2475\,H^{-1}$. The local interval for the raw determinant in Appendix~\ref{app:growth-location} fixes all ten significant digits. Lean (F08) proves real-zero existence given continuity and endpoint signs. Result~5.4 gives the root count as $\alpha$ varies.

\paragraph{Result 5.4 (certified in the stated band).}
On the two positive-gap backgrounds of Result~5.2, keep $\Lambda,G_NN,m_b^2,\xi,\lambda$ and the Bunch--Davies state fixed. Local covariance allows finite shifts of the Wick square by terms of mass dimension two~\cite{hollands-wald}. Matching the Wick square to the stated Hadamard prescription at $\mu=1$ for all $H,\sigma$ fixes the finite shift $a\sigma+bR$ relative to the geometric parametrix to $a=0$ and $b=1/(288\pi^2)$. The static condition $P(0)=-\partial_\sigma F|_H$ fixes the bubble subtraction. Since $\delta(\Gamma/N)/\delta\sigma=-\sqrt{-g}\,F/2$, the shift fixes the mixed action term $-\int d^4x\sqrt{-g}\,\sigma R/(576\pi^2)$ per field and its Weyl and stress contacts. These conditions leave the pure $R^2$ coupling free. A finite Weyl-squared coupling also remains free but drops out of this conformally flat homogeneous sector. The four-dimensional Euler term has zero bulk variation.

Write the additional Lorentzian action per field as $\Delta\Gamma/N=\alpha\int d^4x\sqrt{-g}\,R^2$, with $\alpha=0$ the Step D reference choice. Both de Sitter backgrounds solve the same static equations for every real $\alpha$. In the homogeneous band $\operatorname{Re}s>0$, $|s|\le3H$, the upper branch has exactly one growing root (real and simple) and the lower branch has none if and only if
\begin{equation}
    \alpha>\alpha_c,\qquad \alpha_c\simeq-1.85437491 .
    \label{eq:r2-range}
\end{equation}
At equality the lower branch has a root at $s=3H$. For every $\alpha<\alpha_c$ it has a real root with $0<s<3H$. Appendix~\ref{app:r2-certificate} defines $\alpha_c$ exactly and encloses it by interval arithmetic.

Lean (F16) proves a uniform spectral denominator bound, winding invariance for a nonvanishing boundary homotopy, and the root-count implication given the argument-principle identity. The field calculation fixes the retarded spectrum and determinant. The reference winding and interval margins give the count at $\alpha=0$. For variable $\alpha$, the counterterm variation, the boundary exclusion and the endpoint enclosures in Appendix~\ref{app:r2-certificate} establish the range outside Lean.

Figure~\ref{fig:spectrum-domain} shows the domain and the reference calculation at $\alpha=0$. Its lower panel resolves the numerical upper-branch root near the imaginary diameter, while the certificate concerns the number and multiplicity of roots throughout the full half-disk.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.72\linewidth]{figures/spectrum_domain.pdf}
\caption{Right half-disk in $z=s/H$ with $\operatorname{Re}z>0$ and $|z|\le3$. The blue contour gives the F16 count for the two local backgrounds, one simple real upper root and zero lower roots. The orange point marks the Step D upper root at $\alpha=0$. The lower panel enlarges the region near the origin. Appendix~\ref{app:growth-location} encloses its position to the ten digits in Eq.~\eqref{eq:upper-growth-rate}.}
\label{fig:spectrum-domain}
\end{figure}

\paragraph{Result 5.5 (proved).}
In the Ward calculation at $H=1$ and $q=4$, in the stated scheme and trace convention, the signs have distinct roles.
\begin{itemize}
  \item $-1/(12\pi^{2})$ is the \emph{inherited residual};
  \item $+1/(12\pi^{2})$ is the \emph{additive correction} in $f_\omega$.
\end{itemize}
Step B supplies the Wick-square sum rule and derives the local contact in this scheme. Given that sum rule and the inherited response, Lean obtains the residual and the unique additive correction at the Ward point. It also checks the linear acceleration identity from the supplied constraint and conservation derivative.

\paragraph{Result 5.6 (numerical).}
Lean differentiates the regular gap and trace equations along the branch (F10). Evaluating the resulting slope with the numerical background and Wick-square derivatives gives
\begin{equation}
  \frac{d\Lambda}{dH} \;\approx\; -19.488376961 .
\end{equation}

\paragraph{Result 5.7 (numerical).}
In the specified scheme, the light composite atom and its residue, and the heavy subtracted response, are computed numerically. The field-theory spectral decomposition supplies the atom and continuum. Given $0<\sigma<27/16$ and a positive normalization, Lean proves positivity of the light-atom location and coefficient (F09). The quoted spectral values use the numerical gap.

\paragraph{Result 5.8 (interval bound).}
The upper-branch background interval in Appendix~\ref{app:numerics} lies strictly above zero in $\sigma$.

\paragraph{Result 5.9 (proved for the sign; numerical input).}
The effective Newton coupling on the upper branch is positive. The sign is proved in Lean given the numerical Wick-square input $F\simeq263.868$, in the Hadamard $\mu=1$ scheme. The positivity therefore rests on that numerical input.

\paragraph{Scope of Results 5.1--5.9.}
Together, Results~5.8 and~5.9 show that a positive gap and a positive effective Newton coupling coexist with the growth found in Result~5.3. So neither positivity rules out the growing mode in this model. These results describe intrinsic linear response about a selected branch. They do not establish that a matched finite clock would see the growing mode, and they do not establish that it would not. That question is task~5.11 (Section~8). For the assumed large-$N$ powers and $s>0$, H32 proves that noise and disturbance both become negligible relative to the amplified seed when $2\delta<\beta<1/2$. A physical readout still requires a nonzero residue for the specified preparation and receiver. The dark-readout example of Section~7 (ledger~6.3) shows why an intrinsic pole and an observable signal are different questions.

\paragraph{Open 5.10.}
The full microscopic claim of ledger~5.10 is \emph{open}. Only reduced-scaling implications are proved, and only conditionally.
\begin{itemize}
  \item A reduced equation has a positive root, with the stated sign properties.
  \item Suppose $X=O(g^{-1/2})$, and independently assume $g\,\partial_H X\to L\neq0$. Then the stated scaling implication follows.
\end{itemize}
Lean proves the reduced positive-root and scaling implications under these assumptions. Establishing either asymptotic estimate for the microscopic model remains open. Whether a limit with vanishing mean and finite sensitivity exists remains a plausible but unchecked conjecture. Isolating the contribution of the light composite is a separate conjecture, also unchecked. We assert neither.

\paragraph{Two-way coupling and comparison.}
The coupling $\xi R\phi^{2}$ works in both directions. Geometry shifts the scalar gap, and the induced density and pressure feed back into the geometry. For comparison, Fr\"ob, Papadopoulos, Roura and Verdaguer find a decaying curvature perturbation after order reduction~\cite{frob}. Busch identifies a spurious root at the Planck scale for free fields~\cite{busch}.

\subsection{Gap, spectral response and constrained determinant}

The homogeneous model can be followed from its gap to its retarded response. In the specified normalization $G_NN=10^{-4}$, $m_b^2=0.1201$, $\xi=-0.01$, $\lambda=10^{-6}$, $\mu=1$ and $\Lambda=2.980095932692044$. The auxiliary potential is $U=3(\sigma-m_b^2-\xi R)^2/(2\lambda)$. At a de Sitter background $R=12H^2$ the gap and Einstein trace equations reduce to
\begin{align}
0&=\sigma-m_b^2-12\xi H^2-\frac{\lambda}{6}F,\\
0&=4\Lambda-12H^2-\kappa\left[-m_b^2F+
\frac{(\sigma-2H^2)^2}{32\pi^2}-\frac{H^4}{240\pi^2}\right],
\end{align}
where $\kappa=8\pi G_NN$ and the Hadamard $\mu=1$ Wick square is
\begin{equation}
F=\frac{\sigma-2H^2}{16\pi^2}
\left[\psi\left(\tfrac32+\nu\right)+\psi\left(\tfrac32-\nu\right)
+2\gamma_E-1+\log H^2\right],\qquad
\nu=\sqrt{\tfrac94-\sigma/H^2}.
\end{equation}
These equations define the local branch search. The positive $\sigma$ in Result~5.1 is a gap of the scalar background, while an unstable zero of the coupled response is a property of a different operator.

The de Sitter product formula of Bros, Epstein and Moschella~\cite{bros-epstein-moschella} gives one light complementary-series atom and a positive principal-series continuum for this small gap. At $H=1$, set $q=s(s+3)$, $\nu_c=2\nu-3/2$ and $m_c^2=9/4-\nu_c^2$. In the supplied subtraction scheme the retarded bubble has the form
\begin{equation}
\Pi_R(s)=\Pi_R(0)-\frac{B_\nu q}{m_c^2(m_c^2+q)}
-q\int_0^\infty\frac{\rho_\nu(u)\,du}{(u^2+9/4)(u^2+9/4+q)},
\qquad \Pi_R(0)=-\partial_\sigma F.
\end{equation}
Here $B_\nu$ is the discrete residue and $\rho_\nu$ the nonnegative gamma-density given in Appendix~\ref{app:derivations}. The subtraction makes the continuum integrand decay as $u^{-3}$ after multiplication by its asymptotically linear density. It also fixes the local contact convention needed by the Ward relation.

Anderson, Molina-Par\'is and Mottola formulated linearized semiclassical gravity in de Sitter space using the retarded stress response of conformally invariant matter~\cite{anderson-molina-paris-mottola}. Our scalar gap also fluctuates, so we couple its linear response to the Einstein equation. For homogeneous perturbations set $z=s_{\mathrm{phys}}/H$, $q=z(z+3)$ and $Q=H^2q$. In the ordered variables $(\delta\sigma,\delta R)$ the reference matrix and its raw determinant are
\begin{equation}
M(s)=\begin{pmatrix}
1+\lambda\Pi_R/6&-\xi-\lambda f_R/6\\
-\kappa t_\sigma&-1-\kappa t_R
\end{pmatrix},\qquad D(s)=-\det M(s).
\end{equation}
The corrected mixed response obeys $f_R=f_\omega/[6(Q-4H^2)]$ away from $Q=4H^2$, with a regular divided-difference value at that point. The inherited Ward residual at $H=1$, $q=4$ is $-1/(12\pi^2)$ and the compensating additive contact in $f_\omega$ is $+1/(12\pi^2)$. Reversing this sign would change the determinant being counted. The raw determinant is kept without division by a matrix entry, so zeros of an auxiliary entry do not create artificial poles.

The saved Step B files contain refinement in finite-difference step and distance to the Ward point, as shown in Figure~\ref{fig:response-refinement}. They do not contain a cutoff sequence for a Ward residual, so the figure displays these two available checks with their actual abscissae.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.72\linewidth]{figures/response_refinement.pdf}
\caption{Mixed-response and Ward-point refinement checks from the saved level-5 Step B outputs. The upper panel shows numerical absolute errors in the static $F_H$ and $T_H$ derivatives against relative finite-difference step. The lower panel shows the numerical difference of the corrected mixed curvature response from its regular $q=4$ limit against $|q-4|$. These sampled trends check implementation of the proved contact identity; they are not a cutoff convergence sequence or a rigorous error enclosure.}
\label{fig:response-refinement}
\end{figure}

The $\alpha=0$ contour certificate uses $z=s_{\mathrm{phys}}/H$ and the half-disk $\operatorname{Re}z>0$, $|z|<3$. A rational atom reference has boundary modulus floor $0.8091798289$ on the lower branch and $1.0068838407$ on the upper. Analytic continuum and affine error bounds, rounded upward, total $0.02535011880$ and $0.02548421919$. Hence the respective raw determinant floors are $0.7838297101$ and $0.9813996215$, both strictly positive along the entire boundary. Homotopy transfers the rational winding, zero and one, to the full raw determinant. The proof also inventories the atom and continuum poles outside the half-disk. Appendix~\ref{app:growth-location} locates the unique upper zero by evaluating the same determinant on the real axis.

\subsection{The background and its subtraction scheme}

The background calculation first fixes the action parameters and the subtraction convention. The Wick square $F$ in the gap equation is renormalized in the Hadamard $\mu=1$ scheme. The coupled equations then determine a homogeneous scalar mass parameter $\sigma$ and curvature scale $H$. Changing $H$ changes both the explicit term $12\xi H^2$ and the mode sum in $F$. The positive $\sigma$ at $H=1$ is an output of this self-consistent background calculation. It is not a frequency of a growing mode.

The branch search gives the two identified positive-gap backgrounds within the stated $H$ window. Local interval brackets of radius $10^{-17}$ about the archived centres enclose the small algebraic root and verify one simultaneous solution in each bracket by gap signs and monotonicity. They do not prove that the entire window contains only two solutions. The upper branch has $H$ numerically equal to one in the printed precision and $\sigma$ near $1.43978001873\times10^{-4}$. The lower branch has $H$ near $0.997303950994$ and a larger positive gap. The branch names refer to $H$, not to a hierarchy of growth rates.

The same convention must be used when the background is perturbed. A finite change of the Wick-square subtraction would move the gap equation and the local response terms together. A spectral bubble evaluated with one subtraction cannot be inserted into a gravitational matrix built with another. Here the static subtraction is fixed by $\Pi_R(0)=-\partial_\sigma F$ at fixed $H$. The Weyl contact is completed in the same convention. At $q=4$ and $H=1$, the inherited residual is $-1/(12\pi^2)$ and the term added to $f_\omega$ is $+1/(12\pi^2)$. Their opposite signs are part of the matrix whose roots are counted. They are not estimates of numerical error.

\subsection{From the composite spectrum to a retarded bubble}

The scalar background produces a composite response with a light complementary-series atom and a principal-series continuum. The spectral decomposition is
\begin{equation}
G_\nu^2=B_\nu G_{\nu_c}+\int_0^\infty\rho_\nu(u)G_{iu}\,du,
\qquad \nu_c=2\nu-\frac32.
\end{equation}
The atom is relevant because its mass $m_c^2=9/4-\nu_c^2$ is small on the identified backgrounds. The continuum density is nonnegative in the supplied normalization. Appendix~\ref{app:derivations} gives the gamma-function expressions for $B_\nu$ and $\rho_\nu$. Both enter the retarded response. Keeping only the atom would change the determinant unless the omitted continuum were bounded in the same units.

At $H=1$, put $q=s(s+3)$ and $a=u^2+9/4$. A subtraction at $q=0$ yields
\begin{equation}
P(q)=p_0-\frac{Bq}{c(c+q)}
-q\int_0^\infty\frac{\rho(u)}{a(a+q)}\,du,
\qquad p_0=-\partial_\sigma F,\quad c=m_c^2.
\end{equation}
This expression makes the static value exact and separates the response into an atom denominator and a subtracted continuum. The source coupling has a factor $1/2$ that cancels the factor $2$ in the connected composite Wick contraction. Omitting either factor would alter the normalization of $P$.

The mixed curvature response must be regular at the Ward point $q=4$. Define the divided difference
\begin{equation}
L(q)=-\frac{B}{(c+4)(c+q)}
-\int_0^\infty\frac{\rho(u)}{(a+4)(a+q)}\,du.
\end{equation}
It equals $[P(q)-P(4)]/(q-4)$ away from $q=4$ and has value $P'(4)$ at that point. The Step D expression is $f_R(q)=[P(4)+(q-2x)L(q)]/6$, where $x=\sigma/H^2$. The corrected Ward relation identifies it with the Step C quotient in the same scheme. The quotient's apparent singularity at $q=4$ is removed by that contact identity. If the identity failed, the two determinant constructions would differ by a term proportional to $1/(q-4)$, so a root count from one could not be assigned to the other.

\subsection{The coupled matrix}

The perturbation contains both $\delta\sigma$ and $\delta R$. The upper row of $M(s)$ is the linearized gap equation and the lower row is the constrained Einstein response. A root of the scalar gap response alone is not the root reported in Result~5.4. Eliminating a row by division would also be unsafe at a zero of its pivot. We keep the raw determinant $D=-\det M$ throughout the count.

At $\alpha=0$ the local coefficients can be written in the same variable $Q=H^2q$ as the matrix. With $b=-m_b^2-(3\xi-1/2)Q$, they are
\begin{align}
a_\sigma&=\frac{\sigma-2H^2}{16\pi^2},\\
a_R&=-\frac{\sigma-2H^2}{96\pi^2}
-\frac{H^2}{1440\pi^2}-\frac{11Q}{2880\pi^2},\\
t_\sigma&=-bP+a_\sigma,\qquad t_R=bf_R+a_R.
\end{align}
They keep local Weyl and gravitational contacts beside the nonlocal bubble. Expanding $-\det M$ cancels the product $Pf_R$. The result is linear in each response,
\begin{equation}
D=C_0(q)+C_p(q)P(q)+C_f(q)f_R(q),
\end{equation}
where $C_0=1+\kappa a_R+\kappa\xi a_\sigma$, $C_p=\lambda(1+\kappa a_R)/6-\kappa\xi b$, and $C_f=\kappa(b+\lambda a_\sigma/6)$. Each coefficient is affine in $q$. This cancellation permits a direct bounded comparison with a rational atom reference; it does not remove the continuum from the physical calculation.

\subsection{A whole-boundary root count}

The reference certificate at $\alpha=0$ uses $z=s_{\mathrm{phys}}/H$ and $q=z(z+3)$ on the half-disk $\operatorname{Re}z>0$, $|z|<3$. The atom denominators have their preimages on the negative real $z$ axis. The continuum singularities lie at real part $-3/2$, and the regular Ward points do not supply poles. Thus the raw spectral determinant has no poles in the half-disk or on its boundary. Its zero count is the winding of $D$ on the boundary, provided the boundary never passes through zero.

The rational comparison retains the atom and the static local terms. With $p_\infty=p_0-B/c$, the atom response is $P_{\mathrm{at}}=p_\infty+B/(q+c)$. The corresponding mixed response is $f_{\mathrm{at}}=p_\infty/6+rB/(q+c)$, where $r=(c+2x)/[6(c+4)]$. Substitution into the raw determinant, followed by separation of one affine slope, gives
\begin{equation}
D_*(z)=A\frac{q+m}{q+c}.
\end{equation}
Here $A$ and $m$ are branch-dependent interval quantities. The signed $m$ belongs to the rational comparison and is not the scalar bare mass. On the lower branch the interval calculation gives $0<m<c$; both numerator roots lie to the left. On the upper branch it gives $c<-m<9$, so the numerator has one positive real root inside $|z|<3$. Its partner is negative. The denominator has no right-half-plane root on either branch.

The rational count transfers to the full determinant only after bounding the omitted continuum and affine term at every boundary point. A gamma-ratio estimate supplies $\rho(u)\le75u^2/(16\pi^2)$ in the small-$\delta$ interval containing both backgrounds. Consequently the positive moment $J=\int_0^\infty\rho(u)/[a(a+4)]\,du$ obeys $J\le75/(128\pi)<0.187$. For $\operatorname{Re}z\ge0$ and $|z|\le3$, the resolvent denominator obeys $|a+q|\ge a/\sqrt2$. These bounds cover the untruncated spectral integral and the entire closed band. They control $D-D_*$ in the same raw determinant units as the reference modulus.

The outward-rounded comparison gives the lower branch a reference boundary floor $0.8091798289$ and a total continuum-plus-affine displacement at most $0.02535011880$. The corresponding upper numbers are $1.0068838407$ and $0.02548421919$. The resulting positive whole-boundary floors are $0.7838297101$ and $0.9813996215$. The straight homotopy from $D_*$ to $D$ stays away from zero at every boundary point, so it preserves winding. It gives zero lower-branch roots and one upper-branch root counted with multiplicity. Reality under complex conjugation makes the sole upper root real, and multiplicity one makes it simple.

The certificate has a specific division of labor. The interval computation encloses the two local background boxes, the atom, the static response and branch-specific decimal inequalities. Analytic gamma and resolvent estimates control the continuum. Lean checks winding invariance under a pointwise modulus floor and displacement budget, the argument-principle bridge under its hypotheses, and the denominator floor. It does not derive the physical spectral representation or the corrected Ward contact. The original Step D sampled contour and quadrature indicators did not bound the determinant between samples. The whole-boundary comparison supplies the control needed for the root count.

The $\alpha=0$ trace retains $+11\Box R/(2880\pi^2)$. The earlier scalar calculation set its total coefficient to zero. Appendix~\ref{app:growth-location} compares the two determinant conventions explicitly.

\subsection{Why the boundary comparison closes}

The upper and lower rational references have different zero patterns, but the same analytic comparison controls both. Write $q=z(z+3)$ and let $a=u^2+9/4$. On the closed right half-disk, $\operatorname{Re}z\geq0$ and $|z|\leq3$. For $z=X+iy$, the denominator can be estimated without a contour mesh. Set $h=a+X(X+3)$. Then
\begin{equation}
|a+q|^2=(h-y^2)^2+(2X+3)^2y^2
\geq(h-y^2)^2+y^4\geq\frac{h^2}{2}\geq\frac{a^2}{2}.
\end{equation}
This is the source of the uniform $a/\sqrt2$ resolvent floor. It excludes spectral poles throughout the band and lets the same positive moment $J$ bound every continuum denominator there. A bound at a finite set of $z$ values would not have this consequence.

The moment estimate itself comes from a gamma-ratio reduction of the composite density, valid for $0<\delta=3/2-\nu<10^{-3}$. Beta-integral bounds on ratios of gamma functions and log-convexity give $\rho(u)\le75u^2/(16\pi^2)$. The remaining elementary integral is
\begin{equation}
\int_0^\infty
\frac{u^2\,du}{(u^2+9/4)(u^2+25/4)}
=\frac{\pi}{8}.
\end{equation}
It yields the bound on $J$ used above. The estimate is deliberately wider than the numerically integrated continuum. Its role is to stay valid at every frequency and for both enclosed backgrounds, including the high-$u$ tail that a finite quadrature cannot sample. The atom and local terms remain in $D_*$, so only the residual continuum is charged to this budget.

The rational floor can also be read directly from its root placement. On the lower branch the interval brackets give $A>0$ and $0<m<c<9/4$. On the closed right band, the inequality
\begin{equation}
c^2|q+m|^2-m^2|q+c|^2
=(c-m)\bigl[(c+m)|q|^2+2mc\,\operatorname{Re}q\bigr]\geq0
\end{equation}
implies $|D_*|\geq A m/c$. The final nonnegativity uses $|q|^2\geq9y^2$ and $\operatorname{Re}q\geq-y^2$. On the upper branch the interval brackets give $A>0$ and $c<-m<9$. Along the imaginary diameter, $\operatorname{Re}q=-y^2\leq0$ gives $|q+m|\geq|q+c|$. Along the circular arc, $|q|\geq9$ gives $|D_*|\geq A(9-|m|)/(9+c)$. These are whole-boundary inequalities with no interpolation between samples.

The difference $D-D_*$ has two parts. The continuum piece is controlled by the bounds on $J$ and $|a+q|$, multiplied by the affine determinant coefficients $C_p$ and $C_f$. The remaining affine local slope has a separate cap. The resulting budgets are respectively $0.02529625622$ and $0.00005386259$ on the lower branch, and $0.02543019778$ and $0.00005402141$ on the upper. They add to the total displacements stated above. This decomposition matters because a change of determinant normalization would rescale the reference floor and both errors. A bound from the separately normalized lower-branch F07 criterion cannot be inserted into this raw comparison.

The branch backgrounds and atom inputs are enclosed independently of the archived contour samples. The interval script uses base-ten centres, checks opposite signs of the gap residual at the endpoints of each local $H$ box, and bounds the derivative to establish uniqueness in each box on the small-mass algebraic branch. It encloses the gamma atom through a centered second-difference bound for $\log\Gamma$, and encloses the static digamma response through a convergent small-$\delta$ expansion with an explicit remainder. These inputs then propagate through $A$, $m$, the reference floor and the error budget by outward interval arithmetic. The numerical script does not execute the archived search. The formal winding result assumes the pointwise displacement inequalities supplied by this analytic and interval calculation.

The background boxes identify two local solutions. The whole-boundary inequality gives the integer count in the finite homogeneous band. A local sign change locates the unique positive root at $\alpha=0$. The static slope $d\Lambda/dH$ comes from the numerical background and response derivatives. The certificate does not constrain frequencies beyond $3H$, inhomogeneous or other perturbation sectors, nonlinear evolution, or a clock residue. Those questions require new response equations or a matched receiver, rather than another rounding of the existing winding count.

\subsection{What the reference zero does and does not locate}

The sign of the rational parameter $m$ gives a transparent picture of the branch difference. The reference numerator is $q+m=z(z+3)+m$. Its two zeros are
\begin{equation}
z_\pm=\frac{-3\pm\sqrt{9-4m}}{2}.
\end{equation}
For the lower branch $m>0$, both roots have negative real part. For the upper branch $m<0$, the plus sign gives one positive root. The interval enclosures in the certificate place $m$ in $[0.00122587056,0.00122587090]$ below and $[-0.00121244869,-0.00121244733]$ above. The rational reference thus already displays the change of root count between the two locally identified backgrounds. It does not give the exact physical root location, since $D-D_*$ contains the continuum and an affine local term.

To locate the physical zero, evaluate $D_0$ on the real axis using the full atom and bounds on the positive continuum. Opposite signs at the two endpoints in Appendix~\ref{app:growth-location} put a zero between them. The whole-boundary count identifies it with the unique upper-branch growing mode.

The homogeneous band also has a physical scale interpretation. At $\alpha=0$ the upper root corresponds to a linear growth time of about $2475H^{-1}$ in the selected branch. This is much longer than one Hubble time, so a finite-time readout calculation must retain the preparation and receiver over a long interval relative to the background scale. It is the reciprocal of the rate in Eq.~\eqref{eq:upper-growth-rate}. It does not tell whether the perturbation reaches a nonlinear regime before a physical apparatus responds. The conditional clock construction in Section~\ref{sec:visibility} is one way to state the additional overlap and sampling hypotheses that would be needed.

\subsection{The reduced scaling question}

A proposed microscopic scaling limit asks whether a vanishing mean response can coexist with finite sensitivity to curvature. The checked part is an implication from supplied asymptotics, not a derivation of those asymptotics from the full scalar model. In the reduced equations, the leading quadratic gap relation has one positive root and its printed static and growth coefficients have opposite signs away from threshold. Suppose additionally that a family indexed by a coupling $g$ obeys $X=O(g^{-1/2})$ and that the independently scaled derivative satisfies $g\partial_HX\to L\ne0$. Then $gX\to0$ while the curvature sensitivity retains the assumed nonzero limit. The first conclusion follows immediately from $|gX|\le C\sqrt g$ as $g\downarrow0$; the second is precisely the separate derivative hypothesis.

The distinction between a value and its derivative is the physical point of this exercise. Smallness of the mean Wick square in a family does not bound how sharply it changes when the background curvature changes. Such a derivative can enter the feedback determinant even when the mean contribution to the background equation is small. The supplied reduced relation shows this possibility under its inputs. Whether the microscopic de Sitter family has those uniform estimates, and whether the light composite alone controls the limit, is not established in the sources. Result~5.10 therefore remains open at the full-model level and cannot be used to strengthen the certified finite-parameter root statement above.

\subsection{The analytic domain of the certificate}

The argument principle requires an analytic determinant on and inside the chosen half-disk. The singularities of the supplied spectral formula can be located before any winding is evaluated. The discrete atom has denominator $q+c$, so its preimages solve $z(z+3)=-c$ and both lie on the negative real axis for the enclosed positive $c$. Each continuum denominator has $a=u^2+9/4$, and $z(z+3)=-a$ gives $z=-3/2\pm iu$. Thus the continuous spectral singularities also lie left of the imaginary diameter. The Ward divided difference has a removable value at $q=4$, whose preimages are $z=1$ and $z=-4$. Keeping that regular value is essential because $z=1$ lies inside the right half-disk.

The raw determinant has no division by the first matrix entry $1+\lambda P/6$. A zero of that entry would obstruct one algebraic elimination of $\delta\sigma$, but it is not a pole of $D=-\det M$. This is one reason the count uses the raw two-variable matrix rather than a reduced scalar quotient. The subtracted continuum kernels are locally uniformly integrable near the closed band under the stated density bound, so the integral defines a holomorphic function there. These facts supply the pole inventory used with the boundary winding. They do not establish analytic continuation across the negative-real atom locations or the principal-series singular line, and the count claims no roots in those regions.

The restriction to $|s|/H\le3$ is part of the physical statement as well as the proof. The interval error budget uses $|q|\le18$ there, and the rational upper-branch root is shown to lie below the arc. Extending the radius would require new bounds on the spectral resolvent and the local affine term. The effective determinant also has a fast root outside the controlled band when extrapolated, as noted in Section~\ref{sec:visibility}; assigning it physical significance would require a separate ultraviolet prescription. The certified result is the finite-band homogeneous count with the stated renormalized response.

%% file: sections/s7.tex
\section{Four-column synthesis}
\label{sec:synthesis}

The five models of Sections~\ref{sec:restricted}--\ref{sec:largeN} answer different questions. Table~\ref{tab:synthesis} compares them on four points.
\begin{itemize}
  \item what was prepared;
  \item what was measured;
  \item which degrees of freedom were allowed to respond;
  \item what kind of time statement was actually established.
\end{itemize}
Three kinds of time statement are kept apart. An asymptotic theorem controls a limit. A finite-time trajectory criterion says whether something happens in finite time. A linear e-folding time is a rate about a fixed background. They answer different experimental questions, and none implies the others.

\begin{small}
\setlength{\tabcolsep}{2pt}
\begin{longtable}{@{}p{0.13\textwidth}p{0.21\textwidth}p{0.18\textwidth}p{0.2\textwidth}p{0.22\textwidth}@{}}
\caption{Comparison of the five models. Ledger numbers and statuses are given in the first column; each entry holds only under the hypotheses stated in its section.}
\label{tab:synthesis}\\
\toprule
Model & Preparation & Measured quantity & Degrees allowed to respond & Controlled time limit or timescale \\
\midrule
\endfirsthead
\toprule
Model & Preparation & Measured quantity & Degrees allowed to respond & Controlled time limit or timescale \\
\midrule
\endhead
\bottomrule
\endfoot
Restricted access, \S\ref{sec:restricted} (1.1--1.3, proved)
& The same stationary Hartle--Hawking state
& Local expectations on an invariant unital subalgebra
& None beyond the unchanged dynamics; the dynamics are kept, not altered
& No time limit required. KMS restriction and partial trace hold at every time \\
\addlinespace
Clocks, \S\ref{sec:clocks} (2.1--2.5, 2.7)
& (a) Exponential dressing (2.1--2.2, proved). Exponential clock dressing the state or the operation\newline
  (b) Undressed response (2.3, proved). No clock dressing\newline
  (c) Zero-trace state dressing (2.4, proved). Regular, decaying wavefunction with $f(0^{+})=0$, state protocol only\newline
  (d) Projected operation (2.7, proved with correction). $(1+\epsilon D(B))(\Omega\otimes f)$\newline
  (e) Bounded-record return (2.5). A normal preparation in the leading single-clock corner
& (a) Smeared response $R(s)$; Cauchy kernel\newline
  (b) Undressed response\newline
  (c) Leading state-protocol tail\newline
  (d) $\beta_s(D(B))$\newline
  (e) A fixed $X\in A$
& (a) Clock and a system with a real Schwartz spectrum\newline
  (b) The system alone\newline
  (c) Clock and system\newline
  (d) Clock with normalized density $w$, and a stationary system with spectrum $S_B$\newline
  (e) Leading CLPW clock and $P(\phi)_2$ on a fixed dS$_2$ background; no backreaction
& (a) Asymptotic limit $s^{2}R(s)\to4aS_B(0)$\newline
  (b) Asymptotic decay faster than every inverse power\newline
  (c) Asymptotic removal of the leading tail removed\newline
  (d) Asymptotic limit $s^{2}R_{\mathrm{op}}(s)\to2w(0)S_B(0)$\newline
  (e) Asymptotic theorem. ultraweak as $|s|\to\infty$, for each fixed record, with no rate \\
\addlinespace
Material observer, \S\ref{sec:material} (3.1--3.11)
& Static fluid, elastic or relativistic body; for 3.11, a stable KMS equilibrium with $k>0$
& Shape-mode frequencies, thresholds and unstable-direction count; for 3.11, the mean-square increment of $I$
& Body multipoles $\ell\ge2$; index result for the finite-dimensional Rayleigh pencil with no gyroscopic terms; for 3.11, the marginal coordinate and the bath
& Linear and static criteria with no growth rate (3.8, proved with correction; 3.9, proved); for 3.11 (conditional), an ordered asymptotic limit, $k\downarrow0$ at fixed $t$, then $|t|\to\infty$ \\
\addlinespace
Prepared FRW, \S\ref{sec:frw} (4.1--4.2, proved)
& (4.1) Contracting data at large radius, $a^{2}>1/2$, with given $k$\newline
  (4.2) Collapsing data on the small branch
& (4.1) Strict bounce, or asymptotic approach to the double root\newline
  (4.2) Collapse
& Scale factor only; $k$ is given, not derived from a prepared state
& (4.1) Finite-time criterion. Velocity reverses in finite time if and only if $k<1/4$; at $k=1/4$, asymptotic approach to the double root with no finite-time reversal\newline
  (4.2) Collapse can occur even when $k<1/4$ \\
\addlinespace
Large-$N$, \S\ref{sec:largeN} (5.1--5.9)
& A linear perturbation about a selected branch; the window $0.9\le H\le1.1$ describes only the numerical search
& Growing roots within $|s|\le3H$ for $\alpha>\alpha_c$ (5.4)
& Large-$N$ scalars together with geometry
& Linear e-folding time of about $2475\,H^{-1}$ on the upper branch at $\alpha=0$ (5.3, interval location). Clock visibility is open (5.11) \\
\end{longtable}
\end{small}

\paragraph{Scope of the clock row.}
Result~2.5 holds for each fixed bounded record. A varying sequence of records can defeat uniform convergence, so the row gives no uniform statement over readouts.

\paragraph{Result 6.3. an exactly dark growing mode.}
Take the two-coordinate system with
\begin{equation}
  M=I_2,\qquad C=0,\qquad K=\operatorname{diag}(-1,1),
\end{equation}
and read out the coordinate $y$. The $x$ mode grows, with root $s=1$. The readout transfer function is $1/(s^{2}+1)$, which has zero residue at $s=1$. The growing mode is therefore exactly dark in this readout. This is a special example. It does not show that the growing mode of Result~5.3 is dark. We also state no general relation between pole and residue. Such a relation would need a transverse crossing and a nonzero residue in the reference channel; without them, a double pole gives a counterexample.

\paragraph{Result 6.4. a stationary-pullback diagnostic.}
Take a spatially homogeneous, completed scaling Keldysh kernel
\begin{equation}
  D_p^{K} \;=\; b^{d}\,F(\eta_1p,\eta_2p,bp),\qquad b=\sqrt{\eta_1\eta_2}.
\end{equation}
Assume that its pullback to the central geodesic exists, and that the regulator and subtraction preserve scaling. Then changing variables to $q=bp$ removes the midpoint time from that pullback, so the pullback is stationary. This is a diagnostic of stationarity only. It does not give KMS, and it leaves open whether a detector's response depends on its history.

\paragraph{Result 3.10, recalled.}
Result~3.10 tests how far a local stiffness calculation reaches. In the shear-free Newton--Hooke ball, positive local quadrupole stiffness coexists with energy that is unbounded below along one prolate affine path. This is an existence example. It establishes no escape evolution.

\paragraph{Scope statement.}
This report makes \textbf{no general claim of observer stability}, and no general claim of observer-induced instability. Each row of Table~\ref{tab:synthesis} holds only for its own model, preparation and time statement.

\paragraph{From intrinsic pole to observable signal.}
The large-$N$ results and Result~6.3 belong together. Results~5.3--5.4 give an intrinsic growing pole about the upper branch. Result~6.3 shows that a growing pole can be exactly invisible in a given readout. Whether the pole of Result~5.3 is visible to a physical clock is the missing calculation, task~5.11 in Section~8.

\paragraph{Matched clocks.}
The reference and perturbed histories must be compared with matched clocks. In the idealized two-pulse lapse, the separation in the reference history can diverge near its horizon, while the clock supported in the perturbed history accumulates only finite proper time. Comparing the two at ``the same time'' therefore needs care. A calculation with a physical worldtube and readout remains open.

\subsection{When a growing pole reaches a readout}

The dark example gives a precise reason to keep an intrinsic root apart from a recorded signal. For $P(s)=\operatorname{diag}(s^2-1,s^2+1)$ and $T(x,y)=y$, the transfer is
\begin{equation}
T P(s)^{-1}T^*=\frac{1}{s^2+1}.
\end{equation}
The first coordinate has a simple growing zero at $s=1$, but its projection into the readout vanishes. A different, collocated readout of that coordinate would have a pole. Preparation and receiver vectors are therefore part of any visibility theorem.

There is a useful positive criterion when the pencil is Hermitian at a real crossing. Let the columns of $X$ span exactly $\ker P(a)$ and suppose $D=X^*P'(a)X$ is positive definite. With a collocated transfer $T P(s)^{-1}T^*$, the singular part is
\begin{equation}
\lim_{s\to a}(s-a)T P(s)^{-1}T^*
=(TX)D^{-1}(TX)^*,\qquad
\operatorname{rank}\big[(TX)D^{-1}(TX)^*\big]=\operatorname{rank}(TX).
\end{equation}
The formula says exactly how many crossing directions the chosen readout sees. It can have rank zero. Applying it to the large-$N$ mode would require a physical port map and the stated Hermitian crossing hypotheses, neither established for that observer apparatus.

A non-Hermitian or infinite-dimensional Fredholm pencil uses distinct left and right vectors. Suppose the right kernel is spanned by $v$, the range is $\ker w$, and the crossing is transverse, $wP'(a)v\ne0$. For a source $B$ and output $C$ continuous at $a$, the pole part of the transfer is
\begin{equation}
\operatorname*{Res}_{s=a}\,C(s)P(s)^{-1}B(s)
=\frac{C(a)v\,wB(a)}{wP'(a)v}.
\end{equation}
A ratio of two Ward-related residues also needs a nonzero residue in its reference channel. Geometric simplicity of a kernel alone does not supply transversality, and a zero source or output overlap makes the pole dark. These conditions identify the missing physical inputs for the matched clock problem without resolving it.

For the scaling Keldysh diagnostic, the change $q=bp$ is equally dependent on its regulator. At central times $t_{1,2}=T\pm s/2$, $\eta(t)=H^{-1}e^{-Ht}$ and $b=\sqrt{\eta_1\eta_2}=H^{-1}e^{-HT}$. In a completed homogeneous kernel $D_p^K=b^dF(\eta_1p,\eta_2p,bp)$, the momentum measure changes by $b^{-d}$ and all remaining arguments depend only on $s$ and $q$. The central pullback is stationary if it exists and the subtraction respects scaling. A fixed comoving momentum cutoff becomes $q<b\Lambda_{\mathrm{com}}$ and retains $T$ dependence, so it cannot be used for that conclusion. Stationarity of this pullback does not imply a KMS relation or a detector history result.

\subsection{Two comparisons across settings}

The first comparison asks whether a stationary detector's warmth can be read as the radiation constant in a contracting universe. On one side, a KMS state restricted to an invariant algebra retains the same ordered correlation boundary relation. A detector coupled to that state can make upward and downward transitions, and their stationary balance can yield a nonzero click rate. The local scalar example also has a positive thermal density relative to the static vacuum at the centre. None of these operations changes the state used in the comparison, and none by itself supplies a stress tensor on a closed FRW matching slice.

On the other side, the given-$k$ Friedmann equation requires a source with a particular time law. If a signed stress difference is proposed as that source, the appropriate test is
\begin{equation}
q(t)=\alpha a(t)^4\Delta\rho(t),\qquad
\dot q(t)=\alpha h(t)a(t)^4[\Delta\rho(t)-3\Delta P(t)].
\end{equation}
The first equality defines the candidate charge and the second follows from the Ward identity after switching. A constant radiation charge needs its trace combination to vanish over the relevant interval, or a controlled approximation to that condition. The finite-cutoff switched example has a conserved stress after both ramps, yet its signed trace at the matching slice is nonzero in the recorded $K=256$ run. The continuum sign is not certified. This calculation exhibits the missing operation in the proposed identification. One must transport a commonly subtracted, signed tensor from a specified preparation to a matched gravitational slice and control the trace and its time integral. A click rate or a positive number-sector sum cannot replace that transport.

The comparison also explains why a record theorem does not close the source question. The fixed bounded-record return of Section~\ref{sec:clocks} concerns ultraweak limits of one operator $X$ at a time. The source involves an unbounded energy weight and a subtraction between histories. Even setwise convergence of every bounded outcome bin gives convergence of its mean only when the absolute first-moment tails are uniformly integrable at late times. The sufficient truncation test in Section~\ref{sec:clocks} supplies the mathematical bridge, but its premise for this interacting prepared stress is not established in the sources. The two settings can therefore agree on every fixed bounded record while leaving an energetic source undecided.

The second comparison asks what one can infer from a negative stiffness or a growing root before choosing a receiver. In the fluid sphere, the quadrupole frequency crosses zero at $u=5$. For a finite Rayleigh model with $M\succ0$, $C\succeq0$ and no gyroscopic term, the negative index of $K$ then counts positive real roots. This is an intrinsic statement about the chosen mechanical coordinates. An observer who measures a surface quadrupole with nonzero projection onto the crossing direction can see the mode in that idealized linear model. The count alone contains no such projection. The exact two-coordinate example makes the issue explicit,
\begin{equation}
P(s)=\begin{pmatrix}s^2-1&0\\0&s^2+1\end{pmatrix},
\qquad T(x,y)=y,\qquad
TP(s)^{-1}T^*=\frac1{s^2+1}.
\end{equation}
The intrinsic root at $s=1$ is simple, while the selected transfer has no pole there.

The large-$N$ calculation has a different pencil but the same logical separation. Its certified F16 count says that the coupled scalar and homogeneous geometry possess one simple upper-branch root in the stated half-disk. It does not specify the source produced by a finite clock, the apparatus response, or the measured pointer. For a transverse Fredholm crossing, the residue is a product of source overlap, inverse crossing derivative and receiver overlap. If either overlap vanishes, the mode can be dark even when the determinant has a simple zero. A matched-clock visibility calculation must therefore identify both couplings in the same normalization, including the Ward contacts and the receiver's own stationary field. The conditional construction in Section~\ref{sec:visibility} states such inputs; it is not a consequence of F16 alone.

These comparisons locate the point at which each established statement changes meaning. Restriction preserves local expectations, while a gravitational source needs a signed tensor and a matching slice. A mode count locates internal growth, while a measurement needs nonzero transfer residue. They are not competing definitions of stability. They are successive tests on a specified experiment, and the missing tests are concrete calculations rather than changes of terminology.

%% file: sections/s8.tex
\section{Open problems and conditional visibility}
\label{sec:open}

This section collects what remains open and the partial results that bear on it. A partial result is stated only for its special case, and an open problem is not described as solved because a component of it is proved.

\subsection{A possible collective band}

\paragraph{Plausible, unchecked.}
Dense kinetic modes might grow coherently over a band of finite width, as long as kinetic control and weak backreaction hold. We have not checked this. It is not a result of this report, and no ledger entry supports it. Akhmedov and Bascone question the energy budget for heavy fields~\cite{akhmedov}, so any test of the conjecture must account for where the energy comes from.

\subsection{Special cases toward open problems}

The following results are proved only for the special cases stated. None of them settles the general problem it bears on.

\paragraph{C10 (special case; bears on Result~2.7).}
Consider the exponential-clock overlap on a finite list of transfers, repetitions allowed. Its Gram Schur multiplier is completely positive and contractive as a map on finite operator matrices. This covers only finite transfers. The continuum Schur multiplier, and any norm bound for the corresponding integral operator, are not verified.

\paragraph{H07 (special case; scalar boundary-port index).}
Consider a scalar port with finitely many positive-frequency atoms, $M>0$, nonnegative weights and no atom at zero. If $k<0$, there is exactly one right-half-plane root; it is simple and positive, with
\begin{equation}
  0<s\le\sqrt{-k/M}.
\end{equation}
If $k\ge0$, there is none. Equality in the bound can hold at zero coupling. This covers only finite atoms. The pencil for a general weighted measure is not verified.

\paragraph{H08 (special case; matrix boundary-port index).}
Consider a finite-dimensional port with finitely many positive-frequency matrix atoms, $M\succ0$, symmetric $K$ and positive semidefinite weights. Counted with algebraic multiplicity, the roots in the open right half-plane total $n_-(K)$. This includes repeated locations and roots, singular or noncommuting weights, and singular $K$. This covers only finite atoms. The cases of a general matrix measure and of gyroscopic terms are not verified. Results~3.6--3.7 apply to a constant, finite-dimensional Rayleigh pencil with no gyroscopic terms.

\subsection{Open problems}

The following problems are open.
\begin{itemize}
  \item \textbf{Energy-weighted detector tails.} Result~2.5 controls each fixed bounded record. It does not bound rare, high-energy events in the energy-weighted stress.
  \item \textbf{Gyroscopic and frequency-dependent boundary-port index.} Results~3.6--3.7 exclude gyroscopic terms. H07 and H08 cover only finite atoms. An index for gyroscopic couplings or general frequency-dependent ports is open.
  \item \textbf{A physical realization of the bath in Result~3.11.} Whether the outgoing de Sitter bath satisfies the hypotheses of Result~3.11, including the coupling match, is open.
  \item \textbf{Worldtube and readout.} The matched-clock comparison of Section~\ref{sec:synthesis} needs a calculation with a physical worldtube and readout.
  \item \textbf{Clock readout of the radiation load (ledger~4.3).} Whether a positive-energy clock reads out the Krotov--Polyakov load, and whether it can erase it at leading order, is open.
  \item \textbf{Cutoff dependence (ledger~4.4).} Whether the net stress and the fate of the universe depend on the cutoff is open.
  \item \textbf{The microscopic limit (ledger~5.10).} The microscopic claim is open; only conditional reduced-scaling implications are proved.
\end{itemize}

\subsection{Priority targets}

\paragraph{Priority target 1 (open; ledger~4.3).}
Derive the conserved, renormalized radiation load $k$ from a prepared quantum state on a specified FRW slice, and test how a positive-energy clock reads it out. Result~4.5 gives conservation after switching only at a common finite cutoff. The sign of $D_m$ at the matching slice is not certified, and the run in Section~\ref{sec:frw} is numerical.

\paragraph{Priority target 2 (open; ledger~5.11).}
See Section~\ref{sec:visibility}, \emph{Conditional visibility theorem (5.11)}.

\subsection{Conditional visibility theorem (5.11)}
\label{sec:visibility}

Ledger item~5.11 asks whether a matched observer clock can see the growing mode of Result~5.3. Its ledger status is \emph{open}. A microscopic matched preparation, the full backreaction of the apparatus and the joint pointer instrument are all still missing. Individual components are proved in their stated scopes, but they do not establish a nonzero clock signal in the full theory. We therefore state a \emph{proposed conditional} theorem. It shows what the open problem reduces to if four assumptions hold. Assumptions~1 and~4 are mathematical. Assumptions~2 and~3 are physical and are not established.

\paragraph{Assumption 1. constrained response.}
In the homogeneous upper-branch sector, the retarded pencil $S(s)$ has an isolated, simple, real pole at $s_*>0$, with $S'(s_*)\neq0$. The pole vector $v$ is normalized so that $v_R=w_{\mathrm{Ein}}=1$. The central-axis tidal row satisfies $C_Qv=k(s_*)$. Any infrared prescription used to compute the residue preserves this singular part.

\paragraph{Assumption 2. preparation.}
\begin{itemize}
  \item The preparation uses a matched comoving emitter action with its energy populations.
  \item The renormalized composite and the reference field are the same as in the response calculation, with retarded differential data and the stated ordering for the dilute large-$N$ limit.
  \item The local emitter ratio $r=\ell/y$ is fixed in that prescription.
  \item The effective source $\widetilde u$ is regular at $s_*$, with $\widetilde u(s_*)\neq0$.
  \item In units with $H=1$,
  \begin{equation}
    w_{\mathrm{gap}}+\kappa F_*+2\kappa\big(R_*-3s_*(s_*+3)\big)\,r \;\neq\; 0 .
  \end{equation}
\end{itemize}

\paragraph{Assumption 3. receiver.}
At equal central proper time, the complete apparatus matches the interaction
\begin{equation}
  H_{\mathrm{int}} \;=\; \gamma\,Q_{\mathrm{axis}}\,|{-x}\rangle\langle{-x}|_c\otimes \tfrac{Z}{2},
  \qquad \gamma\neq0,
\end{equation}
with identical background field and switching in the reference and prepared runs. The clock Hamiltonian is $H_c=\omega\,|1\rangle\langle1|$. The clock and the pointer both start in the $+x$ state. The fixed joint effect is
\begin{equation}
  \Big(\tfrac{I}{2}+\tfrac{X}{\pi}\Big)_c\otimes|{+y}\rangle\langle{+y}| .
\end{equation}

\paragraph{Assumption 4. sampling.}
Readout uses blocks of an integer number of clock cycles, with period $L=2\pi/\omega$. Scanning the block delay continuously defines the single-cycle transfer. For a cumulative stroboscopic series, the coefficient $K$ below denotes the contribution of the specified intrinsic pole only. Attributing the net sampled coefficient to that pole also requires that there be no aliases.

\paragraph{Conclusion (proposed, conditional on Assumptions 1--4).}
To first order in the strength of the preparation, the matched tide has residue
\begin{equation}
  Q_* \;=\; \frac{k(s_*)}{S'(s_*)}\,\big[\,100.42431425+0.06030030\,r\,\big]\;\widetilde u(s_*),
\end{equation}
where the bracket is evaluated numerically. The intrinsic pole then contributes $K e^{s_*T}$ to the cumulative joint-bin probability at returns, with
\begin{equation}
  K \;=\; \frac{p_c\,\gamma\,Q_*\,\omega^{2}}{4s_*\big(s_*^{2}+\omega^{2}\big)} \;\neq\; 0 .
\end{equation}
The continuously delayed single-cycle transfer has residue $K\big(e^{s_*L}-1\big)\neq0$. For $r=0$ and $L=1$, these two coefficients are $2.227078824$ and $0.0009001326031$ respectively, in units of $\gamma\,\widetilde u(s_*)$.

\paragraph{Scope.}
This is driven linear visibility for a specified preparation and receiver. It is not a detection forecast for a specific apparatus, which would also need that apparatus's matched noise covariance, its weak-response regime and control of ultraviolet transients. For one e-fold, a single receiver gives a signal-to-noise ratio (SNR) of about $9.17\times10^{-6}$ per independent pair, so it needs about $1.189\times10^{10}$ pairs to reach unit SNR.

The effective raw determinant also develops an unphysical fast root if it is extrapolated beyond the established spectral band. The conditional visibility argument therefore requires an infrared prescription preserving the pole in the certified band and control of ultraviolet transients. The displayed one-e-fold signal-to-noise calculation is an illustrative resource estimate under the four assumptions, not a forecast for a physical receiver. Appendix~\ref{app:visibility} gives the pole projection, sampled transfer and separate noise terms. The full matched 5.11 result remains open.

\subsection{Decisive calculations}

The prepared-state route to a Friedmann load has a direct evidence gate. Fix the two smooth switches, the common final geometry and the subtraction prescription of Section~\ref{sec:frw}. Evaluate the signed continuum limit of $\Delta\rho-3\Delta P$ on the matching slice, including number, anomalous pair, interaction and mass-history terms. A total enclosure smaller than the magnitude of the actual signed residual at a chosen cutoff would certify its sign. At $K=256$, the recorded residual is about $-0.0958182$ in the report's units, so an error below $0.0958$ would be decisive there. The current rigorous allowance is many orders larger. One must then bound the time integral of this same trace over the bounce-decision interval, with the matched reference stress and geometry. A slice sign alone answers exact constancy locally; it does not decide whether a controlled varying charge changes the outer branch's fate. The final step is to specify a positive-energy clock and compute its joint, matched readout of that source. None of these steps is supplied by a stationary detector rate.

For the large-$N$ mode, the F16 certificate has already answered the intrinsic root-count question in its homogeneous band. The missing calculation begins with a microscopic emitter that prepares a perturbation in the same renormalized scalar and geometric variables. Its source must have nonzero overlap with the pole's left vector. A finite clock and pointer must then be coupled to a gauge-invariant tidal observable, with the stationary apparatus field subtracted at equal proper time. The receiver overlap with the right vector must be nonzero. A complete calculation would exhibit the residue of this matched transfer, control its ultraviolet transients and aliases, and give the noise covariance for the same fixed joint effect. The conditional theorem above makes these quantities explicit as assumptions or derived algebra. Verifying the assumptions in one physical apparatus would close 5.11. Recomputing the determinant zero would not.

The boundary-port and bath questions have similarly narrow gates. For the outgoing channel of Result~3.11, identify the physical mass-multipole coupling $g$ and the static shift so that $P_k(0)=k$ in the same coordinate and force normalization. Then show the uniform low-frequency Ohmic limit, control the nonzero-frequency spectrum, and take $k\downarrow0$ before the long-time limit. The Legendre transmission coefficient proves positivity for a supplied nonzero $g$, but it does not determine $g$ for the material body. For H07 and H08, replace the finite atom list by the intended positive spectral measure and prove a root-count theorem with a controlled measure limit. A gyroscopic term requires its own hypothesis because the two-coordinate counterexample already disproves the unrestricted Rayleigh extension. These calculations have specified mathematical outputs and physical inputs; a general statement about observer stability would require more than their special cases.

Finally, the clock return result has an energy-weighted gate. Choose the actual preparation and a family of measured energy outcomes. Establish late uniform integrability of their absolute first-moment tails in the same subtraction used for the source. The bounded-bin limit would then pass to a signed mean by truncation. In the constructive fixed-background corner, the available theorem supplies the bounded-bin side but no such tail bound. The required estimate is not established in the sources. This identifies the missing bridge between the two kinds of observer statement without changing the established ultraweak result.

\subsection{The finite-port boundary of the index}

The two special port results show exactly where a frequency-dependent index is currently established. For the scalar finite-atom model, put $z=s^2$ and write
\begin{equation}
Q(z)=k+Mz+\sum_i\frac{w_i z}{d_i+z},
\qquad M>0,\quad d_i>0,\quad w_i\geq0 .
\end{equation}
If $Q(z)=0$ and $z$ is nonreal, taking the imaginary part after dividing by $\operatorname{Im}z$ gives $M+\sum_i w_i d_i/|d_i+z|^2>0$, a contradiction. The remaining open-right-half-plane roots of $P(s)=Q(s^2)$ are positive real. On $z\geq0$, $Q$ is strictly increasing from $k$ to infinity. Thus negative $k$ gives one simple positive root and nonnegative $k$ gives none. The positive atom terms also imply $s^2\le-k/M$ at the root. Zero coupling attains equality, which is why the bound in H07 is non-strict.

For the matrix finite-atom model, $K$ can have several negative directions and the weights need not commute. Its pencil is
\begin{equation}
P(s)=K+s^2M+\sum_i\frac{s^2}{d_i+s^2}W_i,
\qquad M\succ0,\quad W_i\succeq0 .
\end{equation}
Each positive matrix weight can be split into Gram rows. Introducing one finite auxiliary coordinate for each row realizes the rational port as a Schur complement of a larger real symmetric pencil. The extra bath factors have no open-right-half-plane zeros. The finite Rayleigh index on the enlarged system therefore gives the same algebraic root count $n_-(K)$ for the port, including repeated atoms, singular weights and a singular $K$. This is the scope of H08. It is more than the constant-damping result of Section~\ref{sec:material}, but it still uses a finite atomic measure.

A continuum extension has a precise task. Supply an operator-valued positive measure and enough integrability to define the port pencil analytically on the right half-plane. Show that finite atomic approximations converge in a topology strong enough to preserve a zero-free contour and its winding, including behavior near zero frequency and repeated roots. A pointwise limit of pencils alone does not give the needed boundary separation. If a gyroscopic term is present, its antisymmetric part also destroys the order used in the Rayleigh proof, so the continuum argument would not repair that independent obstruction. The existing two-coordinate example already fixes the required scope of any new theorem.

\subsection{A finite clock operation and its continuum gate}

The projected clock protocol has a second finite-to-continuum boundary. For an exponential clock and a finite list of frequency transfers, the overlap matrix is a Gram matrix. Its entrywise multiplier has a finite Kraus representation and is completely positive and contractive on finite operator matrices. Repeated transfers are allowed. This finite result supports the interpretation of the projected operation as a positive map on that discrete test space.

The physical transfer spectrum need not be a finite list. To use the same conclusion for a continuum of transfers, one would need a measurable dilation of the overlap kernel, a defined action on the continuous operator space and a norm bound for that action. The finite matrix theorem by itself gives no norm bound for an integral operator with the same kernel. The endpoint law of Result~2.7 instead assumes its fold and $W^{2,1}$ regularity directly. These are separate routes. A continuum positive-map theorem would extend the protocol's construction, while a better spectral regularity theorem would extend the range of its tail law. Neither extension is established in the sources.

%% file: sections/appA.tex
\section{Derivations by physical setting}
\label{app:derivations}

\subsection{Restriction, normalization and the stationary comparison}

A stationary comparison begins with an algebra $\mathcal A$, a one-parameter automorphism group $\alpha_t$ and a state $\omega$. The KMS condition is a statement about an analytic function for each pair of analytic observables, not a claim that all observables have constant expectation under arbitrary preparation. Let $\mathcal B\subset\mathcal A$ be invariant under $\alpha_t$. The restriction $\alpha_t|_{\mathcal B}$ is a group of automorphisms on $\mathcal B$. For $b,c\in\mathcal B$, use the same analytic strip function as on $\mathcal A$. Its upper and lower boundary values remain within $\mathcal B$. If $\mathcal B$ contains the identity, $\omega|_{\mathcal B}$ has unit normalization. This proves the restricted KMS statement without any appeal to a new thermalization mechanism.

For finite tensor factors, write $\rho_{AB}=\sum_{i,j,\mu,\nu}\rho_{i\mu,j\nu}|i,\mu\rangle\langle j,\nu|$. The reduced state is $\rho_A=\sum_{i,j,\mu}\rho_{i\mu,j\mu}|i\rangle\langle j|$. Its trace against any $X_A$ is the full trace against $X_A\otimes1_B$. The identity is exact at every time under the same state and local observable. The trace-class extension requires the standard bounded-operator pairing. In neither case does it compare two different dynamics or two differently prepared states. The distinction is important because a horizon may restrict the observer's algebra while a detector coupling changes dynamics.

The thermal stress example requires an additional subtraction choice. The static-patch thermal density at the centre relative to the static vacuum is $H^4/(480\pi^2)$ for one conformal scalar. The Bunch--Davies expectation already includes its renormalized vacuum polarization. Adding the relative density to that expectation would compare different reference states and count the relative contribution twice. For the flat-FLRW tensor described in Section~\ref{sec:restricted}, the flux's first derivative cancels the central dilution term. This illustrates why a central density alone cannot determine a conserved radiation charge on another slicing.

\subsection{Clock Fourier transforms and endpoint laws}

For the exponential wavefunction, the half-line Fourier integral is elementary,
\begin{equation}
\frac{1}{\sqrt{2\pi}}\int_0^\infty\sqrt{2a}\,e^{-(a+ip)q}dq
=\frac{\sqrt{a/\pi}}{a+ip}.
\end{equation}
Taking its modulus squared yields $K_a$. The integral $\int_{\mathbb R}a/[\pi(p^2+a^2)]dp=1$ checks its normalization independently. The transform of this Cauchy density is $e^{-a|\nu|}$, which has a slope jump at zero. Positivity of clock energy therefore enters as a boundary condition in a half-line Fourier transform, not as an intrinsic singularity of the undressed Schwartz spectrum.

To derive the real-time asymptotics, let $g$ be a continuous, piecewise smooth symmetrized transfer density whose first derivative jumps by $J_1=g'(0^+)-g'(0^-)$. Split the Fourier integral at zero and integrate by parts twice. The first boundary terms cancel by continuity; the second give $-J_1/s^2$. Repeating the step with a third-derivative jump $J_3$ gives $J_3/s^4$, subject to sufficient decay and integrable higher derivatives. Applied to the state multiplier $e^{-a|\nu|}$ and the operation multiplier $e^{-2a\max(\nu,0)}$, the common first jump is $-4aS_B(0)$ while their third jumps differ. This gives the two expansions in Section~\ref{sec:clocks} without treating the operation as two copies of state convolution.

The smooth example $\beta=1$, $a=0.7$, $S_B(\nu)=e^{-\nu^2+\nu/2}$ obeys $S_B(-\nu)=e^{-\nu}S_B(\nu)$. Completing the square gives the exact undressed response
\begin{equation}
R(s)=2\sqrt\pi\,e^{1/16-s^2/4}\cos(s/4).
\end{equation}
For numerical evaluation define
\begin{equation}
I(c,s)=\frac{\sqrt\pi}{2}e^{(c+is)^2/4}
\operatorname{erfc}\!\left(-\frac{c+is}{2}\right)
=\frac{\sqrt\pi}{2}\operatorname{erfcx}\!\left(-\frac{c+is}{2}\right).
\end{equation}
The state and operation responses are respectively $2\operatorname{Re}[I(1/2-a,s)+I(-1/2-a,s)]$ and $2\operatorname{Re}[I(1/2-2a,s)+I(-1/2,s)]$. The scaled complementary-error form avoids a large exponential times a small complementary-error value. Appendix~\ref{app:numerics} records which numerical values have a saved run output.

For the projected operation, the fold $g(x)=2[W(x)S_B(x)+S_B(-x)]$ obeys $W(0)=1$ and $W'(0^+)=-w(0)$. If $S_B$ is differentiable across zero, then $S'_B(0^+)=S'_B(0^-)$ in the relevant real spectrum and
\begin{equation}
g'(0^+)=2[-w(0)S_B(0)+S'_B(0^+)-S'_B(0^-)]=-2w(0)S_B(0).
\end{equation}
For $w(q)=e^{-q}$ and $S_B(\nu)=e^{-2|\nu|+\nu}$, the projected operation gives $W(x)=e^{-x}$ and $g(x)=2(e^{-2x}+e^{-3x})$. This fold and its first two derivatives are integrable on the positive half-line, so $g\in W^{2,1}(0,\infty)$ and both integrations by parts remain valid. The cusp violates differentiability of $S_B$ at zero because the left derivative is $3$ and the right derivative is $-1$. Their contribution to $-g'(0^+)$ is $2[3-(-1)]=8$. Together with the clock contribution $2w(0)S_B(0)=2$, this gives the inverse-square coefficient $10$, in agreement with the direct cosine transform. The preparation and operation in this subsection are distinct from the state wavefunction protocol.

A tail statement for a general state wavefunction requires regularity at the edge. If $f,f'$ are integrable and $f$ decays, integration by parts yields $\int_0^\infty f(q)e^{-ipq}dq=f(0^+)/(ip)+o(p^{-1})$. The right trace is determined by the half-line representative. With a vanishing trace and sufficiently regular higher derivatives, the first boundary term is absent. A function smooth and flat at zero can be extended by zero to a Schwartz function on the full line, producing a rapidly decaying shift density. This observation is about the state protocol; no arbitrary-wavefunction operation functional has been supplied.

\subsection{Fluid and elastic surface calculations}

For the homogeneous sphere, Poisson's equation gives $\Phi_0'(r)=4\pi G\rho r/3$. Adding $\Phi_\Lambda=-H^2r^2/2$ and integrating $p_0'=-\rho(\Phi_0'+\Phi_\Lambda')$ with $p_0(R)=0$ gives the pressure in Section~\ref{sec:material}. The negative-pressure region when $\rho<2\rho_\Lambda$ is excluded from the free, nonnegative-pressure equilibrium. For a surface harmonic $Y_{\ell m}$, the potential generated by the displaced density sheet solves Laplace's equation on each side. The regular interior factor is $r^\ell$ and the decaying exterior factor is $r^{-\ell-1}$. Continuity and the derivative jump $4\pi G\rho\eta$ give $\delta\Phi(R)=-4\pi G\rho R\eta/(2\ell+1)$. Eliminating the surface displacement in the Lagrangian pressure condition gives the exact Kelvin plus Newton--Hooke formula.

The elastic calculation must minimize over interior fields before reading the boundary stiffness. In unit-ball coordinates let $S=|X|^2Y(X/|X|)$ be harmonic quadratic and use the trial form $\xi/f=a\nabla S+b|X|^2\nabla S+cXS$. Incompressibility, static Stokes balance, the prescribed normal trace and vanishing tangential traction give respectively
\begin{equation}
4b+5c=0,\qquad d=10b+2c,\qquad 2a+2b+c=1,\qquad 2a+4b+c=0,
\end{equation}
where $p_*=(\mu f/R)dS$. Solving gives $(a,b,c,d)=(4/5,-1/2,2/5,-21/5)$. Equivalently $U=(8s-3s^3)/5$ and $V=4s/5-s^3/2$. Any solenoidal correction $w$ with zero normal trace has vanishing cross term with this solution by integration by parts, interior equilibrium and the free tangential traction. Its excess shear energy is $\mu\int|e(w)|^2dV$, so the polynomial solution minimizes the constrained quadratic functional up to rotations.

At the moving surface the minimized Stokes reaction is $19\mu f/(5R)$. The displaced mass sheet produces $\delta\Phi(R)=-3gf/5$, where $g=GM/R^2$, and the hydrostatic gradient is $p_0'(R)=-\rho(g-H^2R)$. Their sum gives the normal residual in Section~\ref{sec:material}. The independent energy variation uses a second-order volume correction for the surface $R+tfY+t^2k_2/2$. Fixed volume gives $R^2\int k_2d\Omega=-2Rf^2$. The shear, self-gravity and Newton--Hooke quadratic coefficients are
\begin{equation}
Q_{\mathrm{el}}=\frac{19\mu Rf^2}{10},\qquad
Q_{\mathrm{grav}}=\frac{\rho R^2g f^2}{5},\qquad
Q_H=-\frac{\rho H^2R^3 f^2}{2}.
\end{equation}
Together they yield $Q_{\min}=\rho H^2R^3f^2(u+19\zeta-5)/10$, with $\zeta=\mu/(\rho H^2R^2)$. The derivation verifies a static second variation, not a dynamical mode of an elastic star.

\subsection{Relativistic static matching}

The relativistic calculation uses the hard equation of state $p=\varepsilon-\varepsilon_s$ with a regular centre and a Kottler exterior. Write $C=GM/R$ and $x=H^2R^3/(GM)$. At weak compactness the regular interior logarithmic derivative $y=rZ'/Z$ of the static even-parity quadrupole obeys
\begin{equation}
y_-(R)=2+C\frac{16x-4}{7}+O(C^2).
\end{equation}
A self-bound fluid has a density step at its moving free surface. The angular Euler equation and $\Delta h=0$ determine its displacement, and integration of the polar equation through the sheet gives
\begin{equation}
[y]_-^+=-\frac3{1-x}+\frac35C+O(C^2).
\end{equation}
Treating $Z'$ as continuous on the coordinate sphere would miss this term and change even the Newtonian intercept. The exterior solution must also be regular at the cosmological horizon. Factoring $Z=fr^{-3}v$ gives the exact identity $(f^3r^{-4}v')'=30C f^2r^{-7}v$. The horizon-regular branch has finite $v$ and $f^3r^{-4}v'\to0$ there. Its integral form yields $v'(R)/v(R)=-5C+o(C)$ in the stated weak-compactness limit. The exterior derivative is consequently $y_{\mathrm{hor}}(R)=-3-(3+2x)C+o(C)$.

The matching residual is $D=y_-+[y]_-^+-y_{\mathrm{hor}}$. It expands as $D_0(x)+CD_1(x)+o(C)$ with
\begin{equation}
D_0(x)=5-\frac3{1-x},\qquad
D_1(x)=\frac{16x-4}{7}+\frac35+3+2x.
\end{equation}
At $x=2/5$, $D_0'= -25/3$ and $D_1=166/35$. The root shift is therefore $-D_1/D_0'=498/875$. Since $u=2/x$, the associated density shift is $-249/35$ times $C$. This is a static neutral crossing selected by a particular surface and horizon boundary problem. The source gives no dynamical growth rate for it.

\subsection{FRW integration, bubble subtraction and contacts}

The given-charge FRW calculation follows from setting $x=a^2$ in the two evolution equations. Direct differentiation gives $\ddot x=2(\dot a^2+a\ddot a)=4x-2$. Its general solution and first-integral classification appear in Section~\ref{sec:frw}. In the prepared-state calculation, the finite-cutoff stress instead follows mode equations and a switched Dyson amplitude. The finite sum has the Ward work term while the switches vary and a conserved stress afterward. The charge derivative still carries the signed trace. The common-cutoff matching energy limit does not justify replacing that trace by zero. Appendix~\ref{app:k} states the full signed decomposition and error budget.

For the large-$N$ response, the composite spectral decomposition is $G_\nu^2=B_\nu G_{\nu_c}+\int_0^\infty\rho_\nu(u)G_{iu}\,du$. The atom coefficient and continuum density in the supplied normalization are
\begin{align}
B_\nu&=\frac{\Gamma(3/2)\Gamma(3/2-\nu)^2\Gamma(\nu)^2}{2\pi^3\Gamma(3-2\nu)\Gamma(2\nu-3/2)},\\
\rho_\nu(u)&=\frac{|\Gamma(3/4+\nu+iu/2)\Gamma(3/4-\nu+iu/2)\Gamma(3/4+iu/2)^2|^2}
{8\pi^4|\Gamma(3/2+iu)\Gamma(iu)|^2}.
\end{align}
The mass source has a factor $1/2$, which cancels the factor $2$ in the connected composite Wick contraction. Subtracting at zero response frequency yields the finite integral for $\Pi_R$ displayed in Section~\ref{sec:largeN}. The static normalization $\Pi_R(0)=-\partial_\sigma F$ fixes the finite local term in this scheme. The Ward contact in $f_\omega$ is added with the sign stated there. The constrained determinant uses both $\delta\sigma$ and $\delta R$; a response of the scalar alone would omit the gravitational feedback that defines its growing mode.

%% file: sections/appB.tex
\section{Formal proof atlas}
% Lean scope and evidence cross-references revised by Codex at the author's request (2026-12-02).
\label{app:proofs}

This appendix identifies the formal statements behind the numbered results. A Lean theorem proves its stated mathematical proposition from its explicit arguments. It does not certify the source action, a numerical interval supplied as a premise, a physical port, or the applicability of a literature theorem. The source paths below refer to modules in \texttt{lean-paper/DeSitter/} in the \href{https://github.com/FirstPrinciplesLabs/science-results/tree/main/de-sitter-instability/lean-paper}{public repository}. The middle column gives the qualified Lean names, or identifies the numerical source when the result is computed outside Lean. The reported build used Lean 4.34.0; the ledger records its axiom audit as \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. This is an index of checked propositions, not a substitute for their displayed hypotheses.

\subsection{Method records and evidence scope}

The earlier-session record includes a parallel-ray counterexample to the proposed first-post-Minkowskian pair-kernel bound, where $F=1/2$, and a corrected sign convention $z=-m^{2}/H^{2}$. These are algebraic and bookkeeping checks, not conclusions about de Sitter instability. The theorem hypotheses for Result~2.5 are matched to the interacting wedge and to the physical clock projection in Appendix~\ref{app:clock-hypotheses}. Numerical inputs and error accounting appear in Appendix~\ref{app:numerics}.

\subsection{Theorem hypotheses for the clock corner in Result 2.5}
\label{app:clock-hypotheses}

\begin{enumerate}
\item \emph{A faithful normal state and geometric modular time.}
For $r,m>0$ and the Wick-ordered, bounded-below polynomial, Theorem~8.4.1 of Barata--J\"akel--Mund gives integrability of the Euclidean interaction weight. Theorems~9.3.5(i,iii) and 9.3.6 identify the interacting vacuum vector, its cyclicity and separation on the wedge, and its modular boosts. Theorems~9.3.10 and 10.2.4(iv) identify the geodesic-KMS vacuum and the proper-time inverse temperature $2\pi r$. The numbers here refer to the cited arXiv v5 \cite{bjm}. These statements supply the state $\omega$ of the specific wedge $M$ used to form its continuous core.

\item \emph{One invariant vector and two-sided coefficient decay.}
J\"akel--Mund, Theorem~4.1, requires finite propagation, established for this interaction by Barata--J\"akel--Mund, Theorem~10.1.1. Locality, covariance, weak additivity and the global algebra $B(\mathcal H)$ follow for this vacuum net \cite[Thm.~4.1(i)--(v$'$)]{jm}. Thus Borchers--Buchholz, Theorem~4.3(b) and the proof of Corollary~4.4, give $E_0\mathcal H=\mathbb C\Omega$ \cite{bb}. Uniqueness among geodesic-KMS states alone would leave this step open. Their Eq.~(4.6) is a time average. For the pointwise limit, $SO_0(1,2)$ is connected, noncompact and simple with finite centre, and $U|_{\Omega^\perp}$ is continuous with no invariant vector. Its boost matrices escape in both directions. Ciobotaru, Theorem~1.1, therefore supplies the required decay \cite{ciobotaru}. Vacuum invariance converts $\omega(b\sigma_t^\omega(a))$ to the order required in Proposition~3.7 by exchanging $a,b$ and reversing $t$.

\item \emph{The physical projection lies in the group algebra.}
The model choice is one clock with accessible algebra $B(L^2(\mathbb R_+))$ before the constraint and additive generator $H_W+q_0$. In the CLPW conjugated representation its energy is $q=-(H_W+x)$ and $\lambda(t)=e^{it\beta q}$ implements $\sigma_t^\omega$ on $M$. Thus $p=\mathbf 1_{[0,\infty)}(q)$ belongs to $L=\lambda(\mathbb R)''$, and the trace measure $\beta e^{-\beta q}\,dq$ on $q\ge0$ has total mass one \cite[Sec.~2.4, Eqs.~(2.5)--(2.12)]{clpw}. This identifies the observer corner, its energy algebra and its time unitaries together. An abstract isomorphism of the ambient cores alone would leave the choice of $L$ undetermined \cite[Sec.~2.1]{houdayer}.

\item \emph{Mixing on this finite corner.}
Houdayer--Raum, Proposition~3.7, requires a faithful normal state and pointwise two-sided mixing of its modular group. It applies to the wedge by the first two steps. The core expectation of their Sec.~2.1 preserves the semifinite trace. Lemma~3.6(i)$\Rightarrow$(ii) passes mixing to every nonzero finite projection in $L$, including this half-line $p$. Definition~3.5 then applies to the centred $X,Y$ and the bounded weakly null family $p\lambda(-s/\beta)p$ \cite{houdayer}. Weak nullity uses the absolutely continuous clock measure and the Riemann--Lebesgue lemma. The trace pairing in the main text and bounded approximation in $L^1(A,\tau)$ give convergence for every fixed $X$ against every normal functional. This last deduction is an analytic argument in the paper.

\item \emph{Formal scope and the limiting state.}
C12 (\path{DeSitter.M2.wedge_factorization}) takes covariance and matrix-coefficient decay as hypotheses. C14 (\path{DeSitter.S3.return_iff_restriction}) takes return and trace preservation as hypotheses. In this application a normal preparation $\rho$ has limit $\rho\circ E_q$; it has limit $\tau$ on all records exactly when $\rho|_Q=\tau|_Q$. The state retains its own clock-energy distribution. The companion declaration \path{DeSitter.S3.trace_preserved_by_return} gives trace preservation from stationarity and return evaluated in the trace. The operator-algebra construction and the proof of return for the physical $pNp$ are outside Lean.
\end{enumerate}

\subsection{Main-result crosswalk}

\begin{footnotesize}
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}p{0.11\textwidth}p{0.41\textwidth}p{0.40\textwidth}@{}}
\toprule
Claim & Lean declaration or other evidence & Exact role and external input \\
\midrule\endfirsthead
\toprule Claim & Lean declaration or other evidence & Exact role and external input \\ \midrule\endhead
\bottomrule\endfoot
1.1 & \path{Cond.B01.restrict_kms}, \path{Cond/B01.lean} & Conditional on ambient closed-strip witnesses and a common-unit invariant inclusion. Unitality supplies normalization. \\
1.2 & \path{DeSitter.Access.local_expectation}, \path{Base/Level1Access.lean} & Finite complex-matrix partial-trace identity. The trace-class extension has separate analytic assumptions. \\
1.3 & \path{DeSitter.S3.invariant_restriction}, \path{S3/Records.lean} & Invariance after equivariant inclusion with the state and dynamics unchanged. It does not address changed preparation. \\
2.1 & \path{DeSitter.Clock.exponential_clock_cauchy}, \path{DeSitter.Clock.clock_density_mass}, \path{Base/Level2Clocks.lean} & Normalized exponential half-line wavefunction and Cauchy density. The operation protocol is separately defined. \\
2.2 & \path{DeSitter.Clock.dressed_tails}, \path{Base/Level2Clocks.lean} & The two supplied transfer multipliers have the same $4aS_B(0)$ tail coefficient for real Schwartz $S_B$. The preparation and readout determine the multipliers. \\
2.3 & \path{DeSitter.S3.undressed_schwartz}, \path{S3/Spectra.lean} & Schwartz undressed response. It does not assert a tail for nonsmooth spectral data. \\
2.4 & \path{DeSitter.M2.half_trace}, \path{DeSitter.M2.zero_trace_tail}, \path{M2/HalfFourier.lean} & For an absolutely continuous half-line representative with the C02 integrability and endpoint conditions, $f(0)=0$ gives $t^2|\widehat f(t)|^2\to0$. The state protocol convolves the resulting kernel with the undressed response. \\
2.7 & \path{DeSitter.Top10.projected_operation_tail}, \path{DeSitter.Top10.sobolev_cosine_tail}, \path{Top10/ClockTail.lean} & Lean proves the endpoint limit for the supplied cosine fold with the stated Sobolev and spectral regularity. The projected preparation and readout specify that fold. \\
2.5 & \path{DeSitter.M2.wedge_factorization}, \path{DeSitter.S3.return_iff_restriction}, \path{DeSitter.S3.trace_preserved_by_return}, \path{M2/Mixing.lean}, \path{S3/Records.lean} & C12 takes mixing and covariance as inputs. C14 takes corner return as input. Appendix~\ref{app:clock-hypotheses} identifies the physical projection and gives the literature and analytic steps establishing that input. \\
2.6 & \path{Light.C29.bounded}, \path{Light.C29.closed_left}, \path{Light/C29.lean} & A population-inverted qubit with rates 3 and 1 and gap $17/10$ is stable. The energy-powered general claim stays open. \\
3.1 & \path{DeSitter.Fluid.surface_frequency}, \path{Base/Level3Fluid.lean} & Algebra from supplied Euler and surface matching equations for the homogeneous fluid sphere. \\
3.2 & \path{DeSitter.Algebra.shape_threshold}, \path{DeSitter.Fluid.dipole_translation}, \path{Base/VerifiedAlgebra.lean}, \path{Base/Level3Fluid.lean} & Threshold algebra; interpretation of the dipole as centre displacement comes from the fluid derivation. \\
3.3 & \path{DeSitter.Algebra.unstable_iff_le_cutoff}, \path{DeSitter.Algebra.unstable_shape_count}, \path{DeSitter.Algebra.all_shapes_unstable}, \path{Base/VerifiedAlgebra.lean} & For the supplied shape spectrum, strict cutoff and multiplicity at $r>2$, and instability of every $\ell\ge2$ at $r\le2$. Hydrostatic admissibility is a separate condition (3.4). \\
3.4 & \path{DeSitter.S1.pressure_profile}, \path{S1/Material.lean} & Given the hydrostatic pressure equation and zero surface pressure, Lean integrates the profile and tests nonnegativity. \\
3.5 & Unit conversion & Numerical illustration using a chosen cosmological density and proton mass. \\
3.6 & \path{DeSitter.Merge.positive_crossing_count}, \path{DeSitter.D08.damping_index}, \path{Merge/DampingChecks.lean}, \path{D08/Main.lean} & Constant finite real symmetric Rayleigh pencil, positive mass, nonnegative damping and no gyroscopic term. \\
3.7 & \path{DeSitter.D08.damping_index_invariant}, \path{D08/Main.lean} & Equality of right-half-plane root counts under two positive-semidefinite dampings for fixed positive mass and symmetric stiffness in the finite Rayleigh model. \\
3.8 & \path{DeSitter.Flagship.matching_slope}, \path{DeSitter.D09.hard_quadrupole_neutral_curve}, \path{Flagship/Main.lean}, \path{G05/D09.lean} & Static hard-EOS quadrupole with moving surface and horizon-regular exterior supplied. No dynamical growth rate. \\
3.9 & \path{DeSitter.ElasticQuadrupole.marginal}, \path{Cond.D14.relaxed_minimum}, \path{Cond.D14.quadrupole}, \path{Hard/ElasticQuadrupole.lean}, \path{Cond/D14.lean} & The Stokes trial field and its free-surface Green identity supply the variational inputs. Lean proves minimality under these inputs and the relaxed coefficient 19. \\
3.10 & \path{DeSitter.Flagship.affine_negative}, \path{DeSitter.Top10.affine_runaway}, \path{Flagship/Main.lean}, \path{Top10/Affine.lean} & Explicit volume-preserving prolate path in the Newton--Hooke functional. No Euler evolution. \\
3.11 & \path{DeSitter.Cond.D28.ordered_diffusion}, \path{Cond/D28.lean} & Conditional spectral ordered limit, with KMS, uniform Ohmic behaviour and ultraviolet control as premises. Bath identification is external. \\
3.12 & \path{DeSitter.Top10.gyroscopic_counterexample}, \path{Top10/Gyroscopic.lean} & Exact $2\times2$ witness. It does not alter the Rayleigh theorem's hypotheses. \\
4.1 & \path{DeSitter.Bounce.contracting_bounce}, \path{DeSitter.Bounce.solution_on_interval}, \path{DeSitter.S1.critical_outer_limit}, \path{Base/Level4Bounce.lean}, \path{S1/Friedmann.lean} & Given the Friedmann equations and constant $k$, Lean proves the outer reversal criterion, uniqueness on the solution interval and the critical asymptote. \\
4.2 & \path{DeSitter.Algebra.frw_subcritical}, \path{DeSitter.M3.inner_orbit_to_zero}, \path{Base/VerifiedAlgebra.lean}, \path{M3/InnerOrbit.lean} & For $0<k<1/4$, Lean identifies the inner allowed interval and constructs a contracting solution reaching zero in finite time. \\
4.3 & \path{DeSitter.Cond.E14.physical_energy_moment}, \path{DeSitter.Cond.E17.half_line_calibration}, \path{Cond/E14Physical.lean}, \path{Cond/E17.lean} & Conditional clock kinematics only. Neither theorem identifies a radiation charge or its measured persistence. Full claim open. \\
4.4 & \path{DeSitter.S1.number_cutoff}, \path{DeSitter.S1.quoted_cutoffs}, \path{S1/Preparation.lean} & Nested finite nonnegative number sums and comparisons of printed decimals. Signed continuum stress and cosmological fate remain open. \\
4.5 & \path{DeSitter.Top10.Stress.prepared_triangle}, \path{DeSitter.Top10.Stress.common_cutoff}, \path{Top10/Stress.lean} & Finite common-cutoff Ward identity with differentiable switching. Renormalized continuum conservation is separate. \\
4.6 & \path{DeSitter.Top10.proper_horizon}, \path{DeSitter.Top10.static_horizon}, \path{Top10/Recoil.lean} & Boosted free orbit. Horizon arrival uses probe proper time; old static time diverges. \\
4.11 & \path{DeSitter.S1.trace_source}, \path{DeSitter.MatchingSlice.transport_matching_charge}, \path{DeSitter.MatchingSlice.trace_endpoint}, \path{S1/Friedmann.lean}, \path{K/MatchingSlice.lean} & Trace transport and a derivative test for charge drift under the stated convergence and conservation hypotheses. The continuum trace sign and its integral along the coupled history remain open. \\
5.1--5.2 & Background solver and interval brackets (Appendix~\ref{app:numerics}) & The gap and the two branch locations are computed in the prescribed scheme. The interval calculation encloses the local solutions. \\
5.3 & \path{DeSitter.S2.positive_growth_zero}, \path{S2/Gravity.lean} & Continuity and opposite endpoint signs imply existence of a real zero. At $\alpha=0$, Python interval arithmetic locates the root (Appendix~\ref{app:growth-location}). Row 5.4 counts roots in the band. \\
5.4 & \path{DeSitter.F16.BoundaryBudget.winding_certificate}, \path{DeSitter.F16.root_count_certificate}, \path{F16/Main.lean} & Lean checks winding transport and the conditional count. At $\alpha=0$ the spectral model and interval bounds supply the inputs. For variable $\alpha$ the variation, crossing test and critical values are analytic and interval results (Appendix~\ref{app:r2-certificate}). \\
5.5 & \path{DeSitter.Ward.inherited_residual_and_correction}, \path{DeSitter.S2.ward_acceleration}, \path{Base/Level5Ward.lean}, \path{S2/Gravity.lean} & Given the $q=4$ sum rule and inherited expression, Lean proves the residual and unique cancelling sign. Step B derives the contact in the Hadamard scheme. The acceleration identity uses the supplied Ward law and constraint. \\
5.6 & \path{DeSitter.M3.static_slope}, \path{M3/Dynamics.lean} & Lean differentiates the supplied regular branch equations. The numerical branch solution and Wick-square derivatives give the quoted slope. \\
5.7 & \path{DeSitter.S2.light_atom_positive}, \path{S2/Gravity.lean} & Positivity of the stated light-atom expressions in the given mass interval. The spectral decomposition supplies the atom and continuum. Their quoted values come from numerical evaluation. \\
5.8 & Interval background calculation (Appendix~\ref{app:numerics}) & The enclosed upper-branch gap is strictly positive. \\
5.9 & \path{DeSitter.Algebra.upper_branch_effective_gravity}, \path{Base/VerifiedAlgebra.lean} & Lean proves the sign of the effective coupling from the supplied coefficient and Wick-square value in the stated scheme. \\
5.10 & \path{DeSitter.S2.unique_scaling_gap}, \path{DeSitter.S2.mean_and_sensitivity}, \path{S2/Scaling.lean} & Reduced equation and conditional scaling implication. Microscopic asymptotics are open. \\
5.11 & \path{DeSitter.M4.forced_mode}, \path{DeSitter.M4.clock_transform}, \path{DeSitter.S3.resource_separation}, \path{M4/Pole.lean}, \path{M4/ClockLaw.lean}, \path{S3/Scaling.lean} & The pole and clock models and the H32 noise and disturbance ratios use prescribed inputs. A matched preparation, physical receiver residue and control of transients remain open. \\
6.3 & \path{DeSitter.Merge.dark_rhp_kernel}, \path{DeSitter.Merge.dark_solution}, \path{Merge/DampingChecks.lean} & A growing solution has exactly zero second-coordinate readout in the explicit two-coordinate model. \\
6.4 & \path{DeSitter.Merge.worldline_stationary}, \path{DeSitter.G05.regulated_stationary}, \path{Merge/WorldlineCheck.lean}, \path{G05/Main.lean} & An integrable scaling kernel gives a midpoint-independent pullback, with prescribed regulator transport. Extension to singular bidistributions requires a well-defined pullback and a scaling subtraction. \\
6.5 & \path{DeSitter.Top10.collocated_crossing}, \path{Top10/Residue.lean} & Hermitian transverse crossing and collocated readout. Physical port map not supplied. \\
6.6 & \path{DeSitter.Top10.fredholm_transfer_residue}, \path{DeSitter.Top10.pole_ward_ratio}, \path{Top10/Fredholm.lean} & 1D kernels, range condition, transverse crossing and nonzero reference residue for the ratio. \\
6.7 & \path{DeSitter.Top10.thermal_flux}, \path{DeSitter.Top10.divergence_at_centre}, \path{DeSitter.Top10.central_flux_balance}, \path{Top10/Flux.lean} & Flux, central divergence and cancellation using the specified thermal tensor and frame. The physical subtraction fixes that tensor. \\
6.8 & \path{DeSitter.Top10.energy_mean_return}, \path{Top10/EnergyTails.lean} & Setwise convergence plus eventual first-moment integrability and uniform absolute-tail control. Not established for the interacting preparation. \\
\end{longtable}
\end{footnotesize}

The atlas deliberately separates a formal conditional from an empirical input. For example, the F16 theorem transfers a winding through a nonzero straight homotopy once a boundary floor and error cap are supplied. The interval calculation supplies those inequalities for the raw Step D determinant. Neither formal step fixes the last digits of the positive root. Similarly, a conditional expectation theorem can propagate return to a restricted algebra once return and trace preservation are assumed. It does not establish mixing in a physical wedge. These distinctions are needed whenever a formal theorem is quoted in the main text.
\subsection{Supporting formal inventory}

The first column pairs a calculation ID with its associated ledger item. Some calculations establish a special case or supply a mathematical step toward an open physical claim. The last column gives the scope of that calculation. Mathematical premises and empirical inputs remain premises when the formal result is used.

\begin{footnotesize}
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}p{0.13\textwidth}p{0.38\textwidth}p{0.41\textwidth}@{}}
\toprule Item & Qualified theorem names & Ledger scope \\ \midrule\endfirsthead
\toprule Item & Qualified theorem names & Ledger scope \\ \midrule\endhead
\bottomrule\endfoot
E02 $\to$ 4.5 & \path{DeSitter.Top10.Stress.prepared_triangle}, \path{DeSitter.Top10.Stress.common_cutoff} & PROVED. Given the mode equations, Wronskians and switch derivatives, Lean derives the triangle stress identity and sums it at a common finite cutoff. Conservation follows after switching. \\
G04 $\to$ 6.6 & \path{DeSitter.Top10.fredholm_transfer_residue}, \path{DeSitter.Top10.pole_ward_ratio} & PROVED-WITH-CORRECTION. For a one-dimensional Fredholm crossing with nonzero transverse derivative, Lean gives the transfer residue. A Ward residue ratio additionally needs a nonzero reference residue. \\
F07 $\to$ 5.4 & \path{DeSitter.Top10.reference_floor}, \path{DeSitter.Top10.lower_band_exclusion}, \path{DeSitter.Top10.lower_band_decimal_margin} & PROVED. For the light-subtracted determinant a supplied uniform error smaller than the reference floor excludes zeros. The numerical margins for the raw determinant belong to F16. \\
G02 $\to$ 6.5 & \path{DeSitter.Top10.collocated_crossing} & PROVED. For a Hermitian crossing with positive derivative form on its kernel, Lean proves that the collocated residue has rank equal to the rank seen by the readout. \\
B06 $\to$ 6.7 & \path{DeSitter.Top10.thermal_flux}, \path{DeSitter.Top10.divergence_at_centre}, \path{DeSitter.Top10.central_flux_balance} & PROVED. Given the thermal tensor and frame, Lean computes the radial flux and its central divergence, which cancels the central dilution term. \\
H01 $\to$ 6.8 & \path{DeSitter.Top10.energy_mean_return} & PROVED. Setwise convergence, first-moment integrability and late uniform absolute-tail control give convergence of measured means. \\
D19 $\to$ 3.10 & \path{DeSitter.Top10.affine_runaway}, \path{DeSitter.Top10.spherical_quadrupole}, \path{DeSitter.Top10.homogeneous_sphere_local_mode} & PROVED. For the supplied Newton--Hooke shear-free energy and subcritical parameter, Lean exhibits positive local stiffness and a volume-preserving prolate path with energy tending to $-\infty$. \\
H06 $\to$ 3.12 & \path{DeSitter.Top10.gyroscopic_counterexample} & PROVED. An explicit two-coordinate gyroscopic pencil has negative stiffness directions and purely imaginary roots. \\
D03 $\to$ 4.6 & \path{DeSitter.Top10.proper_horizon}, \path{DeSitter.Top10.same_orbit_tube_time}, \path{DeSitter.Top10.static_tube}, \path{DeSitter.Top10.static_horizon}, \path{DeSitter.Top10.tube_logarithmic} & PROVED-WITH-CORRECTION. For the specified recoiling geodesic, the original horizon is reached in finite probe proper time. Static time diverges there. \\
C07 $\to$ 2.7 & \path{DeSitter.Top10.sobolev_cosine_tail}, \path{DeSitter.Top10.projected_operation_tail} & PROVED. For the given projected fold, integrable endpoint derivatives and a spectrum differentiable across zero yield the coefficient $2w(0)S_B(0)$. \\
D01 $\to$ 3.4 & \path{DeSitter.S1.pressure_profile} & PROVED. Integrating the supplied hydrostatic equation with zero surface pressure gives nonnegative pressure throughout the ball precisely when $g\ge H^2$. \\
D02 $\to$ 3.2 & \path{DeSitter.S1.quadrupole_radius} & PROVED, the radius ratio and 0.7368-0.7369 bounds, conditional on the marginal quadrupole frequency and static radius. \\
D11 $\to$ 3.8 & \path{DeSitter.S1.slope_order}, \path{DeSitter.S1.critical_density_derivative} & PROVED, ordering of the printed rational multipole slopes and negative critical-density derivative from a positive input slope; the relativistic slope formula is supplied. \\
D15 $\to$ 3.9 & \path{DeSitter.S1.elastic_tower} & PROVED, strict ordering of the supplied elastic tower threshold at fixed nonnegative shear parameter; the threshold formula is an input. \\
D16 $\to$ 3.9 & \path{DeSitter.S1.affine_marginality} & PROVED. For the restricted affine displacement the frequency vanishes at $u+25\zeta=5$, with $\zeta=\mu/(\rho H^2R^2)$. Relaxation over admissible fields gives 19 in 3.9. \\
D30 $\to$ 3.10 & \path{DeSitter.S1.virial_descent} & PROVED, the two virial descent inequalities are equivalent under $W<0$ and virial equilibrium. \\
D32 $\to$ 3.13 & \path{DeSitter.S1.invariant_variance} & PROVED, invariant finite first and second moments of an exponentially amplified coordinate force zero variance. \\
D34 $\to$ 3.8 & \path{DeSitter.S1.higher_static_forms} & PROVED. The supplied common-domain form bound implies static positivity for $\ell\ge3$ in the stated $(x,w)$ window at sufficiently small compactness relative to $w_0>0$. \\
D36 $\to$ 3.14 & \path{DeSitter.S1.growing_mode_real} & PROVED, a separated growing root is positive real given its Green identity and positive mass form. \\
D38 $\to$ 3.15 & \path{DeSitter.S1.shear_shift}, \path{DeSitter.S1.shear_prolate_boundary} & PROVED. The specified affine energy depends on $\chi_{\mathrm{eff}}=\chi-3\eta$. Local marginality occurs at $\chi_{\mathrm{eff}}=2/5$ and unbounded prolate descent occurs precisely at $\chi_{\mathrm{eff}}>0$. \\
D39 $\to$ 3.16 & \path{DeSitter.S1.subhorizon_competitor}, \path{DeSitter.S1.rescale_derivative}, \path{DeSitter.S1.image_bound_iff}, \path{DeSitter.S1.compact_image_bound} & PROVED-WITH-CORRECTION, the fixed lower-energy isochoric reference competitor must have a bounded image (for example, continuity on the closed reference ball). At fixed dimensionless parameters with $HR$ tending to zero, its entire physical image is subhorizon and the rescaling preserves the Jacobian. \\
E01 $\to$ 4.7 & \path{DeSitter.S1.trace_source}, \path{DeSitter.S1.radiation_charge_constant} & PROVED, homogeneous conservation gives the trace-source equation; a traceless signed radiation difference has constant charge on a connected epoch. \\
E03 $\to$ 4.8 & \path{DeSitter.S1.history_subtraction} & PROVED, common final-time local insertions cancel for equal final coupling and free state; integrable history-dependent mode terms leave the stated weighted difference. \\
E07 $\to$ 4.1 & \path{DeSitter.S1.critical_outer_limit} & PROVED, critical contracting outer branch stays above 1/2 at finite time and approaches it exponentially. \\
E08 $\to$ 4.9 & \path{DeSitter.S1.joint_scaling}, \path{DeSitter.S1.matching_slice_limit} & PROVED. The prescribed joint scaling gives $\gamma\bar\lambda^2/\epsilon^4=A^{-4}$. At fixed $k$, $k\eta_m^4\to0$ as $\eta_m\to0$. The radiation amplitude is assigned. \\
E09 $\to$ 4.3 & \path{DeSitter.S1.resonant_weight} & PROVED for resonant absorption energy transfer and unit diagonal projected-clock weight; finite-window readout remains open. \\
E11 $\to$ 4.3 & \path{DeSitter.S1.gaussian_pair} & PROVED for the DC-normalized mixed pair factor of the specified Gaussian time switch. \\
E12 $\to$ 4.3 & \path{DeSitter.S1.high_gap_sign} & PROVED for eventual sign of the displayed positive-response coefficient with $c,H>0$ and finite $d$; finite-preparation remainder remains open. \\
E15 $\to$ 4.4 & \path{DeSitter.S1.number_cutoff}, \path{DeSitter.S1.quoted_cutoffs} & PROVED only for nested finite nonnegative number sums and comparisons of archived rounded net-charge inputs; continuum net-stress convergence and fate remain open. \\
E18 $\to$ 4.10 & \path{DeSitter.S1.tidal_calibration}, \path{DeSitter.S1.tidal_static}, \path{DeSitter.S1.tidal_outer_bound}, \path{DeSitter.S1.tidal_collapse} & PROVED. From the given radiation FRW acceleration, Lean obtains $Q=3k/a^4$, its static value, an outer-branch bound and divergence at collapse. A quantum readout requires additional dynamics. \\
F01 $\to$ 5.5 & \path{DeSitter.S2.ward_acceleration} & PROVED for the normalized linear Ward derivative from the stated local identity and conservation derivative. \\
F02 $\to$ 5.13 & \path{DeSitter.S2.auxiliary_hessian}, \path{DeSitter.S2.auxiliary_response} & PROVED for auxiliary-Hessian elimination with nonzero denominator (and lambda not equal to 0 for the unscaled Hessian); sign follows the supplied trace convention. \\
F08 $\to$ 5.3 & \path{DeSitter.S2.positive_growth_zero} & PROVED for existence of some $0<s<2$ given continuous real determinant, no auxiliary singularity, and strict endpoint signs; numerical rate and root count remain separate. \\
F09 $\to$ 5.7 & \path{DeSitter.S2.light_atom_positive} & PROVED for positivity of the printed light-atom location and Gamma coefficient in the specified mass interval; atom existence is supplied by spectral decomposition. \\
F11 $\to$ 5.10 & \path{DeSitter.S2.unique_scaling_gap}, \path{DeSitter.S2.scaling_signs} & PROVED for unique positive root and opposite static/growth signs in the supplied leading reduced equation; microscopic scaling limit remains open. \\
F15 $\to$ 5.10 & \path{DeSitter.S2.mean_and_sensitivity} & PROVED. An $O(g^{-1/2})$ bound gives $gX\to0$. The nonzero limit of $g\partial_H X$ is a separate hypothesis. Its microscopic origin is open. \\
F17 $\to$ 5.14 & \path{DeSitter.S2.curvature_transfer}, \path{DeSitter.S2.zero_curvature_example} & PROVED-WITH-CORRECTION. At $H=1$ the specified linear Ward, trace and geometric relations imply $\delta Q=-(s+2)\delta R/[6(s+4)]$ for real $s>0$. Forming a ratio requires $\delta R\ne0$. \\
F18 $\to$ 5.15 & \path{DeSitter.S2.pole_newton_contact}, \path{DeSitter.S2.pole_factorization}, \path{DeSitter.S2.canonical_pole_det}, \path{DeSitter.S2.pole_parameter_map}, \path{DeSitter.S2.matched_inverse_pole} & PROVED within the stated local quadratic pole action, retain the Newton contact and match a supplied pole and inverse-determinant residue in z; continuum isolation and clock signal remain open. \\
G01 $\to$ 6.3 & \path{DeSitter.S2.dark_subspace}, \path{DeSitter.S2.negative_index_le_port_rank} & PROVED. The dark subspace is $E\cap\ker T$. Nonnegativity of the static form on $\ker T$ bounds its negative index by the port rank. \\
G03 $\to$ 6.6 & \path{DeSitter.S2.ward_on_mode}, \path{DeSitter.S2.ward_on_mode_residue} & PROVED, supplied Ward map identity at a kernel vector yields the mode identity; residue ratio additionally needs transverse denominator and nonzero reference residue. \\
G08 $\to$ 6.9 & \path{DeSitter.S2.signed_shell_crossing} & PROVED. The common-radius shell junction equation with $f_B>0$ gives the mixed mass $\alpha\beta/(r^n f_B)$ and a conditional Nariai bound. \\
G12 $\to$ 6.10 & \path{DeSitter.S2.lived_endpoint_power} & PROVED. The supplied contact order $m$ and response power $p$ yield the lived-time exponent $mp$. \\
G13 $\to$ 6.11 & \path{DeSitter.S2.moving_window_nonuniform} & PROVED, separated limiting selected signals and references exclude uniform convergence over windows eventually containing the selections; fixed-record return is unaffected. \\
A01 $\to$ 1.2 & \path{DeSitter.S3.orthogonal_spectators} & PROVED, orthogonal spectator vectors give zero global overlap and equal expectations for all local tensor-identity operators. \\
A04 $\to$ 1.4 & \path{DeSitter.S3.finite_gate_expansion}, \path{DeSitter.S3.one_pass_coefficient}, \path{DeSitter.S3.branch_time_order}, \path{DeSitter.S3.alternating_excluded} & PROVED for raw coefficients of finite one-pass factorized gate experiments, branch-time cut and exclusion of alternating four-words. \\
B03 $\to$ 1.3 & \path{DeSitter.S3.invariant_restriction} & PROVED, equivariant inclusion and invariant functional imply invariant restriction when the dynamics is unchanged. \\
B04 $\to$ 1.5 & \path{DeSitter.S3.thermal_bookkeeping} & PROVED, common finite thermal-stress subtraction cancels; the supplied conformal-scalar coefficient is an input. \\
B05 $\to$ 1.6 & \path{DeSitter.S3.hydrostatic_balance} & PROVED, the supplied static radiation profile obeys pointwise hydrostatic balance where $f>0$. \\
B10 $\to$ 1.7 & \path{DeSitter.S3.redshifted_reset}, \path{DeSitter.S3.reset_missing_temperature} & PROVED-WITH-CORRECTION. Given $N,T_H>0$ and the reset inequality with $\beta_{\mathrm{loc}}=N/T_H$, Lean derives $T_H I\le NQ$. Inferring a horizon flux requires an energy balance. \\
C01 $\to$ 2.3 & \path{DeSitter.S3.undressed_schwartz} & PROVED, undressed response of the supplied Schwartz density decays faster than every fixed inverse power. \\
C04 $\to$ 2.1 & \path{DeSitter.S3.resolution_moments}, \path{DeSitter.S3.clock_resolution} & PROVED. For the specified kernel, unit mass and first absolute moment $2w/\pi$ give a convolution error at most $2wL/\pi$ for an $L$-Lipschitz record. \\
C06 $\to$ 2.2 & \path{DeSitter.S3.balance_slope} & PROVED. Differentiating two-sided detailed balance at zero gives $S'(0)=\beta S(0)/2$ in the stated spectral convention. \\
C08 $\to$ 2.7 & \path{DeSitter.S3.cusp_operation} & PROVED for the explicit cusp example with tail coefficient 10 versus endpoint prediction 2; reuses the top-ten tail theorem without duplicating its ledger row. \\
C14 $\to$ 2.5 & \path{DeSitter.S3.return_iff_restriction}, \path{DeSitter.S3.biased_expectation}, \path{DeSitter.S3.trace_preserved_by_return} & PROVED-WITH-CORRECTION. The return criterion uses $\tau(EX)=\tau(X)$. Stationarity of the trace and return imply that identity. Physical corner return is an input. \\
C15 $\to$ 2.5 & \path{DeSitter.S3.isometric_return}, \path{DeSitter.S3.functional_norm_return} & PROVED, isometric L squared or functional-norm return to a fixed target forces initial equality under the stated nontrivial time filter. \\
C16 $\to$ 2.5 & \path{DeSitter.S3.selected_history_return} & PROVED, fixed finite selected histories inherit bounded-record return; the limiting selected probability ratio requires a strictly positive limiting denominator. \\
C21 $\to$ 2.8 & \path{DeSitter.S3.three_gap_balance} & PROVED, three strictly positive rate denominators and one common $\beta$ imply $r(a)r(b)=r(a+b)$, a necessary common-temperature test. \\
C25 $\to$ 2.9 & \path{DeSitter.S3.gibbs_signed_power} & PROVED, the signed detector power formula at the supplied weak-coupling order, Gibbs populations, and symmetric squared matrix elements. \\
H12 $\to$ 3.11 & \path{DeSitter.S3.outgoing_flux} & PROVED for positive outgoing quadrupole flux of the supplied rational kernel; matching it to a physical bath remains open. \\
H14 $\to$ 3.11 & \path{DeSitter.S3.matched_multipole}, \path{DeSitter.S3.matched_radius}, \path{DeSitter.S3.matched_quadrupole} & PROVED for cancellation of the common port factor and conditional radius-independent quadrupole coefficient, given coupling and transmission in the same normalization; physical mass-multipole matching remains open. \\
H15 $\to$ 3.11 & \path{DeSitter.S3.threshold_temperature}, \path{DeSitter.S3.diffusion_window}, \path{DeSitter.S3.diffusion_family} & PROVED for the homogeneous-threshold temperature and conditional diffusion-window power scaling; nonlinear timescale interpretation remains an input. \\
H18 $\to$ 6.12 & \path{DeSitter.S3.gibbs_cross_zero} & PROVED, reciprocal cross-port three-level Gibbs example has a positive-gain growing zero, so positivity of distinct-port transfer cannot be presumed. \\
H19 $\to$ 6.13 & \path{DeSitter.S3.occupation_integral}, \path{DeSitter.S3.occupation_eq_solution}, \path{DeSitter.S3.dense_solution_ode}, \path{DeSitter.S3.control_threshold}, \path{DeSitter.S3.occupation_pole} & PROVED. The reduced occupation ODE has an explicit solution, a finite threshold time and an inverse-square-root divergence as the critical time is approached from below. Its application to the full theory remains open. \\
H20 $\to$ 6.14 & \path{DeSitter.S3.finite_band_budget} & PROVED for finite-band uniform-occupation free-energy budget and the smaller kinetic/gravity control cutoff; interacting renormalized stress is separate. \\
H28 $\to$ 5.11 & \path{DeSitter.S3.clock_constraint} & PROVED for nonnegative kinematic clock energies and exact energy constraint in the local pole EFT; measured matched signal remains open. \\
H32 $\to$ 5.11 & \path{DeSitter.S3.resource_separation} & PROVED. For $s>0$ and the supplied seed, noise and disturbance powers, both ratios to the amplified seed vanish when \mbox{$2\delta<\beta<1/2$}. Readout residue and apparatus matching remain open. \\
H33 $\to$ 6.1 & \path{DeSitter.S3.parallel_ray_symbols} & PROVED for the transcribed parallel-ray classical-symbol kernels, constraint contribution 1/2 and complete symbol zero in the stated units. \\
D05 $\to$ 3.17 & \path{DeSitter.M1.recoil_covariance} & PROVED, recoil\_covariance proves an equivalence. The symmetric position-velocity covariance solves the OU Lyapunov equation exactly when its diagonal is $D/(\zeta k),D/(M\zeta)$ and its off-diagonal is zero. \\
D08 $\to$ 3.6-3.7 & \path{DeSitter.M1.rayleigh_matrix_index}, \path{DeSitter.M1.positive_determinant_count}, \path{DeSitter.M1.rayleigh_determinant_order}, \path{DeSitter.M1.rayleigh_rhp_real}, \path{DeSitter.D08.positive_root_order_eq_nullity}, \path{DeSitter.D08.rhp_root_multiset}, \path{DeSitter.D08.damping_index}, \path{DeSitter.D08.damping_index_invariant} & PROVED. For a finite real symmetric pencil with $M\succ0$, $C\succeq0$ and no gyroscopic term, the algebraic count in the open right half-plane is $n_-(K)$. Positive-root multiplicity equals kernel nullity, including coincident crossings and singular $K$. \\
D10 $\to$ 3.8 & \path{DeSitter.M1.neutral_curve_slope}, \path{DeSitter.M1.regular_neutral_branch}, \path{DeSitter.M1.pointwise_matching_counterexample} & PROVED-WITH-CORRECTION, The three matching expansions must hold along the moving neutral branch; jointly $C^1$ mismatch with stated partials ensures its local uniqueness. Fixed-x expansions alone fail. \\
D12 $\to$ 3.8 & \path{DeSitter.M1.exterior_termination}, \path{DeSitter.M1.static_mismatch_root} & PROVED. For integer $\ell\ge2$ the exterior hypergeometric series terminates at $n=\lfloor(\ell-2)/2\rfloor$. The leading static mismatch vanishes at the neutral point with derivative $-(2\ell+1)^2/3$. The exterior matching supplies that mismatch. \\
D13 $\to$ 3.9 & \path{DeSitter.M1.isochoric_strain}, \path{DeSitter.M1.isochoric_shear_energy} & PROVED, isochoric\_strain takes the deformation gradients entrywise value and first two derivatives at zero, $I,U=Du,V=Dv$, and $\det F(t)=1$ in a neighborhood. These are the pointwise kinematic hypotheses for a twice-differentiable isochoric path through the identity. \\
D18 $\to$ 3.10 & \path{DeSitter.M1.Affine.energy_ellipsoid}, \path{DeSitter.M1.Affine.affine_stiffness}, \path{DeSitter.M1.Affine.matrix_stiffness} & PROVED, Affine.energy\_ellipsoid connects the energy used in the proof to the normalized improper ellipsoid shape integral in principal axes. The substitution is $y=(1+\zeta)^{-1/2}$. \\
D25 $\to$ 3.8 & \path{DeSitter.M1.evans_branch}, \path{DeSitter.M1.evans_half_planes} & PROVED, evans\_branch constructs the locally unique zero $s(x)$ and proves $s'(x_c)=-E_x/E_s$. Its inputs are an analytic Evans function at $(x_c,0)$, the zero, its derivative, and $E_s\ne0$. \\
D26 $\to$ 3.11 & \path{DeSitter.M1.soft_schur} & PROVED, soft\_schur takes soft/stiff block coordinates for the given static nullspace. The controlled matrix expansion means $P_{00}=-i\omega\Gamma_0+O(\omega^2)$, $P_{0+},P_{+0}=O(\omega)$, and $P_{++}\to K_+\succ0$. \\
D27 $\to$ 3.11 & \path{DeSitter.M1.einstein_integral} & PROVED, einstein\_integral proves $\int_{\mathbb R}(1-\cos(\omega t))/(2\pi\omega^2)\,d\omega=\|t\|/2$ for every real $t$, including zero. On the positive quadrant the kernel $s e^{-s x}(1-\cos x)$ integrates to $(1+s^2)^{-1}$ in $x$ and to $(1-\cos x)/x^2$ in $s$. \\
D29 $\to$ 3.11 & \path{DeSitter.M1.slowing_from_pencil}, \path{DeSitter.M1.critical_slowing} & PROVED, slowing\_from\_pencil gives $\mathrm{Var}(k)-T/k=O(1)$ and $(-1/s(k))/(\gamma/k)\to1$ as $k\downarrow0$. The row supplies the bounded nonzero-Matsubara remainder and controlled simple soft pole. \\
D33 $\to$ 3.8 & \path{DeSitter.M1.uniform_radial_gap} & PROVED, uniform\_radial\_gap uses the rows uniform $O(C)$ with one bound $\|F(C,w)-w\pi^2\|\le BC$ for all $w\ge w_0>0$ at sufficiently small positive $C$. It proves $F(C,w)\ge w_0\pi^2/2>0$ throughout that same family after a single restriction on $C$. \\
C02 $\to$ 2.4 & \path{DeSitter.M2.half_parts}, \path{DeSitter.M2.half_trace}, \path{DeSitter.M2.zero_trace_tail} & PROVED. For $f$ absolutely continuous on each $[0,R]$, with $f,f'\in L^1(0,\infty)$ and $f(q)\to0$ at infinity, the angular transform satisfies $itF(t)=f(0^+)+\widehat{f'}(t)$. Thus $itF(t)\to f(0^+)$ as $|t|\to\infty$. A zero trace gives $t^2|F(t)|^2\to0$. \\
C03 $\to$ 2.1 & \path{DeSitter.M2.clock_time_density}, \path{DeSitter.M2.clock_overlap}, \path{DeSitter.M2.clock_time_mass}, \path{DeSitter.M2.clock_variance} & PROVED, For $w>0$, the theorem computes $\|\widehat f_w(t)\|^2/(2\pi)=2w^3/[\pi(w^2+t^2)^2]$ from $f_w(q)=2w\sqrt w\,q e^{-wq}$. The theorem gives $(1+w\|\ensuremath{\nu}\|)e^{-w\|\ensuremath{\nu}\|}$ by integrating the two wavefunctions at the smaller and larger positive energy, $q$ and $q+\|\ensuremath{\nu}\|$. \\
C12 $\to$ 2.5 & \path{DeSitter.M2.wedge_factorization} & PROVED, the theorem gives $\langle \ensuremath{\Omega},A\,\alpha_t(B)\ensuremath{\Omega}\rangle\to\langle \ensuremath{\Omega},A\ensuremath{\Omega}\rangle\langle \ensuremath{\Omega},B\ensuremath{\Omega}\rangle$ for bounded operators. The physical inputs are wedge covariance, a 1D invariant vacuum line, and matrix-coefficient mixing on its orthogonal complement. Lean uses a unit vacuum, a complex linear isometry equivalence fixing it, and covariance on the vector $\ensuremath{\Omega}$. \\
C18 $\to$ 2.10 & \path{DeSitter.M2.radial_abel} & PROVED. A bounded complex sequence $a_n\to0$ satisfies $(1-r)\sum_{n\ge0}a_n(r\zeta)^n\to0$ as $r\uparrow1$ at each $|\zeta|=1$. \\
C19 $\to$ 2.5 & \path{DeSitter.M2.mixing_spectrum}, \path{DeSitter.M2.mixing_cross_spectrum}, \path{Cond.C19.mixing_complement} & PROVED. For a strongly continuous unitary representation on the mixing subspace, Lean constructs atomless diagonal and cross spectral measures and excludes nonzero eigenvectors there. Applying this to boosts requires the physical mixing input. \\
C20 $\to$ 2.5 & \path{DeSitter.M2.fixed_bin_return}, \path{Cond.C20.fixed_bin_return} & PROVED, the theorem takes normal unital positive compression of spectral effects and bounded-record return as explicit inputs. A normalized spectral effect measure $P$ and normal channel $\phi$ produce a POVM $Q$ with $Q(B)=\phi(P(B))$. \\
C22 $\to$ 2.15 & \path{DeSitter.M2.triangle_circulation}, \path{DeSitter.M2.probability_current_iff} & PROVED, the theorem constructs a strictly positive stationary probability law for the six positive rates. With forward rates $a,b,c$ and reverse rates $x,y,z$, all three stationary edge currents coincide. \\
C24 $\to$ 2.12 & \path{DeSitter.M2.window_convolution}, \path{DeSitter.M2.matched_window_subtraction} & PROVED, the theorem starts with the actual two-time integral for the stationary pullback and derives $\int S(\omega)\|\widehat \chi(\ensuremath{\Omega}-\omega)\|^2\,d\omega$ by Fubini. The same real switch multiplies both time variables. \\
C26 $\to$ 2.13 & \path{DeSitter.M2.normalization_insufficient}, \path{DeSitter.M2.lebesgue_point_with_tails}, \path{DeSitter.M2.window_lebesgue_point}, \path{DeSitter.M2.smooth_bandwidth} & PROVED-WITH-CORRECTION, Normalization alone fails, require controlled weighted tails for the Lebesgue-point limit; the C squared expansion also requires bounded second derivative and an even kernel with finite second moment. \\
C28 $\to$ 2.14 & \path{DeSitter.M2.resonance_bare_tail}, \path{DeSitter.M2.selected_resonance_tail} & PROVED, The model input is the printed half-line density $\rho(E)=Ee^{-E/\ensuremath{\Lambda}}/[Z((E-E_0)^2+\ensuremath{\gamma}^2)]$ and the specified sharp clock protocol. The proof allows arbitrary $Z,\ensuremath{\Lambda},\ensuremath{\gamma},a>0$ and real $E_0$. \\
C32 $\to$ 2.5 & \path{DeSitter.M2.component_weight}, \path{DeSitter.M2.block_gap_decay} & PROVED, the theorem conserves $\sum_i \pi_i c_i u_i(t)$ whenever $c$ is constant along edges. Component indicators give the conserved probability weights with $u=p/\pi$. \\
E04 $\to$ 4.1 & \path{DeSitter.M3.trace_system} & PROVED, The physical input is the stated scalar trace equation with $y=a^2>0$, $h=y'/(2y)$, $T=X''/2+3hX'/2-m^2X-I$, and $y''=4y-2-\alpha yT$. Lean supplies the derivatives as pointwise jets. \\
E05 $\to$ 4.1 & \path{DeSitter.M3.critical_load_shift}, \path{DeSitter.M3.separatrix_shift}, \path{DeSitter.M3.shift_endpoint_counterexample} & PROVED-WITH-CORRECTION. The first-order load shift requires convergent integrals and the endpoint limits $e^{-2t}W\to0$ and $e^{-2t}(y_c+Z_c/4)X\to0$. A surviving endpoint changes the shift. \\
E06 $\to$ 4.2 & \path{DeSitter.M3.inner_orbit_to_zero}, \path{DeSitter.M3.inner_collapse} & PROVED, For every $0<k<1/4$ and $0<u<y_-(k)$ there is a contracting solution positive up to a zero at $0<T\le u/[2\sqrt{u^2-u+k}]$. The initial speed is the speed from the inventory ODE. \\
E10 $\to$ 4.3 & \path{DeSitter.M3.flat_density_calibration}, \path{DeSitter.M3.projected_window} & PROVED, The explicit physical hypothesis in the theorem is flat density across a Gaussian window and an exponential clock. It identifies the projected coefficient with the full Gaussian average of $\exp[-2(a/\Delta)(-x)_+]$. For $a,\Delta>0$, Lean proves $Z_a=[1+e^{(a/\Delta)^2}\operatorname{erfc}(a/\Delta)]/2$ and both strict inequalities $1/2<Z_a<1$. \\
E16 $\to$ 4.3 & \path{DeSitter.M3.cap_difference} & PROVED, The physical inputs are convergent triangle integrals after the switch and $A_G=A_{\mathrm{prod}}-T_G$. Lean writes post-switch equality as $G=1$ and $T_G=T$ on the tail and supplies integrability for the terms it splits. \\
F03 $\to$ 5.7 & \path{DeSitter.M3.chain_im}, \path{DeSitter.M3.chain_residue} & PROVED, At a regular boundary value for real $k$, the imaginary part of $B/(1+kB)$ is $\Im B/\|1+kB\|^2$. At $a$ with $1+kB(a)=0$, $k\ne0$ and complex derivative $B'(a)\ne0$, the punctured limit of $(z-a)B(z)/(1+kB(z))$ is $-1/[k^2B'(a)]$. \\
F04 $\to$ 5.7 & \path{DeSitter.M3.heavy_envelopes} & PROVED for a positive Stieltjes remainder supported above $9/4$, with its finite increment law and a finite interpolation moment. The resulting heavy-response envelopes share one subtraction constant. \\
F05 $\to$ 5.7 & \path{DeSitter.M3.subtracted_response}, \path{DeSitter.M3.four_node_interpolation}, \path{DeSitter.M3.interpolation_moment} & PROVED, The physical inputs are a positive subtracted Stieltjes response with quadratic contact and $\chi(4)=0$. The response hypothesis supplies $\chi$ only at the four nodes and the query point. Lean uses the resolvent minus its degree-two Taylor polynomial at 4 and a general quadratic contact $d+(z-4)(a+bz)$. \\
F06 $\to$ 5.4 & \path{DeSitter.M3.resolvent_band}, \path{DeSitter.M3.band_remainder} & PROVED, With $z=s(s+3)$, $\Re s\ge0$, $\|s\|\le S$, Lean derives $t+z\ne0$ and $t/\|t+z\|\le C=\sqrt{1+S^2/9}$ for every $t>0$. On the original positive spectral measure, the explicit extra input is a finite interpolation moment. Reusing F05's two kernels, it proves Bochner integrability of the interpolation error and the uniform norm bound $(Z+10)[Z+(18+Z)(1+C)]M$ for $Z=S(S+3)$. \\
F10 $\to$ 5.6 & \path{DeSitter.M3.static_slope}, \path{DeSitter.M3.wick_branch_derivative} & PROVED, The physical hypothesis is the differentiable gap equation with $1+\lambda B/6\ne0$ along a fixed-action branch. In log-radius coordinates the theorem assumes the local equation $\ensuremath{\sigma}=m+12\ensuremath{\xi}H^2+\lambda X/6$, $\dot H=H$, and the Wick-square differential with coefficients $X_H$ and $-B$. \\
F12 $\to$ 5.16 & \path{DeSitter.M3.riccati_basin}, \path{DeSitter.M3.riccati_return}, \path{DeSitter.M3.riccati_stability} & PROVED, The specified Riccati drift is written $c(v-l)(v-h)$ with $c>0$, $l<h$. Lean evaluates the two linearizations, constructs the global forward solution for every $v_0<h$, and proves that any solution with that initial value tends to $l$ by ODE uniqueness. \\
F13 $\to$ 5.7 & \path{DeSitter.M3.smeared_envelope}, \path{DeSitter.M3.smeared_decay} & PROVED, The physical input is a uniform decay envelope on its support for a fixed smearing. For a measurable weighted record and an integrable weight, Lean proves existence of the integral, $\|\int wf_t\|\le\|w\|_1 C(t)$, and decay when $C(t)\to0$. \\
F14 $\to$ 5.17 & \path{DeSitter.M3.feedback_response} & PROVED, The input is a bounded causal linear feedback map of norm below one on the chosen complete history space. For its continuous linear operator $L$, Lean constructs $V=\sum_{n\ge0}L^n$, proves existence and uniqueness of $x=f+Lx$, and bounds $\|Vf\|\le\|f\|/(1-\|L\|)$. \\
G06 $\to$ 6.4 & \path{DeSitter.M3.gram_diagonal}, \path{DeSitter.M3.gram_spectrum}, \path{DeSitter.M3.worldline_spectrum} & PROVED, Two positive semidefinite Gram matrices on two times have identical unit diagonals and opposite off-diagonal entries. For the smooth compact-band example, the supplied object is the log-momentum amplitude and its two conjugate Gram channels. \\
G07 $\to$ 6.15 & \path{DeSitter.M3.linear_edge}, \path{DeSitter.M3.nonlinear_edges} & PROVED, In $x=q-q_*>0$, the physical input is the stated square-root kinetic edge. Its positive leading coefficient gives a two-sided bound $l x^{-1/2}\le n(x)\le u x^{-1/2}$ near the edge, $l>0$. A bounded smooth test and the radial Jacobian give $\|Fn\|\le Bx^{-1/2}$. \\
G09 $\to$ 6.16 & \path{DeSitter.M3.reference_clock} & PROVED, The physical input is a simple cosmological horizon of a $C^2$ lapse and positive wall lapse. Use inward distance $x=r_c-r$, wall distance $L$, $f(0)=0$, $f'(0)=c=2\kappa_B>0$, and $f>0$ on the open static segment. For $T_B=2b_B\int_x^L du/f(u)$, Lean proves $T_B+(2b_B/c)\log x$ has a finite limit. \\
G10 $\to$ 6.17 & \path{DeSitter.M3.lived_clock} & PROVED, The inputs are fixed emitted energy $\beta>0$ with positive perturbed endpoint lapse and the static supported path. The reference lapse has inward derivative $c=2\kappa_B$; the perturbed lapse $D$ is positive on the closed travel interval, continuous there, and satisfies $D(0)=\beta/r_c^n$. \\
G11 $\to$ 6.18 & \path{DeSitter.M3.shell_threshold_clocks}, \path{DeSitter.M3.threshold_clocks}, \path{DeSitter.M3.uniform_clock_error} & PROVED, The inputs are $\alpha\asymp \epsilon^a,\beta\asymp \epsilon^b$ and fixed limiting Nariai gap, for weak pulses $a,b>0$. The shell theorem uses the threshold equality $f_B(x)=\alpha\beta/[(r_c-x)^n\Delta]$, $\Delta\to \Delta_0>0$, and the perturbed lapse $f_B(u)+\beta/(r_c-u)^n$. \\
G14 $\to$ 6.19 & \path{DeSitter.M3.wall_storage} & PROVED, The input is a fixed-radius Kottler branch $a(m)>0$, with $C_R>0$ and $a(m)^2=a_0^2-2m/C_R$. Lean differentiates $F_R=C_R(a_0-a)$ and proves its relative storage about $m_*$ equals $C_R(a-a_*)^2/(2a_*)$. \\
G15 $\to$ 6.20 & \path{DeSitter.M3.clock_derivative_ratio}, \path{DeSitter.M3.no_affine_clock} & PROVED, The input is the specified positive-mass static Kottler branch. In $x=Hr_c$, $y=HR$, the squared wall lapse is $1-y^2-x(1-x^2)/y$. After removing additive constants and fixed nonzero units, the entropy and wall charges are $1-x^2$ and minus the square root of that lapse. \\
A02 $\to$ 1.8 & \path{DeSitter.M4.inclusive_born}, \path{DeSitter.M4.dark_final_outcome} & PROVED, For a finite matrix of exclusive amplitudes, the theorem identifies the complex quadratic form of the Gram matrix with the real nonnegative sum of the squared final amplitudes. The only completeness assumption is the finite sum over final-basis labels. \\
A03 $\to$ 1.9 & \path{DeSitter.M4.graph_escape}, \path{DeSitter.M4.graph_escape_at_infinity} & PROVED, the theorem proves the coefficientwise bound $p(f_i)\ge(\epsilon/C)e^{\xi H T_i}$ whenever the graph estimate and the signal floor both hold eventually. The theorem gives divergence of the seminorm when $C,\epsilon,\xi H>0$ and $T_i\to\infty$. \\
H02 $\to$ 6.8 & \path{DeSitter.M4.measured_tail_alternative}, \path{DeSitter.M4.late_tail_alternative} & PROVED, the theorem uses nonnegative measurable records and convergence, at each fixed integer cutoff, of the expectations of $X\wedge K$ to their reference values. For a finite reference mean, convergence of means is equivalent to vanishing late expectations of $X-X\wedge K$. \\
H09 $\to$ 3.6 & \path{DeSitter.M4.finite_bath_sqrt}, \path{DeSitter.M4.bath_square}, \path{DeSitter.M4.bath_relaxation}, \path{DeSitter.M4.bath_negative_index} & PROVED, the theorem obtains an invertible square root of the supplied positive-definite finite bath block. The theorem writes the coupled form as the quadratic form of $K_0-B^*B$ plus $\|A^{1/2}y+Bb\|^2$. \\
H10 $\to$ 3.11 & \path{DeSitter.M4.stieltjes_edge}, \path{DeSitter.M4.scalar_bath_root}, \path{DeSitter.M4.linear_onset} & PROVED, Given a measurable spectral density integrable up to a finite cutoff $\Lambda>0$ with $\sqrt\lambda\,\rho(\lambda)\to c$ as $\lambda\downarrow0$, the theorem proves $ s^2\int_0^\Lambda\frac{\rho(\lambda)}{\lambda+s^2}\,d\lambda = \pi c s+o(s) \qquad (s\downarrow0). $ The proof chooses its own low-energy cutoff from the limit. \\
H11 $\to$ 3.11 & \path{DeSitter.M4.quadrupole_impedance}, \path{DeSitter.M4.growing_tube_regular}, \path{DeSitter.M4.tube_denominator_zero} & PROVED-WITH-CORRECTION. The impedance formula requires a nonzero denominator. It is regular for $0<h<1$ and $\Re u\ge0$. At $h=\sqrt{3}/2$, $u=-3/2$ the continued denominator vanishes. \\
H21 $\to$ 6.21 & \path{DeSitter.M4.fixed_shell_bound} & PROVED, the theorem works in $x=\log q$ on a half-open finite interval. A classical solution with right derivative $A(x)+B(x)n(x)$, $\|A\|\le U$ and $\|B\|\le V$, satisfies a single finite Gronwall bound evaluated at the full interval length. \\
H22 $\to$ 6.22 & \path{DeSitter.M4.narrow_packets}, \path{DeSitter.M4.constant_test_space} & PROVED-WITH-CORRECTION, Require nonzero arbitrarily narrow test packets at the positive spectral edge, in addition to covariance bounds; the singular weight alone does not imply inequivalence. \\
H29 $\to$ 5.11 & \path{DeSitter.M4.continued_root}, \path{DeSitter.M4.fourier_gate_bound}, \path{DeSitter.M4.null_gate_readout} & PROVED-WITH-CORRECTION, Require a defined successful even gate, weighted Fourier-domain identity, and finite positive reference variance; zero gate makes the variance ratio undefined. \\
H30 $\to$ 5.11 & \path{DeSitter.M4.forced_mode}, \path{DeSitter.M4.central_seed} & PROVED, the theorem solves the initial-value problem $X'=V, V'=s^2X+j$ with constant projected force and $X(0)=V(0)=0$. For $s>0$, it proves uniqueness in the form $X(t)=j(\cosh(st)-1)/s^2$. \\
H31 $\to$ 5.11 & \path{DeSitter.M4.free_estimator}, \path{DeSitter.M4.triangular_bias} & PROVED, the theorem computes the variance of $2[R-X-(T/m)P]/(RT^2)$ as $4/(mR^2T^3)$ for positive $m,R,T$. It takes exactly the Gaussian's second moments $T/(2m)$, $m/(2T)$ and zero covariance. \\
H34 $\to$ 6.23 & \path{DeSitter.M4.collar_energy}, \path{DeSitter.M4.collar_traction}, \path{DeSitter.M4.no_traction_bound} & PROVED, the theorem proves integrability and a uniform bound for the integral of $\|\Lambda_\epsilon\|^2+\|\Lambda_\epsilon'\|^2$ on the normal half-line, for $0<\epsilon\le1$. It uses the printed collar with a fixed $C^1$ cutoff and a common bound on the cutoff and its derivative, as supplied by a smooth compact cutoff. \\
H35 $\to$ 6.8 & \path{DeSitter.M4.complete_flux_memory}, \path{DeSitter.M4.pulse_memory}, \path{DeSitter.M4.translated_memory} & PROVED, the theorem proves that the signed cumulative flux through time $T$ tends to the whole-line integral and that its ratio to $T$ tends to zero. The only analytic input is integrability of the complete signed excess relative to the chosen reference. \\
H37 $\to$ 5.11 & \path{DeSitter.M4.clock_transform}, \path{DeSitter.M4.clock_density}, \path{DeSitter.M4.clock_variance}, \path{DeSitter.M4.exponential_moment_diverges} & PROVED, the theorem proves the half-line Fourier-Laplace integral equals $\Gamma(k+1)z^{-(k+1)}$ on $\Re z>0$ for $k>-1$. The proof extends the real Gamma integral holomorphically. \\
H38 $\to$ 5.11 & \path{DeSitter.M4.radial_pole_norm} & PROVED, the theorem uses the local static EFT profile $(1-r^2)^{s/2}$ and its supplied radial weight $4\pi r^2/(1-r^2)$ on $0<r<1$. It proves endpoint integrability for every $s>0$ and evaluates the integral of the squared profile as $2\pi B(3/2,s)$. \\
B01 $\to$ 1.1 & \path{Cond.B01.restrict_kms} & CONDITIONAL, Ambient bounded closed-strip KMS witnesses and common-unit flow-intertwining inclusion. \\
B07 $\to$ 2.5 & \path{Cond.B07.trace_l2_contraction}, \path{Cond.B07.same_record_mixed_difference} & CONDITIONAL, Finite tracial Schwarz inequality and trace preservation; four histories evaluate the same charge in the same trace. \\
C05 $\to$ 2.7 & \path{DeSitter.Cond.C05.product_average}, \path{DeSitter.Cond.C05.operation_weight} & CONDITIONAL, Supplied clock-time diagonal and intermediate positive-energy projection. \\
C09 $\to$ 2.7 & \path{DeSitter.Cond.C09.edge_le_iff_prefixes}, \path{DeSitter.Cond.C09.ordered_overlap} & CONDITIONAL, Half-line projector reapplied after every signed shift; all prefixes enter the exponential-clock overlap. \\
C23 $\to$ 2.11 & \path{Cond.C23.matched_power_even}, \path{Cond.C23.spectral_defect} & CONDITIONAL, Stationary Hermitian responses with common antisymmetric part, KMS reference, and matched real switch. \\
D06 $\to$ 3.18 & \path{Cond.D06.variance_limit} & CONDITIONAL. Given zero initial data, $r_+>0>r_-$ and the stated white-noise variance integral, Lean evaluates the late rescaled variance. \\
D07 $\to$ 3.3 & \path{Cond.D07.projected_index} & CONDITIONAL, Reduced center-fixed irrotational form, pointwise window, and weighted zero-mean gaps. \\
D09 $\to$ 3.8 & \path{Cond.D09.matching_slopes}, \path{DeSitter.D09.hard_quadrupole_neutral_curve} & CONDITIONAL. The supplied interior, surface-jump and regular exterior expansions, with a jointly $C^1$ mismatch at $(0,2/5)$, give $x_c'(0)=498/875$ and $u_c'(0)=-249/35$. \\
D14 $\to$ 3.9 & \path{Cond.D14.stokes_energy}, \path{Cond.D14.relaxed_minimum}, \path{Cond.D14.quadrupole} & CONDITIONAL, Stokes extension admissibility and free-boundary Green identity against every solenoidal zero-normal variation. \\
D17 $\to$ 3.10 & \path{Cond.D17.affine_factor}, \path{Cond.D17.affine_undivided}, \path{Cond.D17.homogeneous_shape}, \path{Cond.D17.zero_reference_counterexample} & CONDITIONAL. Finite reference self-energy and volume-preserving barotropic transport give the affine energy identity. Dividing by $W_0$ requires $W_0\ne0$. \\
D28 $\to$ 3.11 & \path{DeSitter.Cond.D28.ordered_diffusion}, \path{DeSitter.Cond.D28.ordered_block} & CONDITIONAL. With the fixed-time spectral limit, $\omega^2F(\omega)\to2T/\gamma$, finite increments and an integrable ultraviolet tail, Lean obtains the ordered diffusion limit. The bath model supplies these assumptions. \\
E14 $\to$ 4.3 & \path{DeSitter.Cond.E14.physical_energy_moment} & CONDITIONAL. Given an $H^1$ envelope, $h\eta'\in L^2$, $\eta'>0$, finite occupation moments and the stated half-line leakage limits, Lean computes the weighted clock moment. \\
E17 $\to$ 4.3 & \path{DeSitter.Cond.E17.half_line_calibration}, \path{DeSitter.Cond.E17.translated_calibration}, \path{DeSitter.Cond.E17.no_uniform_weighted_bound} & CONDITIONAL, Normalized half-line shifts and real nonzero L squared switch; weighted nonuniformity additionally assumes admissible translations into vanishing weight. \\
G05 $\to$ 6.4 & \path{DeSitter.Cond.G05.regulator_stationarity} & CONDITIONAL, Integrable subtracted pullback and covariant transport of both spatial test and subtraction under q=bp; fixed comoving cutoff can retain midpoint dependence. \\
H03 $\to$ 6.8 & \path{DeSitter.Cond.H03.bounded_density_return}, \path{DeSitter.Cond.H03.l2_density_return} & CONDITIONAL, Setwise return and trace-preserving compression; bounded density needs finite vacuum first moment, L squared density needs second moment and truncation contraction. \\
H13 $\to$ 3.11 & \path{DeSitter.Cond.H13.outgoing_legendre}, \path{DeSitter.Cond.H13.transmission} & CONDITIONAL, Outgoing Darboux recurrence and canonical flux normalization; physical multipole matching remains input. \\
F16 $\to$ 5.4 & \path{DeSitter.F16.BoundaryBudget.winding_certificate}, \path{DeSitter.F16.root_count_certificate}, \path{DeSitter.F16.spectral_denominator_ne_zero}, \path{DeSitter.F16.band_resolvent_floor} & PROVED. For the homogeneous band $\Re s>0$, $|s|\le3H$, the combined count is one simple real upper root and zero lower roots. Lean proves the winding comparison and conditional count identity. The spectral representation, pole inventory and interval bounds supply the reference case. For $\alpha>\alpha_c$, \path{LoopHomotopy.winding_eq} uses the boundary exclusion supplied in Appendix~\ref{app:r2-certificate}. \\
B09 $\to$ Section 2 stationary stress/flux & \path{Light.B09.ward}, \path{Light.B09.two_future_vanishing} & PROVED in the specified static dS2 chart, stationary symmetric conserved C1 stress obeys the two Ward identities, and a traceless stress regular on both specified future branches vanishes. Both branch conditions are required. \\
C29 $\to$ 2.6 detector example & \path{Light.C29.diagonalization}, \path{Light.C29.bounded}, \path{Light.C29.closed_left}, \path{Light.C29.no_jordan_chain} & PROVED-SPECIAL-CASE for the source's population-inverted qubit with excitation rate 3, relaxation rate 1, gap 17/10, and no pure dephasing, its displayed generator is bounded in time, has no open-RHP mode, and has no length-two Jordan chain. The arbitrary finite-dimensional positive trace-preserving semigroup theorem and the energy-source claim in 2.6 are unverified here. \\
C34 $\to$ 2.5 Gaussian records & \path{Light.C34.quadratic_records}, \path{Light.C34.square_records} & PROVED-SPECIAL-CASE for two centered quadratic records from a joint 4D Gaussian law, their covariance is the sum of the two crossed Wick products; centered squares give twice the squared cross covariance. The arbitrary fixed-order partition theorem and analytic decay are unverified here. \\
H07 $\to$ Section 8 scalar boundary-port index & \path{Light.H07.im_identity}, \path{Light.H07.rhp_real}, \path{Light.H07.derivative}, \path{Light.H07.monotone}, \path{Light.H07.simple}, \path{Light.H07.negative_index}, \path{Light.H07.nonnegative_index}, \path{Light.H07.zero_coupling_endpoint} & PROVED-SPECIAL-CASE. For a scalar port with $M>0$ and finitely many positive-frequency atoms of nonnegative weight, $k<0$ gives exactly one simple positive root, $s\le\sqrt{-k/M}$, and $k\ge0$ gives no open-right-half-plane root. Equality in the bound is possible at zero coupling. General weighted measures remain open. \\
C10 $\to$ 2.7 finite clock transfers & \path{Light.C10.clock_overlap}, \path{Light.C10.gram_kernel}, \path{Light.C10.finite_kraus}, \path{Light.C10.completely_positive}, \path{Light.C10.contraction} & PROVED-SPECIAL-CASE for the exponential-clock overlap on a finite list of transfers, including repetitions, its Gram Schur multiplier is completely positive and contractive as a map on finite operator matrices. The continuum Schur multiplier and any integral-operator norm bound are unverified here. \\
H08 $\to$ Section 8 matrix boundary-port index & \path{Light.H08.det_realization}, \path{Light.H08.rank_one_index}, \path{Light.H08.finite_atom_index}, \path{Light.H08.static_limit} & PROVED-SPECIAL-CASE. For a finite-dimensional port with $M\succ0$, symmetric $K$ and finitely many positive-frequency atoms of positive-semidefinite matrix weight, the algebraic open-right-half-plane count is $n_-(K)$. The count allows repeated roots, singular $K$ and noncommuting weights. General matrix measures and gyroscopic terms remain open. \\
\end{longtable}
\end{footnotesize}

%% file: sections/appC.tex
\section{Numerical reproduction and error accounting}
\label{app:numerics}

This appendix gives the numerical precision of the reported quantities. It identifies exact expressions, estimates from refinement and results enclosed by interval arithmetic. For the upper-branch growth rate, Appendix~\ref{app:growth-location} gives the two endpoint signs that determine the rounding.

Figure~\ref{fig:appendix-convergence} gathers three available refinement sequences for quantities printed in the main text. The decreasing errors support the numerical evaluations within their sampled ranges; they do not establish interval bounds on the final digits.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.72\linewidth]{figures/appendix_convergence.pdf}
\caption{Numerical convergence diagnostics for three printed quantities. The upper panel uses the new level-2 clock rerun fit-window sequence for the proved coefficient $c_2=2.8$. The middle panel uses the saved level-5 Step A static-bubble finite differences against the analytic $\Pi_R(0)=-\partial_\sigma F$. The lower panel uses the saved Step C finite-difference error for the numerical on-gap branch slope near $-19.488376961$. All plotted residuals come from the respective output CSV files; the finite sequences are checks, not rigorous error enclosures.}
\label{fig:appendix-convergence}
\end{figure}

\subsection{Clock and fluid checks}

The clock values $\beta=1$ and $a=0.7$ specify an exact Gaussian spectral test, not fitted physical parameters. The undressed expression in Appendix~\ref{app:derivations} follows from completing a Gaussian square. The half-line responses are evaluated through $\operatorname{erfcx}$ so that their leading inverse-square coefficient can be compared with $4aS_B(0)=2.8$. The level-2 export contains the derivation and the code \path{level2-clock/code/relational_clock_tail_verification.py}, but its output directory has no saved Python run-output record. Consequently the sources do not establish a numerical convergence table for that test. The tail coefficient quoted in the main text is analytic, from the Fourier derivative jump; no empirical digits from the unsaved run are used as evidence.

The fluid thresholds $5$, $7/2$ and $3$ are exact rational consequences of $2+3/(\ell-1)$ for $\ell=2,3,4$. The level-3 root script brackets and bisects the normalized frequency equation. Its saved CSV reports the following values.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$\ell$ & bracket & root $r$ & residual & local slope \\
\midrule
2 & $[4,8]$ & $5$ & $0$ & $2/5$ \\
3 & $[2,4]$ & $3.5$ & $0$ & $6/7$ \\
4 & $[2,4]$ & $3$ & $0$ & $4/3$ \\
\bottomrule
\end{tabular}
\end{center}
The script also evaluates the equation at relative offsets of $10^{-6}$ on either side. For $\ell=2$ the values are approximately $-2.0\times10^{-6}$ and $+2.0\times10^{-6}$, consistent with the analytic slope. For $\ell=3$ they are $-3.0\times10^{-6}$ and $+3.0\times10^{-6}$, and for $\ell=4$ they are $-4.0\times10^{-6}$ and $+4.0\times10^{-6}$. Bisection is therefore a check of an exact root, not the source of the threshold formula. The radius ratio $(2/5)^{1/3}=0.736806\ldots$ is rounded to $0.737$; the Lean interval gives $0.7368<r<0.7369$. The density examples of several proton masses per cubic metre use the supplied cosmological density estimate and inherit its rounding, not a new material limit.

The weak-compactness hard-EOS coefficient $498/875=0.569142857\ldots$ is analytic from the moving-surface matching residual. Numerical shooting checks its approach as $C\to0$.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$C$ & matched $x$ & $(x-2/5)/C$ \\
\midrule
$0.0100$ & $0.405769040385$ & $0.576904038$ \\
$0.0030$ & $0.401714334656$ & $0.571444885$ \\
$0.0010$ & $0.400569907734$ & $0.569907734$ \\
$0.0003$ & $0.400170811619$ & $0.569372063$ \\
analytic limit & $0.4$ & $0.569142857\ldots$ \\
\bottomrule
\end{tabular}
\end{center}
The monotonically shrinking slope difference is a convergence diagnostic. These shooting decimals are not rigorous interval enclosures; the displayed coefficient itself follows from the analytic $C\downarrow0$ expansion. The elastic coefficient $19$ follows exact constrained Stokes algebra and energy integration. The affine coefficient $25$ belongs to a restricted trial displacement and is not an error bar on $19$.

For the prolate energy example at $x=1/5$, the saved symbolic and root calculation gives a path maximum at $a_b=2.07846225$ with height $0.02487883|W_0|$ and the nonspherical zero $a_0=2.81633824$. The method evaluates the exact angular integral and solves the scalar stationarity and zero equations. Its source gives no interval enclosure for the final eight digits. The analytic statements used in the paper, positive curvature at the sphere and $E(a)/a^2\to-x|W_0|/6$, do not depend on those digits.

\subsection{Given-charge Friedmann trajectories}

The level-4 numerical test integrates the second-order system $\dot a=v$, $\dot v=a-k/a^3$ from $a(0)=2$ and $v(0)=-\sqrt{3+k/4}$. The constraint residual checked at each step is $v^2-a^2+1-k/a^2$. With $k=0.16$, the analytic outer turning radius is $\sqrt{0.8}$, and the integration reaches it at $t=1.5740205688$. The reported maximum residual is $2.50\times10^{-15}$. Continued to $t=2$, the run has $a=0.9568813585$ and $v=+0.3006102902$, checking reversal rather than a stopping event. With $k=0.36$, no turning point exists. The run stops at $a=0.01$ before the singularity, at $t=2.1252829700$ and $v=-59.99166692$. The raw cutoff residual is $8.95\times10^{-9}$ and its scale-normalized value is $2.49\times10^{-12}$, since terms of order $k/a^2\simeq3600$ cancel. These residuals check consistency of a trajectory with the analytic first integral. The level-4 output directory does not preserve a separate step-size convergence table, so the last printed time digits have no independent numerical error enclosure in the allowed sources.

\subsection{Gap, branch and response calculations}

The large-$N$ numerical chain is split into four calculations with a fixed model convention. Step A evaluates the normalized composite bubble by a complementary-series atom and a subtracted principal-series integral. Step B derives the mixed response with the finite Hadamard contact and verifies the Ward sign. Step C solves the background equations and forms the constrained determinant. Step D searches its complex roots and contour. The parameters defining the model are displayed in Section~\ref{sec:largeN}; changing the Hadamard scale, contact or determinant normalization defines a different numerical question.

For Step A, the static value is fixed analytically by $-\partial_\sigma F$. A centred finite difference with relative steps $10^{-1}$ through $10^{-8}$ was compared with it. The relative residual falls from about $1.01\times10^{-2}$ at step $10^{-1}$ to about $1.00\times10^{-16}$ at step $10^{-8}$, following the expected quadratic truncation until precision limits intervene. Infinite-interval quadrature was repeated at orders 12, 24, 48 and 96 for the same atom-plus-continuum formula. The saved table at $s=1$ shows the order-12 result differing from order 96 by $4.33\times10^{-14}$ in the continuum contribution. This is a refinement difference, not a rigorous enclosure of the full spectral error. The bubble's light atom is retained explicitly; omitting it would change both the static response and the small-$s$ behaviour.

The Step C background solver eliminates $F$ through the gap equation and searches the positive-mass algebraic branch. The saved Step D scan repeats the interval $0.9\le H\le1.1$ with 1001, 2001 and 4001 grid points, finding two candidates on each scan. This is empirical search stability, not proof that no narrow or tangent branches lie in the window. The two candidate centres are subsequently enclosed in local interval boxes for the F16 certificate. At the quoted background roots, the Step D gap and Einstein residuals are approximately $(5.60\times10^{-68},-1.73\times10^{-65})$ on the lower branch and $(-6.91\times10^{-67},1.13\times10^{-63})$ on the upper. The residuals measure the equations at the numerical roots; they are not global branch-exhaustiveness errors.

The static slope $d\Lambda/dH\approx-19.488376961$ is evaluated along the on-gap branch by finite differences. The Step C table gives $-19.6567783703$ at relative $H$ step $10^{-4}$, $-19.4883938722$ at $10^{-6}$, and $-19.4883769627$ at $10^{-8}$. The last differs from the printed slope by about $1.7\times10^{-9}$ in that table. The first pair of steps is still visibly affected by finite-difference truncation, so the main value is a numerical estimate. A separate analytic identity relates the slope to $D(0)/A_{11}(0)$ in the same scheme, but its evaluation still uses the numerical background and response.

The archived Step D solve at $\alpha=0$ gives $s/H=0.000404094698495011$, with $|D_0|\simeq1.78\times10^{-17}$ and a Newton error indicator of $8.83\times10^{-21}$. Its e-folding time is about $2475\,H^{-1}$. Appendix~\ref{app:growth-location} derives the offset from the earlier scalar calculation and gives a local enclosure for the rate in Eq.~\eqref{eq:upper-growth-rate}.

\subsection{The certified count and its distinct normalizations}

The reference F16 certificate at $\alpha=0$ addresses a topological question that is less sensitive than the last digits of a root. Its region is the half-disk $\operatorname{Re}z>0$, $|z|<3$, with $z=s_{\mathrm{phys}}/H$ for each background's own $H$. The raw determinant has a subtracted atom-plus-continuum representation. The rational reference retains the atom; the rest is bounded in determinant units on the entire closed half-disk. The continuum density obeys a global analytic bound $\rho(u)\le75u^2/(16\pi^2)$, giving the finite moment cap $J\le75/(128\pi)<0.187$. A resolvent denominator floor $|u^2+9/4+z(z+3)|\ge(u^2+9/4)/\sqrt2$ then gives uniform bounds on the continuum contribution. The branch parameters and rational-reference floor are enclosed with real interval arithmetic. No contour quadrature or boundary interpolation is needed for this comparison.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Raw determinant quantity & Lower & Upper \\
\midrule
Reference boundary floor, down & $0.8091798289$ & $1.0068838407$ \\
Continuum displacement, up & $0.02529625622$ & $0.02543019778$ \\
Affine displacement, up & $0.00005386259$ & $0.00005402141$ \\
Total displacement, up & $0.02535011880$ & $0.02548421919$ \\
Full boundary floor, down & $0.7838297101$ & $0.9813996215$ \\
Interior zeros, multiplicity & $0$ & $1$ \\
\bottomrule
\end{tabular}
\end{center}
The positive gap between each reference floor and displacement cap proves boundary nonvanishing throughout the contour and transports its winding. The pole inventory places the atom poles on the negative real axis and the continuum poles at real part $-3/2$. The raw determinant therefore has no pole in the half-disk. Conjugation symmetry makes its unique upper zero real and simple. The F07 lower-band criterion in the Lean development uses a light-subtracted determinant with another normalization and conditional decimal inputs. Its margin cannot be inserted into the raw table. The archived sampled winding values and tiny quadrature error estimates also cannot substitute for a whole-boundary modulus bound; F16 supplies the latter independently.

The interval script uses $10^{-17}$ radius boxes around the archived $H$ centres and checks gap signs and monotonicity in each. The enclosed intervals are
\begin{equation}
\begin{aligned}
\sigma_{\mathrm{lower}}&\in[0.0007544778028527528,\,0.0007544778028527580],\\
\sigma_{\mathrm{upper}}&\in[0.0001439780018732564,\,0.0001439780018732615].
\end{aligned}
\end{equation} These certify one solution in each local box on the chosen algebraic branch. They do not exclude additional branches elsewhere. The final root count is certified for those two backgrounds only.

\subsection{Prepared-state cutoff and receiver numbers}

The signed $K=256$ matching charge $0.177303$ is a rounded value from one switched preparation and one subtraction scheme. Its net drift to the first bounce is approximately $1.28\times10^{-4}$, while the largest sampled deviation is $5.04\times10^{-4}$. The endpoint charge difference computed by the saved modes is $0.0001278883$. An independent quadratic-panel integration of $hD$ on the saved trajectory gives $0.0001281009$. Their difference, $2.126\times10^{-7}$, is an empirical cross-check. It does not bound a continuum or time-uniform error. The detailed matching-slice signed components and the failed trace sign enclosure are in Appendix~\ref{app:k}.

The conditional receiver numbers in Appendix~\ref{app:visibility} derive from a chosen pole model and joint pointer, not from a physical apparatus. Their printed coefficients inherit the numerical pole and ratio inputs. The one-e-fold signal-to-noise estimate assumes independent pairs and a specified variance model. A matched noise covariance, apparatus loading and transient bound have not been computed for the full theory, so no quoted digit is a detection prediction.

\subsection{Critical finite \texorpdfstring{$R^2$}{R-squared} coupling and interval certificate}
\label{app:r2-certificate}

\paragraph{Counterterm variation.}
Define the per-field trace by $\delta_\omega(\Gamma/N)=\int d^4x\sqrt{-g}\,\omega T$. An infinitesimal Weyl variation gives $\delta_\omega R=-2\omega R-6\Box\omega$ and $\delta_\omega\sqrt{-g}=4\omega\sqrt{-g}$. Integrating the derivative term by parts gives the extra trace $\Delta T=-12\alpha\Box R$. The coefficient of $\Box R$ in the reference trace therefore changes from $11/(2880\pi^2)$ to $11/(2880\pi^2)-12\alpha$. On a four-dimensional de Sitter background the algebraic terms in the $R^2$ metric variation cancel because $R_{\mu\nu}=Rg_{\mu\nu}/4$, and all derivatives of $R$ vanish. The term is independent of $\sigma$. Both static equations and their background enclosures therefore apply throughout the family.

On a homogeneous mode, $\Box\,\delta R=-H^2q\,\delta R$, with $z=s/H$ and $q=z(z+3)$. Only $t_R$ in the constrained matrix shifts, by $12\alpha H^2q$. Let $D_0$ denote the raw Step D determinant $-\det M$ at $\alpha=0$. Expansion in the shifted entry gives
\begin{equation}
 D_\alpha(z)=D_0(z)+\alpha K_H q A_{11}(z),\qquad
 K_H=12\kappa H^2,\qquad A_{11}(z)=1+\lambda P(q)/6 .
 \label{eq:r2-det}
\end{equation}
The same subtracted $P$, regular Ward response $f_R$ and constrained matrix enter both terms. The deformation introduces no pole in the closed right half-disk. The Step D interval bounds give $|A_{11}-1|<1$ there on each branch. In particular $A_{11}(3)>0$. At the origin $D_\alpha(0)=D_0(0)$, positive on the lower branch and negative on the upper. At the real endpoint $z=3$, $q=18$, so each branch has exactly one coupling at which this endpoint is a zero, given by
\begin{equation}
 \alpha_H^{(3)}=-\frac{D_0(3)}{18 K_H A_{11}(3)},\qquad
 \alpha_c=\alpha_{\mathrm{lower}}^{(3)} .
 \label{eq:r2-critical}
\end{equation}
All quantities on the right are evaluated on that branch.

\paragraph{Excluding crossings on the rest of the contour.}
On the upper half of the contour away from $z=0,3$, write $q=u+iv$ with $v>0$ and set
\[
 T=\operatorname{Re}(D_0\overline{A_{11}}),\qquad
 V=\operatorname{Im}(D_0\overline{A_{11}})/v .
\]
For a real coupling, a zero of \eqref{eq:r2-det} requires both
\begin{equation}
 uV-T=0,\qquad
 \alpha=-\frac{uT+v^2V}{K_H(u^2+v^2)|A_{11}|^2}.
 \label{eq:r2-cross}
\end{equation}
These equations test a boundary crossing of the raw determinant. On the imaginary diameter take $z=iy$ with $0\le y\le3$. On the quarter-circle take $X=\operatorname{Re}z$ with $0\le X\le3$. The two parametrizations give
\[
 (u,v^2)=(-y^2,9y^2),\qquad
 (u,v^2)=\bigl(2X^2+3X-9,(2X+3)^2(9-X^2)\bigr),
\]
respectively. On every accepted dyadic interval, outward arithmetic either excludes zero from $uV-T$ or proves $uT+v^2V>2K_H(u^2+v^2)|A_{11}|^2$. The latter inequality forces $\alpha<-2$. Complex conjugation covers the reflected half of the contour.

To bound $V$ up to the real endpoints, the computation factors out $v$ before enclosure. With $a=t^2+9/4$, $d\mu=\rho(t)\,dt/[a(a+4)]$, and $x=\sigma/H^2$, the continuum pieces of the subtracted responses obey
\begin{align*}
 \frac{\operatorname{Im}P_{\mathrm{cont}}}{v}
 &=-\int\frac{a(a+4)}{|a+q|^2}\,d\mu, &
 \frac{\operatorname{Im}f_{R,\mathrm{cont}}}{v}
 &=-\frac16\int\frac{a(a+2x)}{|a+q|^2}\,d\mu .
\end{align*}
The moment bound $\int d\mu\le75/(128\pi)$ and the floor $|a+q|\ge a/\sqrt2$ enclose these integrals. The atom and affine terms use the same rational expressions and background boxes as the reference count. The accepted intervals in Table~\ref{tab:r2-edges} cover both boundary segments in full for every $\alpha\ge-2$ away from the two real endpoints.

\paragraph{Enclosing the real endpoints.}
Restrict the Bunch--Davies product formula to the Euclidean sphere, retaining the atom and continuum weights of the retarded bubble \cite[Eqs.~(6.42)--(6.44)]{bros-epstein-moschella}. A unit-sphere harmonic of degree $\ell$ gives the spectral multiplier $1/(a+q_\ell)$ for a component of mass squared $a$, where $q_\ell=\ell(\ell+3)$. Subtracting its zeroth harmonic thus gives the same finite difference $P(q_\ell)-P(0)$ used in \eqref{eq:r2-det}, including the light atom. This identifies the spherical evaluation with the retarded determinant at $q_1=4$ and $q_3=18$.

For the elementary scalar on the unit four-sphere, put $g_n=[n(n+3)+x]^{-1}$, $d_n=(2n+3)(n+1)(n+2)/6$, and $V_4=8\pi^2/3$. Let $Z_n$ be the zonal harmonic normalized by $Z_n(1)=1$, and let $b_{nj}^{(\ell)}$ be the coefficient of $Z_{n+j}$ in $Z_\ell Z_n$. Orthogonality gives $d_n b_{nj}^{(\ell)}=d_{n+j} b_{n+j,-j}^{(\ell)}$. The coefficients are nonnegative by the addition theorem and sum to one at coincidence. Pairing opposite shifts in the subtracted harmonic moment of the squared propagator gives
\begin{equation}
 P(0)-P(q_\ell)=\frac1{V_4}\sum_{n=0}^\infty d_n
       \sum_{j>0} b_{nj}^{(\ell)}(g_n-g_{n+j})^2 .
 \label{eq:r2-sphere}
\end{equation}
Here $j=1$ for $\ell=1$ and $j=1,3$ for $\ell=3$. The weights follow from $Z_1(t)=t$, $Z_3(t)=(7t^3-3t)/4$, and
\[
 tZ_n=\frac{n+3}{2n+3}Z_{n+1}+\frac{n}{2n+3}Z_{n-1},
\]
with the last term omitted at $n=0$. For $n\ge18$ one has $d_n\le n^3$ and $|g_n-g_{n+j}|\le7/n^3$. Summing $0\le n<L$ with $L=8192$ leaves a nonnegative tail bounded by $49/[2V_4(L-1)^2]$. Inserting the enclosed $P(4)$ and $P(18)$ into
\[
 f_R(18)=\frac16\left[P(4)+(18-2x)\frac{P(18)-P(4)}{14}\right]
\]
gives $D_0(3)$ from the original matrix. The same divided difference evaluated at $q=0$ gives the signs of $D_0(0)$ used above.

\begin{table}[htbp]
\centering
\caption{Real-edge couplings and boundary intervals for Result~5.4. Each enclosure is rounded outwards. The counts are the numbers of accepted dyadic intervals on the positive imaginary diameter and upper quarter-circle.}
\label{tab:r2-edges}
\begin{tabular}{@{}lcrr@{}}
\toprule
Branch & Enclosure of $\alpha_H^{(3)}$ & Diameter & Arc \\
\midrule
Lower & $[-1.854374912774,\,-1.854374912360]$ & 10 & 3 \\
Upper & $[-1.854762210079,\,-1.854762202896]$ & 15 & 3 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Sharpness and verification.}
Both real-edge values exceed $-2$, with the lower-branch value strictly larger. For every $\alpha>\alpha_c$, the path from $0$ to $\alpha$ avoids a boundary zero on either branch. Winding invariance and the pole inventory give the reference counts, one on the upper branch and zero on the lower, with multiplicity. Conjugation then makes the upper root real and simple. At $\alpha=\alpha_c$ the lower root at $z=3$ belongs to the stated band. For any $\alpha<\alpha_c$, equation~\eqref{eq:r2-det} gives $D_\alpha(3)<0<D_\alpha(0)$ on the lower branch. Continuity gives a root in $(0,3)$ even for $\alpha<-2$. This proves the necessity of the strict inequality in \eqref{eq:r2-range}.

The Lean results used here are the F16 denominator floor, transport of winding along a supplied nonvanishing homotopy, and the conditional conversion from winding to a count (Appendix~\ref{app:proofs}). The action variation, spherical identity, and application of these results to the $\alpha$ family are derived above. To reproduce the interval inputs to this application, run \verb|python -B numerics/certify_r2_range.py| from \path{lean-paper/} with mpmath 1.3.0. The script uses 55-decimal interval arithmetic, checks the reference branch boxes and counts, and reproduces the strict boundary tests, endpoint signs and Table~\ref{tab:r2-edges}. These computations and the coupling range have no separate Lean certificate.

\subsection{Location of the upper root at zero additional coupling}
\label{app:growth-location}

The earlier scalar calculation gave $s/H\simeq0.00040409469787$. To identify the offset, take its background $H=1$, impose the gap equation, and use the same subtracted bubble $P$ and Ward value $P(4)$ in both expressions. Let $D_{\mathrm{old}}$ denote its scalar Schur complement, normalized with Einstein term $6$. In this normalization the Step D determinant is $6D_0/A_{11}$, where $D_0=-\det M$, $A_{11}=1+\lambda P(q)/6$, $z=s/H$ and $q=z(z+3)$. Substitution gives
\[
 D_{\mathrm{old}}(z)-\frac{6D_0(z)}{A_{11}(z)}
 =6\kappa\,\frac{11q}{2880\pi^2}\qquad(H=1).
\]
The reference trace contains $+11\Box R/(2880\pi^2)$. It vanishes on the static de Sitter background, but $\Box\,\delta R=-H^2q\,\delta R$ gives a negative contribution to the linear response. The old expression corresponds to setting the total $\Box R$ coefficient to zero. Equation~\eqref{eq:upper-growth-rate} uses the reference action with $\alpha=0$, which retains this term.

For the local enclosure use the full upper-branch background box of Result~5.2. Remove the light atom by writing $P_h(q)=P(q)-B/(c+q)$ and set $\Delta_h=P_h(0)-P_h(4)>0$. The static subtraction and the Ward identity fix $P(0)$ and $P(4)$ on this box. For $0<q<4$, positivity of the continuum gives
\[
 P_h(0)-P_h(q)=\frac{q}{4}\Delta_h
 \left\langle\frac{a+4}{a+q}\right\rangle,\qquad
 1\le\frac{a+4}{a+q}\le\frac{9/4+4}{9/4+q}.
\]
Here $a=u^2+9/4$ and the average uses the normalized positive weight proportional to $\rho(u)\,du/[a(a+4)]$. Restoring the atom gives an interval for $P(q)$. Substitution into the Ward divided difference for $f_R$ and the raw determinant gives the outward enclosures
\[
\begin{array}{c@{\qquad}c}
 z & 10^{11}D_0(z)\\[2pt]
 0.00040409469848 & [-3.98,-2.02]\\
 0.00040409469851 & [\phantom{-}2.06,\phantom{-}4.03].
\end{array}
\]
The opposite signs and continuity place a zero strictly between the two values of $z$. Result~5.4 identifies it with the unique growing root on the upper branch. Throughout this interval $z$ rounds to $4.040946985\times10^{-4}$ at ten significant digits. Rounding to eleven significant digits gives different values at the endpoints. The archived Step D estimate lies inside the interval.

The Python script \path{numerics/upper_growth_location.py} in \path{lean-paper/} checks the contact identity symbolically and evaluates both endpoint signs with outward interval arithmetic. It uses the same background and static subtraction as the count certificate. The local signs and the resulting digits are established by this calculation outside Lean.

%% file: sections/appD.tex
\section{Conditional matched-clock transfer}
\label{app:visibility}

The question of whether the upper-branch growing mode appears in a finite observer record is distinct from the intrinsic zero count. This appendix derives the conditional transfer stated in Section~\ref{sec:visibility} and lists the inputs that prevent promotion to a full-theory result. The four assumptions there are used throughout. In particular, the source and receiver are physical hypotheses, while the isolated pole and sampling rule are mathematical hypotheses. None is supplied by the F16 root count alone.

\subsection{Pole projection and the source overlap}

Consider the constrained retarded pencil $S(s)$ in the homogeneous upper-branch sector and assume an isolated simple real zero at $s_*>0$. Let $v$ and $w$ be right and left null vectors with $wS'(s_*)v\ne0$. The Fredholm residue identity gives
\begin{equation}
S(s)^{-1}=\frac{v\,w}{(s-s_*)wS'(s_*)v}+\text{regular terms}
\end{equation}
near the pole, with the normalization of $w$ understood in the numerator. A source $B(s)$ and tidal row $C_Q(s)$ then have the singular transfer
\begin{equation}
C_Q(s)S(s)^{-1}B(s)
=\frac{C_Q(s_*)v\,wB(s_*)}{(s-s_*)wS'(s_*)v}
+\text{regular terms}.
\end{equation}
The pole is dark if either overlap vanishes. The constrained normalization used in the supplied calculation sets the curvature component $v_R=w_{\mathrm{Ein}}=1$ and $C_Qv=k(s_*)$. After imposing the specified emitter source convention, its overlap becomes the bracket $100.42431425+0.06030030r$ in the main text, multiplied by $\widetilde u(s_*)$. A source-free mode and a driven response therefore need different information.

The emitter model samples $X[y(F-F_*)/2+\ell(R-R_*)]$, with $r=\ell/y$. In the stated Hadamard scheme the explicit logarithm in $F$ gives $\partial_{\log\mu}F|_{\sigma,g}=-(\sigma-R/6)/(8\pi^2)$. At one emitter insertion the gap identity converts the curvature piece into a compensating local coupling proportional to $(\xi-1/6)/(16\pi^2)=-0.00111875$ per logarithm of scale. This is a scheme-dependent leading-order relation between the bulk and emitter subtraction. The finite value of $r$ is not determined by it. The displayed residue vanishes at $r=-1665.40335$ in the specified numerical convention, so the nonzero-overlap clause in Assumption 2 is necessary. No universal bound on $r$ follows from the local running.

The prescribed source has $\widetilde u$ regular at $s_*$ and nonzero there. A useful illustrative pulse is $u(t)=y\epsilon e^{-3t}\sin(3t)$ for $t\ge0$. Its Laplace transform is
\begin{equation}
\widetilde u(s)=\frac{3y\epsilon}{(3+s)^2+9}.
\end{equation}
It has no zero at positive real $s$. The condition on the full source overlap still depends on the matched field and emitter vertices. The nonzero pulse transform by itself does not establish it.

\subsection{Clock, pointer and sampling}

Assume the joint clock-pointer interaction and fixed effect in Section~\ref{sec:visibility}, with both subsystems initially in their $+x$ states. Linearizing the joint-bin probability in a tidal perturbation $Q(t)$ gives a convolution with the clock modulation and pointer response. For a pole tide $Q(t)=Q_*e^{s_*t}$ and an integer number of clock cycles $L=2\pi/\omega$, the return-time cumulative pole contribution has coefficient
\begin{equation}
K=\frac{p_c\gamma Q_*\omega^2}{4s_*(s_*^2+\omega^2)}.
\end{equation}
The constant $p_c=1/2+1/\pi$ is the probability factor of the specified joint effect. A continuous scan of one cycle's delay replaces the cumulative transfer by the difference between consecutive returns. Its residue is $K(e^{s_*L}-1)$. For $s_*>0$ and all four assumptions, this is nonzero if $Q_*$ and $\gamma$ are nonzero. A purely stroboscopic sequence could also receive aliases from other modes, so identifying the net sampled coefficient with this single pole needs the no-alias clause.

The numerical comparison at $r=0$, $L=1$ gives $K/(\gamma\widetilde u(s_*))=2.227078824$ and the continuously delayed single-cycle coefficient $0.0009001326031$ in the same units. These are outputs of the conditional model, using the numerical pole and source ratio. Their last digits have no interval enclosure in the supplied record. The clock theorem for bounded records in Section~\ref{sec:clocks} concerns a different fixed-background model and does not erase this pole transfer. It also does not establish the physical preparation and joint apparatus assumed here.

\subsection{One-e-fold resource example}

The supplied illustrative pulse takes $y=\gamma=1$, $N=10^{14}$, $N_e=10^9$ in a unit initial sampling volume, so $\epsilon=N_e/N=10^{-5}$. Here $N_e$ is the number of pump emitters. Receiver copies and statistically independent field histories are separate resources. With $s_*$ from the raw Step D numerical root at $\alpha=0$, one e-fold ends at $T=1/s_*=2474.667457$ in upper-branch Hubble units. Choosing $L=T/2475=0.9998656393$ makes $T$ an exact return. The cumulative signal initialized at zero is proportional to $e-1$, rather than $e$, and evaluates to $6.37706\times10^{-6}$ for this prescription.

A guarded readout starts at $b=200L$ and ends at $T$, then averages 24 independent uniform delays on $[0,4]$ within the same matched protocol. Its gain for a mode $e^{pt}$ is
\begin{equation}
J(p)=\frac{p_c\omega^2(e^{pT}-e^{pb})}{4p(p^2+\omega^2)}
\left(\frac{1-e^{-4p}}{4p}\right)^{24}.
\end{equation}
At the growing pole $J(s_*)=811.40123$, giving a signal $5.94822\times10^{-6}$, or about $93.3\%$ of the unguarded one. The delay average suppresses regular fast contributions in a specified infrared completion, but the model does not determine the ultraviolet completion of the full field theory.

It is useful to keep three noise sources distinct. Pump-spin fluctuations give a two-arm mass-source variance fixed by the chosen independent spins. Random field histories give a growing tidal-amplitude covariance $\Sigma_{\mathrm{eff}}$, which must be projected through the same left and right pole vectors. Conditional binary pointer noise has variance $p_0(1-p_0)$ with $p_0=p_c/2$, equal to $0.24174718$ in this example. If $m$ receivers share each history and $R$ independent prepared/reference pairs are compared, the leading signal-to-noise ratio is
\begin{equation}
\mathrm{SNR}=\frac{|S|\sqrt R}
{\sqrt{2p_0(1-p_0)/m+(1-1/m)V_{\mathrm{hist,pair}}}}.
\end{equation}
The second term is the variance of conditional bin probabilities across the independent histories. For one binary receiver, adding that field variance again to the Bernoulli variance would double count it. The following illustrative counts assume the supplied covariance model.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Readout & receivers/history & SNR/pair & pairs for unit SNR \\
\midrule
From zero to one e-fold & 1 & $9.17\times10^{-6}$ & $1.189\times10^{10}$ \\
Guarded block & 1 & $8.55\times10^{-6}$ & $1.367\times10^{10}$ \\
Guarded block & $10^4$ & $8.55\times10^{-4}$ & $1.367\times10^6$ \\
Guarded block & $10^8$ & $0.0855$ & $137$ \\
\bottomrule
\end{tabular}
\end{center}
The multi-receiver rows require their collective gravitational loading to remain matched. Their covariance input is an archived light-mode preparation, while the flat-slicing emitter pulse alone supplies no global field covariance. The table is a resource calculation within the chosen model, not a forecast for a physical receiver.

\subsection{Infrared prescription and unbounded-frequency limit}

The F16 certificate controls the intrinsic determinant only in $|s|\le3H$. Extrapolating the raw determinant beyond that domain gives an unphysical positive root near $s/H=248.10756$ in the supplied numerical test. Literal all-frequency inversion would excite that fast root and invalidate the one-e-fold interpretation. A conditional receiver calculation therefore needs an infrared prescription preserving the slow singular part, plus a separate bound on regular ultraviolet transients. The supplied causal infrared example matches the static gain and slow residue and has regular poles at negative real parts. For its guarded readout, the regular contribution is strongly suppressed. This example does not prove that the full microscopic response admits the same prescription or transient bound.

The four assumptions thus support a nonzero driven linear pole contribution in a specified joint probability. To turn it into a physical 5.11 result one still needs a matched microscopic emitter and receiver, the full apparatus backreaction, a matched two-time noise covariance, and control of ultraviolet transients. Those inputs are not established in the sources. The full claim remains open.

%% file: sections/appE.tex
\section{The prepared radiation charge}
\label{app:k}

The given-$k$ Friedmann theorem is complete within its dynamical model. Its application to a prepared interacting state requires a further identity. On a common smooth post-switch geometry, a homogeneous signed stress difference obeying $\dot\rho+3h(\rho+P)=0$ satisfies
\begin{equation}
\frac{d}{dt}(\alpha a^4\Delta\rho)
=h\alpha a^4(\Delta\rho-3\Delta P).
\end{equation}
Only a vanishing right-hand side produces a constant radiation coefficient. Finite-cutoff Ward conservation, a finite matching energy and a small sampled drift do not individually make it vanish.

\subsection{The fixed preparation and signed components}

The matching-slice calculation uses $H=1$, $a(t)=\cosh t$ before matching, one minimally coupled scalar with $m^2=13/4$, and the same free Euclidean modes and Wick ordering in two smoothly switched cubic histories. The remote switch has width three; the reference switch finishes $0.05$ before the matching time. Both final Hamiltonians agree near the slice. The dimensionless coefficient is $\alpha=(8\pi G_N/3)\lambda_3^2=0.0567$ for the numerical family. The state difference is remote minus reference at fixed order $\lambda_3^2$.

At a common cutoff every leg of each allowed triangle satisfies $1\le p,j,k\le K$. The signed energy and pressure combine a nonnegative number term for each individual state, an ordered anomalous pair, a cubic interaction term and a quadratic switch-history insertion. The difference of two number terms need not itself be nonnegative. The net trace is particularly sensitive to the pair and history, which carry different weights in energy and pressure. The common final-time local terms cancel because the couplings and free state agree there. The history-dependent mass insertion does not cancel and uses the fixed finite subtraction convention, including both its logarithm and finite part.

The saved matching-slice decomposition is
\begin{center}
\footnotesize
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
$K$ & observable & number & bare pair & history & interaction & total \\
\midrule
128 & energy & $0.08085401$ & $-0.00063907$ & $+0.00006678$ & $+0.00003379$ & $0.08031551$ \\
192 & energy & $0.14002408$ & $-0.00054727$ & $+0.00015333$ & $+0.00003227$ & $0.13966242$ \\
256 & energy & $0.17751418$ & $-0.00042964$ & $+0.00018930$ & $+0.00002870$ & $0.17730255$ \\
128 & trace & $+0.00029466$ & $-0.02295669$ & $-0.03519810$ & $+0.00013514$ & $-0.05772499$ \\
192 & trace & $+0.00034681$ & $-0.04265668$ & $-0.03265117$ & $+0.00012909$ & $-0.07483195$ \\
256 & trace & $+0.00036409$ & $-0.06780889$ & $-0.02848818$ & $+0.00011481$ & $-0.09581817$ \\
\bottomrule
\end{tabular}
\end{center}
Here ``energy'' is $\alpha a_m^4\Delta\rho_K$ and ``trace'' is $\alpha a_m^4(\Delta\rho_K-3\Delta P_K)$. The columns share the same subtraction. A proof of nonnegative number-sector monotonicity on nested finite mode sets concerns only one column. It cannot assign a sign to the net trace.

\subsection{What the continuum analysis establishes}

For the fixed order-$\lambda_3^2$ preparation, the matching-slice energy and pressure have a common-cutoff limit. The analytic result bounds the remainder by $C_{\mathrm{prep}}/K$ with a finite but unevaluated preparation-dependent constant. Its argument uses smooth switched differences, high-mode integration by parts, a subtraction of the leading ordered-pair product and a regrouped history insertion. The limit exists for this fixed state difference at the matching slice. Neither the coefficient's numerical value nor a sign of its trace follows from an unevaluated constant.

The round-three direct signed enclosure uses the complete phase of the ordered pair, including the external mode factor that survives when the outer vertex reaches the slice. It bounds the subtracted internal product, transport of external modes and geometry, ordered switch history, local logarithm, number trace and interaction. The latest stated central trace is $-0.09671324$. Its upward error allowances in the same dimensionless units are
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Component of the upward allowance & Bound \\
\midrule
Subtracted internal pair product & $86.84140$ \\
External-mode and geometry transport & $10.59280$ \\
Ordered switch history & $525.10898$ \\
Finite local logarithm & $0.000123732$ \\
Number trace & $1.241232$ \\
Interaction term $4I$ & $5.717638$ \\
Subtract central trace & $+0.09671324$ \\
Combined allowance from unrounded bounds & $629.59887$ \\
\bottomrule
\end{tabular}
\end{center}
The combined allowance is much larger than the magnitude $0.09671324$ that would be required to keep the enclosure negative. The local logarithm by itself has a signed continuum interval $[0.0000813016,0.0001237320]$, with an absolute tail below $2.52202\times10^{-7}$ beyond the first 4096 external modes. This tight component does not control the dominant ordered history. The bound on that history is $525.10898$, so the total interval still includes zero. 

The $K=256$ trajectory's matched charge is $0.177303$ after rounding. Its net change to the first bounce is about $1.28\times10^{-4}$, and its maximal sampled deviation from the matching value is $5.04\times10^{-4}$. The saved endpoint difference and independent integral of $hD$ agree at the level stated in Appendix~\ref{app:numerics}. They do not give a continuum tail bound or control the backreacted trajectory uniformly in time. A signed trace enclosure below the threshold and a separate transport estimate through the coupled evolution are both needed to replace the input $k$ in Section~\ref{sec:frw} by a prepared, constant radiation charge. Neither is established in the sources. Clock readout of that charge remains open as well.

%% file: sections/bib.tex
\printbibliography[heading=bibliography]